\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hyphens]{url}
\usepackage[pdfauthor={David Ganz},
            pdftitle={Taylor operations and H-space structures on Postnikov pieces},
            pdfsubject={Algebraic topology; universal algebra},
            pdfkeywords={Taylor term, H-space, Postnikov tower, localization, Malcev condition, cyclic term},
            colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{convention}[theorem]{Convention}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{construction}{Construction}{Constructions}
\crefname{convention}{Convention}{Conventions}
\crefname{problem}{Problem}{Problems}
\crefname{question}{Question}{Questions}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Zp}{\mathbb{Z}_{(p)}}
\newcommand{\K}{\mathcal{K}}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\hofib}{hofib}

\DeclareMathOperator{\colim}{colim}
\DeclareMathOperator{\lcm}{lcm}

\DeclareMathOperator{\tors}{tors}
\newcommand{\wt}{\widetilde}

\newcommand{\lra}{\longrightarrow}
\newcommand{\sm}{\wedge}

\begin{document}

\title[Taylor operations on Postnikov pieces]{Taylor operations and H-space structures on Postnikov pieces}

\author{David Ganz}
\thanks{ORCID: 0009-0007-5800-6981.}


\begin{abstract}
A normalized Taylor operation on a connected CW complex is an operation whose diagonal is homotopic to the identity and whose two-variable identities up to homotopy separate every input position. We prove that such an operation exists exactly when the space is an H-space in each of two cases: a finite Postnikov piece with finitely generated homotopy groups, or a finite-dimensional complex with finitely generated integral homology. In both cases these conditions are also equivalent to the existence of a normalized Mal'cev or Siggers operation. This answers the idempotent case of Walter Taylor's question for finite CW complexes. We use the Barto--Kozik cyclic term theorem on finite reductions of homotopy groups and match local multiplications by successive corrections of their rational cohomology classes.

Without finite generation, we prove a splitting theorem for simple Postnikov pieces whose lower homotopy groups are arbitrary rational vector spaces and whose top group is any abelian group. A normalized Taylor operation exists exactly when all Postnikov invariants vanish. We also treat towers with rational lower groups and finite higher groups, with no height bound. Explicit two-stage spaces $W_d$ split rationally and at every prime, yet every normalized operation on $W_d$ induces a coordinate projection on the lower homotopy group $\pi_d W_d$. We classify these operations up to free homotopy. For $d\ge 2$ each is homotopic to the selected projection. For $d=1$ the same action on homotopy groups allows distinct operations, parametrized by extension classes.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Spaces and equations}

Which systems of equations can be satisfied by continuous operations on a given topological space? A central example is the theorem that a sphere $S^n$ admitting a continuous multiplication with two-sided unit must have $n\in\{0,1,3,7\}$, completed by Adams' solution of the Hopf invariant one problem \cite{Hopf1941,Adams1960,AdamsAtiyah1966}. Another early example is Aumann's observation that a space admitting a continuous mean is constrained by its topology \cite{Aumann1944}. Eckmann attacked the question of means with the tools of algebraic topology, working with polyhedra and with means up to homotopy, and showed for instance that a compact polyhedron admitting a homotopy $n$-mean for every $n$ is contractible \cite{Eckmann1954}, as recounted in \cite{Hilton1997}. Eckmann, Ganea and Hilton showed that a CW complex admitting an $n$-ary mean is an H-space on which multiplication by $n$ is invertible \cite{EGH1962}. In the same period James and Sugawara investigated which spheres and fibre spaces carry multiplications \cite{James1957a,James1957b,James1960,Sugawara1957}, Stasheff introduced the hierarchy of higher homotopy associativity \cite{Stasheff1961,Stasheff1963a,Stasheff1963b,Stasheff1970}, and the theory of finite H-spaces grew into a large subject \cite{Browder1961,Hubbuck1969,Zabrodsky1970,Zabrodsky1976,Kane1988,Lin1976,Curjel1968}.

Walter Taylor turned these questions into a systematic programme \cite{Taylor1977,Taylor1981,Taylor1986,Taylor2000}. A set $\Sigma$ of equations in some operation symbols is \emph{compatible} with a space $A$ if the symbols can be interpreted as continuous operations on $A$ satisfying $\Sigma$, and compatible \emph{up to homotopy} if they can be interpreted so that every equation holds up to homotopy. Taylor called $\Sigma$ \emph{undemanding} if it can be satisfied on a set with at least two elements by interpreting each symbol as a projection or a constant, and \emph{$q$-undemanding} if it can be satisfied coordinatewise in this way on a $q$-th power $B^q$ \cite[\S\S2.1--2.3]{Taylor2000}. Undemanding theories are compatible with every space, and $q$-undemanding ones with every $q$-th power. Taylor proved that for many spaces only undemanding theories are compatible \cite[Theorems~1 and~2]{Taylor2000}, extending the Hopf--Adams theorem in a strong form. In Section~11.5 of \cite{Taylor2000} he asked the following.

\begin{problem}[Taylor {\cite[\S11.5]{Taylor2000}}]\label{prob:taylor}
If a space $A$ is compatible with some set of equations $\Sigma$ that is not $q$-undemanding for any $q$, must $A$ admit the structure of an H-space up to homotopy?
\end{problem}

The unrestricted topological question has a negative answer. Larose and Z\'adori exhibited finite path-connected non-Hausdorff spaces admitting Taylor terms and means but no H-structure \cite[pp.~134--135]{LaroseZadori2005}. Their examples are finite as sets. The CW hypothesis here is essential, and a finite CW complex means one with finitely many cells.

Taylor listed three situations in which the answer is known for demanding $\Sigma$: suspensions with idempotent $\Sigma$ \cite[Theorem~3.1]{Taylor1981}; CW complexes with $\Sigma$ the theory of $n$-means, by Eckmann--Ganea--Hilton \cite{EGH1962}; and CW complexes with $\Sigma$ congruence-modular or congruence-$k$-permutable \cite[Theorem~6.1]{Taylor1981}. A companion problem \cite[\S11.6]{Taylor2000} asks whether such compatibility forces the fundamental group to be commutative; Taylor had shown this for idempotent $\Sigma$ in \cite[Theorem~5.1]{Taylor1977}.

The algebraic side of the question has changed considerably since 2000. Idempotent theories that are not undemanding are exactly those that interpret a \emph{Taylor term} \cite[Corollary~5.3]{Taylor1977}: an idempotent term $t(x_1,\ldots,x_a)$ such that for every position $i$ the theory proves an identity
\[
t(w_1,\ldots,w_a)\approx t(w'_1,\ldots,w'_a),\qquad w_j,w'_j\in\{x,y\},\quad w_i\neq w'_i.
\]
For locally finite varieties this weakest nontrivial Mal'cev condition was shown to be equivalent to much more symmetric conditions: weak near-unanimity terms \cite{MarotiMcKenzie2008}, cyclic terms of every prime arity larger than the size of the algebra \cite{BartoKozik2012}, and the four-variable identity of Siggers \cite{Siggers2010} in the form of Kearnes, Marković and McKenzie \cite{KMM2014}. Ol\v{s}\'ak later found a single six-variable condition that works without local finiteness \cite{Olsak2017}. These results sit at the centre of the algebraic approach to the constraint satisfaction problem \cite{FederVardi1998,Jeavons1998,BJK2005,BKW2017,BartoKozik2014,BartoKozik2017}, which culminated in the dichotomy theorems of Bulatov and Zhuk \cite{Bulatov2017,Zhuk2020}. Topology has re-entered that theory through promise problems and graph colouring \cite{Lovasz1978,Matousek2003,BBKO2021,KOWZ2023,KrokhinOprsal2022,WrochnaZivny2020,MeyerOprsal2025}. It therefore seems timely to ask what these finite-algebra theorems can say about Taylor's topological questions.

\subsection{Operations up to homotopy}

All spaces in this paper are pointed connected CW complexes, and products are formed in compactly generated spaces. An \emph{$a$-ary operation} on $W$ is a map $t\colon W^a\to W$. For a word $w=(w_1,\ldots,w_a)$ in the letters $x,y$ we write $t^w\colon W^2\to W$ for the minor obtained by substituting the corresponding coordinate in each position. We say that $t$ is \emph{normalized} if $t\circ\Delta\simeq\mathrm{id}_W$, where $\Delta$ is the diagonal. A \emph{normalized Taylor operation} is a normalized operation together with, for every position $i$, a pair of words $u,v\in\{x,y\}^a$ with $u_i\neq v_i$ such that $t^u\simeq t^v$. Homotopies here may be free; this only weakens the hypothesis. Without normalization the definition is empty, since a constant map satisfies every identity between minors.

Interpreting a Taylor term in a space that is compatible up to homotopy with an idempotent theory produces a normalized Taylor operation (\cref{prop:theory-to-operation}). Thus, for idempotent $\Sigma$, the CW homotopy version of \cref{prob:taylor} becomes the following question.
\begin{center}
\emph{Does a normalized Taylor operation on a CW complex $W$ force $W$ to be an H-space?}
\end{center}
The converse implication is easy and classical in spirit. An H-space carries a normalized Mal'cev operation $m(x,y,z)$, with $m(x,y,y)\simeq x$ and $m(y,y,z)\simeq z$ (\cref{prop:H-to-malcev}), and every Mal'cev operation is Taylor.

\subsection{Main results}

Our first theorem answers the question for every space with finitely many nonzero homotopy groups, all finitely generated.

\begin{maintheorem}[\cref{thm:A-proof}]\label{thm:A}
Let $W$ be a connected CW complex whose homotopy groups are finitely generated and vanish above some degree. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W$ admits a normalized Taylor operation.
\item $W$ is an H-space.
\item $W$ admits a normalized Mal'cev operation.
\item $W$ admits a normalized Siggers operation, that is, a $4$-ary operation $s$ with $s\Delta\simeq\mathrm{id}$ and $s(r,a,r,e)\simeq s(a,r,e,a)$ as maps $W^3\to W$.
\end{enumerate}
The same equivalences hold for connected rational spaces of finite Postnikov height with finite-dimensional rational homotopy groups.
\end{maintheorem}

\begin{corollary}[\cref{cor:taylor-problem}]\label{cor:intro-taylor}
Let $W$ be as in \cref{thm:A} and let $\Sigma$ be an idempotent set of equations that is not undemanding. If $W$ is compatible with $\Sigma$, even only up to homotopy, then $W$ is an H-space. In particular \cref{prob:taylor} has a positive answer for idempotent $\Sigma$ and spaces of finite type with finitely many nonzero homotopy groups. For idempotent $\Sigma$ that is not undemanding, compatibility up to homotopy with an arbitrary connected CW complex already forces the space to be simple, and in particular forces its fundamental group to be abelian, as in the problem of \cite[\S11.6]{Taylor2000}.
\end{corollary}

The proof of \cref{thm:A} has three steps, each of independent interest. First, Taylor identities force $W$ to be simple (\cref{thm:simple}); this is the homotopy-theoretic form of Taylor's argument that groups in Taylor varieties are abelian \cite[Theorem~5.1]{Taylor1977}. The induced operation on homotopy groups is then a linear operation $\sum_iA_ix_i$ that satisfies the Taylor identities exactly. Second, fix a prime $p$. Reducing modulo $p$ the $\Zp$-module $\bigoplus_n\pi_n(W)\otimes\Zp$ gives a finite idempotent Taylor algebra. The Barto--Kozik theorem \cite[Theorem~4.2]{BartoKozik2012} then provides a cyclic term of large prime arity $q$, whose coefficients are all $q^{-1}$ modulo $p$. Evaluating this term topologically yields a binary operation on the localization $W_{(p)}$ whose two axes are homotopy equivalences, and hence an H-structure on $W_{(p)}$ (\cref{thm:local-step}). An eigenvalue argument shows that all rational Postnikov invariants vanish (\cref{prop:rational-vanishing}). Third, we prove a local-to-global theorem.

\begin{maintheorem}[\cref{thm:LC}]\label{thm:B}
Let $W$ be a simple connected CW complex with finitely generated homotopy groups and finite Postnikov height, whose rational Postnikov invariants vanish. If $W_{(p)}$ is an H-space for every prime $p$, then $W$ is an H-space.
\end{maintheorem}

Local-to-global principles for H-spaces have a long history, from the Mislin genus of H-spaces and Zabrodsky's mixing of homotopy types to non-cancellation phenomena \cite{Mislin1971,Zabrodsky1972,Zabrodsky1974,Zabrodsky1976,HMR1972Invent,HMR1972JLMS,HiltonRoitberg1969,Stasheff1969,Wilkerson1975,McGibbon1994}. The difficulty is always compatibility: rational H-structures are not unique (\cref{ex:nonunique-rational}), so local multiplications cannot be glued blindly. We construct, inside the full $p$-local spaces, correction maps that change the $n$-th rational deviation of a multiplication by any element of an explicit full lattice while leaving all lower deviations untouched. Higher torsion obstructions to these corrections are killed by power maps. A Chinese-remainder argument then matches the local multiplications degree by degree, and a relative-cohomology argument glues them along the arithmetic square.

The remaining theorems explore the boundary of \cref{thm:A}. Without finite generation the local and rational information no longer determines the answer, but Taylor identities still control the Postnikov invariant of two-stage spaces.

\begin{maintheorem}[\cref{thm:two-stage}]\label{thm:C}
Let $1\le d<n$ and let $W$ be a simple connected CW complex whose only nonzero homotopy groups are $\pi_dW=V$, an arbitrary rational vector space, and $\pi_nW=B$, an arbitrary abelian group. Then $W$ admits a normalized Taylor operation if and only if $W$ is an H-space, if and only if its Postnikov invariant $k\in H^{n+1}(K(V,d);B)$ vanishes, if and only if $W\simeq K(V,d)\times K(B,n)$.
\end{maintheorem}

We extend this criterion to any finite number of rational lower groups in \cref{thm:rational-block}. For spaces with only rational homotopy groups the height restriction also disappears. The new ingredient is to filter the homology of a product of Eilenberg--Mac Lane spaces by the number of factors in a monomial. Nonlinear terms in maps between stages lower that number and can be treated inductively.

The obstructions in \cref{thm:C} include classes in $\Ext(\Q,\Z)$ that are invisible both rationally and at every prime. Products of rational homology spheres serve as probes for them. A factorial free resolution of $\Q$ makes such classes completely explicit.

\begin{maintheorem}[\cref{thm:factorial-examples}]\label{thm:D}
For every $d\ge1$ there is a simple connected CW complex $W_d$ with $\pi_dW_d=\Q$ for $d$ even, $\pi_dW_d=\Q^2$ for $d$ odd, $\pi_{2d}W_d=\Z$, and no other nonzero homotopy groups, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(W_d)_{(p)}$ splits as a product of Eilenberg--Mac Lane spaces for every prime $p$, and so does $(W_d)_\Q$;
\item every normalized operation on $W_d$ induces a coordinate projection on $\pi_d$;
\item consequently $W_d$ admits no normalized Taylor operation and is not an H-space.
\end{enumerate}
The Postnikov invariant of $W_d$ corresponds to the explicit class $\xi\in\Ext(\Q,\Z)$ of the extension with cocycle $u_j\mapsto(z_j-z_{j+1})/j!$, where $z_j$ is the unique integer in $[0,j!)$ that is $\equiv-1$ modulo the $2$-part of $j!$ and $\equiv0$ modulo its odd part. The same class arises as the pullback of $0\to\Z\to\prod_p\Zp\to\prod_p\Zp/\Z\to0$ along the line through the idempotent supported at $2$.
\end{maintheorem}

The coordinate in \cref{thm:D}(b) determines the free homotopy class for $d\ge2$. In degree one the other axes can carry independent classes in $\Ext^1(\Q^2,\Z)$, even for binary operations (\cref{thm:lifts-Wd}).

Thus finite generation cannot be dropped from \cref{thm:B}, even for simply connected spaces of height two. The analogous failure for infinite Postnikov height is suggested by Pan's conditional phantom-map example \cite{Pan2001}, which builds on the theory of phantom maps and the Mislin genus \cite{McGibbon1995,McGibbon1994,GrayMcGibbon1993,Gray1966,McGibbonMoller1992,HarperRoitberg1992,Roitberg1989,Zabrodsky1987,Miller1984,McGibbon1993,McGibbonRoitberg1994,Roitberg1994,Roitberg2000}. In neither case does the failure of the local-to-global principle produce a counterexample to the Taylor question: the spaces $W_d$ have no normalized Taylor operation by \cref{thm:D}, and, assuming three results stated in Pan's unrefereed preprint, neither do Pan's spaces (\cref{thm:pan}).

Two further gluing theorems need no finite type.

\begin{maintheorem}[\cref{thm:finite-prime}, \cref{cor:finite-prime-taylor}]\label{thm:E}
Let $W$ be simple, with arbitrary abelian fundamental group, and suppose there is a finite set $S$ of primes such that every element of every $\pi_nW$, $n\ge2$, has order divisible only by primes in $S$. Then $W$ is an H-space if and only if $W_{(p)}$ is an H-space for every $p\in S$. If moreover $W$ admits a normalized Taylor operation and $\bigoplus_i\pi_iW\otimes\Zp$ is a finitely generated $\Zp$-module for every $p\in S$, then $W$ is an H-space; here $\pi_1W$ may be, for example, $\Z[1/\ell:\ell\notin S]$ or $\bigoplus_{\ell\notin S}\Z/\ell$, which are not finitely generated.
\end{maintheorem}

\begin{maintheorem}[\cref{thm:compactness}, \cref{cor:compactness-taylor}]\label{thm:F}
Let $W$ be simple and suppose every finite Postnikov section $P_nW$ is an H-space. If the relative groups $E_n(W)=H^n(W\times W,W\vee W;\pi_nW)$ are finite for all $n\ge2$, then $W$ is an H-space. Consequently a space with finitely generated homotopy groups that admits a normalized Taylor operation is an H-space, without any bound on its Postnikov height, whenever no degree $n$ with $\pi_nW\otimes\Q\neq0$ is a sum of two positive degrees in which $\prod_iK(\pi_iW\otimes\Q,i)$ has nonzero rational cohomology. This holds, for instance, if all higher homotopy groups are finite, if the rational homotopy lies in an interval $[m,M]$ with $M<2m$, or if it lies in degrees $3^k$ with rank at most one in each degree.
\end{maintheorem}

If the homotopy groups through degree $b\ge1$ are rational vector spaces and each higher group is finite, a normalized Taylor operation also forces an H-structure (\cref{thm:rational-tail}). The proof separates the rational part from the finite groups before applying compactness.

The finite-homotopy-group case of the first statement is due to Klaus \cite{Klaus2003}. The method is a compactness argument with Milnor's $\varprojlim^1$ sequence \cite{Milnor1962,Jensen1972} and lifting in the Quillen model structure \cite{Quillen1967,Hovey1999,MayPonto2012}.

Finally, we analyse the most symmetric Mal'cev conditions and the limits of term extraction.

\begin{maintheorem}[\cref{sec:equal-axes}, \cref{prop:E9}]\label{thm:G}
Let $W$ be a connected CW complex, with no finiteness assumptions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $W$ has a normalized operation of arity $k\ge2$ whose $k$ axis maps are homotopic, then $W$ is an H-space, $\pi_1W$ is abelian, and multiplication by $k$ is an automorphism of every homotopy group. This applies to normalized cyclic operations, weak near-unanimity operations and means.
\item A normalized near-unanimity operation of arity at least three forces $W$ to be contractible.
\item The circle carries a normalized Mal'cev operation but no normalized cyclic or weak near-unanimity operation of any arity.
\item There is a topological abelian group $W$ with $\pi_nW\cong\Z$ for all $n\ge1$ carrying a normalized Siggers operation $t$ such that no binary term in $t$ and the basepoint has both axes homotopy equivalences.
\end{enumerate}
\end{maintheorem}

Part~(a) recovers and extends the Eckmann--Ganea--Hilton theorem \cite{EGH1962}. Part~(d) shows that the extraction of a binary term with invertible axes, which drives the proof of \cref{thm:A}, cannot work uniformly in infinite Postnikov height; the obstruction is already algebraic.

The last main theorem returns to finite complexes, which usually have infinitely many nonzero homotopy groups. A finite-dimensional complex $W$ is an H-space as soon as its Postnikov section $P_{2\dim W}W$ is one, and a normalized Taylor operation forces the homotopy groups of a finite complex to be finitely generated. Together with \cref{thm:A} this gives:

\begin{maintheorem}[\cref{thm:finite-dim}, \cref{prop:projective,prop:lens,prop:wedge}]\label{thm:H}
Let $W$ be a finite-dimensional connected CW complex with finitely generated integral homology, for instance a finite complex. Then $W$ admits a normalized Taylor operation if and only if it is an H-space, if and only if it admits a normalized Mal'cev operation, if and only if it admits a normalized Siggers operation. Consequently Taylor's problem has a positive answer for idempotent theories and finite CW complexes. In particular, for $n\ge1$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $S^n$ and $\R P^n$ admit normalized Taylor operations if and only if $n\in\{1,3,7\}$;
\item $\C P^n$, $\HH P^n$, $\mathbb OP^2$ and wedges of two or more spheres of positive dimension admit none;
\item a lens space $L^{2k+1}_m(\ell_0,\ldots,\ell_k)$ with $m\ge2$ admits one if and only if $k=0$, or $m=2$ and $2k+1\in\{3,7\}$.
\end{enumerate}
\end{maintheorem}

For idempotent theories and finite complexes, \cref{thm:H} recovers all seven cases of Taylor's incompatibility theorem \cite[Theorem~1]{Taylor2000} (\cref{cor:taylor-recovered}); the projective spaces $\C P^n$ and $\HH P^n$ with $n\ge2$ and $\mathbb OP^2$ in~(b), and the lens spaces in~(c) with $k\ge1$ and $m\ge3$ odd or divisible by~$4$, are not covered by that theorem. By \cref{prop:closure}, the existence of normalized Taylor operations is also inherited by homotopy retracts and finite products, so for instance no space of the form $S^2\vee Y$ admits one, whatever $Y$ is. Combined with \cref{thm:G}(a) and Borel's structure theorem for Hopf algebras over finite fields, \cref{thm:H} also shows that a finite complex with a normalized cyclic, weak near-unanimity or mean operation is contractible (\cref{cor:equal-axes-finite}), extending classical results on means on compact polyhedra \cite{Eckmann1954,EGH1962,Hilton1997}. Finally, by Ol\v{s}\'ak's theorem \cite{Olsak2017}, every space with a normalized Taylor operation, with no finiteness assumption, also admits a normalized operation satisfying Ol\v{s}\'ak's two six-variable identities (\cref{prop:olsak}).

\subsection{Relation to previous work}

The interplay between equations and topology has been studied from several directions: Taylor's interpretability lattice and clones of spaces \cite{Taylor1973,Taylor1975,Taylor1986,GarciaTaylor1984,Neumann1974}, equations on intervals \cite{Taylor2006,Taylor2009}, topological Birkhoff theorems for oligomorphic clones \cite{BodirskyPinsker2015,BPP2021,BartoPinsker2016,Bodirsky2021}, and the use of finite posets and topological spaces in locally finite varieties \cite{LaroseZadori2005,LaroseZadori2006}. Our use of cyclic terms is in the spirit of the absorption theory of Barto and Kozik \cite{BartoKozik2012,BartoKozik2017,BartoKozik2010,BKS2015} and of the minion-homomorphism viewpoint \cite{BOP2018,BBKO2021}, but only the existence of a cyclic term in a finite idempotent Taylor algebra is needed.

On the homotopy side, the H-space property of Postnikov pieces has been studied through $k$-invariants \cite{Kahn1963,ArlettazPointetTischler1999,Copeland1959,ArkowitzCurjel1967} and through Postnikov approximations \cite{Klaus2003,Pan2001,HarperRoitberg1992}. The arithmetic square for nilpotent spaces goes back to Sullivan, Bousfield--Kan and Hilton--Mislin--Roitberg \cite{Sullivan1974,Sullivan2005,BousfieldKan1972,HMR1975,HMR1972Bull,MNT1971,Bousfield1975}; we use the formulation of May and Ponto \cite{MayPonto2012}, with a product of rationalizations as the common target. Rational homotopy theory \cite{Sullivan1977,Quillen1969,FHT2001,GriffithsMorgan2013} enters only through the cohomology of rational Eilenberg--Mac Lane spaces and the splitting of rational H-spaces of finite type \cite[Theorem~9.1.1]{MayPonto2012}.

For finite complexes, the primewise criterion for the H-space property is classical \cite{Sullivan2005,Zabrodsky1976}. Our arithmetic argument concerns finite Postnikov height, which allows cells in unbounded dimensions. The proof below gives the correction lattices explicitly. It uses neither an effective presentation of the invariants nor a uniform algorithm for map extension. For the distinct algorithmic questions about computing Postnikov stages and extending maps, see \cite{Brown1957,Sergeraert1994,KMS2013,CKMVW2014,CKMSVW2014,CKMVW2014DCG,FilakovskyVokrinek2020}.

\subsection{Organization}

\Cref{sec:prelim} fixes conventions, strict Eilenberg--Mac Lane models, deviation groups of multiplications, Postnikov towers and localization. \Cref{sec:basic} proves simplicity and the easy implications of \cref{thm:A}. \Cref{sec:equal-axes} treats equal-axis operations. \Cref{sec:local} contains the local step via cyclic terms and the vanishing of rational invariants. \Cref{sec:LC} proves \cref{thm:B}, and \cref{sec:proofA} completes \cref{thm:A}. \Cref{sec:classical} discusses the classical Mal'cev conditions and characterizes the idempotent theories that force contractibility, and \cref{sec:cp} decides all four conditions of \cref{thm:A} for an explicit family of two-stage spaces over $K(\Z,2)$. \Cref{sec:two-stage} proves \cref{thm:C}, \cref{sec:factorial} constructs the examples of \cref{thm:D}, \cref{sec:finite-prime} proves \cref{thm:E}, and \cref{sec:compactness} proves \cref{thm:F}. \Cref{sec:clones} reformulates the main results in terms of homotopy clones and proves closure properties. \Cref{sec:spheres} proves \cref{thm:H} and treats spheres, projective spaces, lens spaces and wedges, and compares the results with Taylor's incompatibility theorem. \Cref{sec:limits} contains the Siggers example and the analysis of Pan's spaces. \Cref{sec:open} collects examples, the history of the problem and open problems. \Cref{app:arith} records the exact arithmetic computations for the factorial class, and \cref{app:E9} the computer search for binary terms in truncations of the Siggers example.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{ssec:conventions}

All spaces are pointed and, unless said otherwise, have the homotopy type of connected CW complexes. We choose CW models with a single zero-cell as basepoint \cite[Proposition~4.13]{Hatcher2002}. Products are formed in the category of compactly generated spaces \cite{Steenrod1967}. The product of two CW complexes then carries the product cell structure \cite[Theorem~A.6]{Hatcher2002}, and $W\vee W\subset W\times W$ is a subcomplex. In particular all wedge inclusions are cofibrations and have the homotopy extension property \cite[Proposition~0.16]{Hatcher2002}. A compact subset of a CW complex lies in a finite subcomplex \cite[Proposition~A.1]{Hatcher2002}. Maps of spheres, homotopies between them and singular chains therefore always factor through finite subcomplexes. We use this repeatedly to compute homotopy and homology of colimits such as telescopes and weak products.

Homotopies in operation identities and normalization may be free throughout. Elsewhere maps and homotopies are pointed unless specified otherwise. Homotopy groups of products are products of homotopy groups, $\pi_n(W^a)=\pi_n(W)^a$, with the coordinate inclusions $\iota_j\colon W\to W^a$ inducing the summand inclusions. For a CW complex, Whitehead's theorem \cite[Theorem~4.5]{Hatcher2002} says that a map inducing isomorphisms on all homotopy groups is a homotopy equivalence; since our CW complexes are connected with a zero-cell basepoint, the inverse and the homotopies may be taken pointed.

A connected space $W$ is \emph{simple} if $\pi_1W$ is abelian and acts trivially on $\pi_nW$ for all $n\ge2$. Simple spaces are nilpotent, so the localization theory of \cite[Chapters~5--6]{MayPonto2012} and \cite{HMR1975} applies to them. For a set of primes $T$ we write $\Z_T$ for the subring of $\Q$ of fractions whose denominators are prime to every prime in $T$. Thus $\Z_{(p)}=\Z_{\{p\}}$ is the local ring at $p$ and never the ring of $p$-adic integers. For a finite set $S$ of primes we write $\Z[S^{-1}]$ for the ring obtained by inverting the primes in $S$.

\subsection{Strict Eilenberg--Mac Lane models}\label{ssec:EM}

Whenever differences of maps into Eilenberg--Mac Lane spaces are formed, we use the following strict models.

\begin{construction}\label{con:EM}
For an abelian group $M$ and $n\ge1$ let $\K(M,n)$ be the simplicial abelian group whose $q$-simplices are the normalized simplicial $n$-cocycles on the standard simplex,
\[
\K(M,n)_q=Z^n(\Delta[q];M).
\]
An element is an $M$-valued function $c$ on strictly increasing lists of $n+1$ vertices of $\Delta[q]$ satisfying $\sum_{i=0}^{n+1}(-1)^ic(v_0,\ldots,\widehat{v_i},\ldots,v_{n+1})=0$. Simplicial operators act by pullback along order-preserving vertex maps; a list with a repeated vertex contributes zero. Addition is pointwise.
\end{construction}

By May's theory of simplicial objects \cite{May1967}, the simplicial homotopy group of $\K(M,n)$ is $M$ in degree $n$ and zero otherwise \cite[Theorem~23.9]{May1967}. These groups agree with the homotopy groups of the geometric realization \cite[Theorems~16.1 and~16.6]{May1967}, and the realization is a CW complex \cite[Theorem~14.1]{May1967}. Realization preserves finite products in compactly generated spaces \cite[Theorem~14.3]{May1967}, \cite{Milnor1957}; for countable $M$ see also \cite[Corollary~14.6]{May1967}. Consequently $K(M,n)=|\K(M,n)|$ is a topological abelian group, every coefficient homomorphism $M\to M'$ realizes to a continuous homomorphism, and every identity between abelian group operations holds strictly after realization. Further background on simplicial methods is in \cite{Kan1958,Curtis1971,GoerssJardine1999}, and on Eilenberg--Mac Lane spaces in \cite{EilenbergMacLane1945,EilenbergMacLane1953,EilenbergMacLane1954,Serre1953,DoldThom1958}.

For a CW complex $Y$ we use representability of cohomology,
\begin{equation}\label{eq:representability}
[Y,K(M,n)]_*\cong\wt H^n(Y;M),
\end{equation}
which is natural in $Y$ and $M$ \cite[Theorem~4.57]{Hatcher2002}, \cite[(3.4.1)]{MayPonto2012}, \cite{Brown1962}. The fundamental class $\iota_n\in H^n(K(M,n);M)$ corresponds to the identity. For a connected $Y$ and $n=1$ this gives $[Y,K(M,1)]_*\cong\Hom(\pi_1Y,M)$, by the universal coefficient theorem and $H_1(Y)=\pi_1(Y)^{\mathrm{ab}}$ \cite[Theorems~2A.1 and~3.2]{Hatcher2002}. For $(n-1)$-connected $Y$ with $n\ge2$ the Hurewicz theorem \cite[Theorem~4.32]{Hatcher2002} gives $[Y,K(M,n)]_*\cong\Hom(\pi_nY,M)$. In both cases the bijection sends a map to its induced homomorphism on $\pi_n$.

We use the universal coefficient sequence in the form
\begin{equation}\label{eq:UCT}
0\lra\Ext^1_\Z(H_{j-1}(X;\Z),C)\lra H^j(X;C)\lra\Hom_\Z(H_j(X;\Z),C)\lra0,
\end{equation}
natural in $X$ and $C$, with no finiteness assumption on $X$ or $C$ \cite[Theorem~3.2]{Hatcher2002}, \cite{MacLane1963,Weibel1994}.

\subsection{Operations, minors and identities}\label{ssec:operations}

\begin{definition}\label{def:operation}
Let $W$ be a space and $a\ge1$. An \emph{$a$-ary operation} on $W$ is a map $t\colon W^a\to W$. For $m\ge1$ and a word $w=(w_1,\ldots,w_a)\in\{1,\ldots,m\}^a$ let $d_w\colon W^m\to W^a$ be the map whose $i$-th coordinate is the projection to the $w_i$-th factor, and call $t^w=t\circ d_w$ the \emph{minor} of $t$ along $w$. We write words in letters $x,y,z,\ldots$ rather than numbers. An \emph{identity} $t^u\approx t^v$ \emph{holds up to homotopy} if $t^u$ and $t^v$ are freely homotopic, and \emph{holds up to pointed homotopy} if they are pointed homotopic.
\end{definition}

The \emph{axis maps} of $t$ are the maps $\alpha_j=t\circ\iota_j\colon W\to W$, $1\le j\le a$, where $\iota_j$ inserts its argument in position $j$ and the basepoint elsewhere. The diagonal minor $t\circ\Delta$ is the minor along the constant word.

\begin{definition}\label{def:conditions}
An operation $t\colon W^a\to W$ is
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{normalized} if $t\Delta\simeq\mathrm{id}_W$;
\item \emph{Taylor} if for each $i\in\{1,\ldots,a\}$ there are words $u,v\in\{x,y\}^a$ with $u_i\ne v_i$ and $t^u\simeq t^v$;
\item \emph{Mal'cev} if $a=3$ and $t(x,y,y)\simeq x\simeq t(y,y,x)$;
\item \emph{Siggers} if $a=4$ and $t(r,a,r,e)\simeq t(a,r,e,a)$ as maps $W^3\to W$;
\item \emph{cyclic} if $a\ge2$ and $t(x_1,x_2,\ldots,x_a)\simeq t(x_2,\ldots,x_a,x_1)$;
\item a \emph{weak near-unanimity} (WNU) operation if $a\ge2$ and the $a$ binary minors obtained by placing $y$ in one position and $x$ in all other positions are all homotopic;
\item a \emph{near-unanimity} (NU) operation if $a\ge3$ and each of these minors is homotopic to the projection $(x,y)\mapsto x$;
\item a \emph{mean} if $a\ge2$ and it is normalized and invariant up to homotopy under all permutations of its arguments;
\item an \emph{equal-axis} operation if $a\ge2$ and its axis maps $\alpha_1,\ldots,\alpha_a$ are all freely homotopic.
\end{enumerate}
\end{definition}

These are homotopy versions of standard Mal'cev conditions \cite{Malcev1954,Taylor1973,Pixley1963,Jonsson1967,Day1969,HagemannMitschke1973,Gumm1983,FreeseMcKenzie1987,HobbyMcKenzie1988,KearnesKiss2013,FMMT2022}. In the algebraic setting the Siggers identity is $s(r,a,r,e)\approx s(a,r,e,a)$ \cite{KMM2014}, a reformulation of Siggers' six-ary identity \cite{Siggers2010}; textbook accounts are \cite{BurrisSankappanavar1981,Bergman2012,BKW2017}. Normalization is essential: the constant map to the basepoint satisfies conditions (2), (4), (5), (6) and (9). A normalized Mal'cev operation is Taylor, because $t(x,y,y)\simeq t(x,x,x)$ separates positions $2$ and $3$, while $t(y,y,x)\simeq t(x,x,x)$ separates positions $1$ and $2$. A normalized Siggers operation is Taylor (\cref{lem:siggers-taylor}).

\begin{remark}\label{rem:pointed}
If $t$ is any operation, a path in $W$ from $t(*,\ldots,*)$ to $*$ and the homotopy extension property for $(W^a,\{*\})$ produce a pointed operation freely homotopic to $t$. Free homotopies between minors remain free homotopies. In \cref{sec:basic} we show that for normalized Taylor operations the free homotopies may be replaced by pointed ones as far as all induced maps on homotopy groups are concerned. All hypotheses in our theorems are stated for free homotopies, the weaker requirement.
\end{remark}

\subsection{From equational theories to operations}\label{ssec:theories}

Let $\Sigma$ be a set of equations in a language with operation symbols $F_\tau$ of finite arities. We say that $W$ is \emph{compatible with $\Sigma$ up to homotopy} if there are maps $F_\tau^W\colon W^{n(\tau)}\to W$ such that, for every equation $\sigma\approx\sigma'$ in $\Sigma$ in variables $x_1,\ldots,x_m$, the two term maps $\sigma^W,\sigma'^W\colon W^m\to W$ are homotopic. The theory $\Sigma$ is \emph{idempotent} if it proves $F_\tau(x,\ldots,x)\approx x$ for every symbol.

\begin{proposition}\label{prop:theory-to-operation}
Let $\Sigma$ be idempotent. The following are equivalent: \textup{(a)} $\Sigma$ is not undemanding; \textup{(b)} $\Sigma$ is not $q$-undemanding for any $q\ge1$; \textup{(c)} the variety defined by $\Sigma$ has a Taylor term. If these hold and $W$ is compatible with $\Sigma$ up to homotopy, then $W$ admits a normalized Taylor operation.
\end{proposition}

\begin{proof}
Because $\Sigma$ is idempotent, no symbol can be interpreted by a constant on a set with at least two elements. Hence $\Sigma$ is undemanding exactly when the variety $\mathcal V$ of $\Sigma$ contains a projection algebra with at least two elements. By Taylor's theorem \cite[Corollaries~5.2 and~5.3]{Taylor1977}, an idempotent variety has no nontrivial projection algebra if and only if it has a Taylor term. This proves (a)$\Leftrightarrow$(c). Trivially (b)$\Rightarrow$(a), since $1$-undemanding means undemanding.

For (c)$\Rightarrow$(b), suppose $\Sigma$ is satisfied on $A=B^q$, $|A|\ge2$, by operations whose components $\pi_kF_\tau\colon B^{qn(\tau)}\to B$ are projections or constants. Idempotence rules out constants and forces the component $\pi_kF_\tau$ to be the projection onto the $k$-th coordinate of some argument $j_k(\tau)$. Term operations built from such operations have the same form, so the Taylor term $t$ of arity $a$ satisfies $\pi_k t(x_1,\ldots,x_a)=\pi_k(x_{j_k})$ for some function $k\mapsto j_k\in\{1,\ldots,a\}$. Fix $k$ and put $i=j_k$. The Taylor identity $t(u)\approx t(v)$ at position $i$ holds in $A$; taking its $k$-th component gives $\pi_k(u_i)=\pi_k(v_i)$ as functions of $(x,y)\in A^2$. Since $u_i\ne v_i$ and $|B|\ge2$, this is false. Hence (b) holds.

Finally assume (c) and let $t$ be a Taylor term. Birkhoff's completeness theorem \cite{Birkhoff1935}, \cite[\S II.14]{BurrisSankappanavar1981} says that every identity valid in $\mathcal V$ is derivable from $\Sigma$ by reflexivity, symmetry, transitivity, substitution of terms for variables and replacement of subterms. Each of these rules preserves the relation ``the two term maps are homotopic'', because homotopy is an equivalence relation compatible with composition and with products of maps. Hence every consequence of $\Sigma$ holds up to homotopy in $W$. In particular the term map $t^W$ satisfies $t^W\Delta\simeq\mathrm{id}$ and the Taylor identities up to homotopy.
\end{proof}

\begin{remark}\label{rem:strict}
Strict compatibility implies compatibility up to homotopy, so \cref{prop:theory-to-operation} applies to any space with continuous operations satisfying $\Sigma$. The argument for (c)$\Rightarrow$(b) shows that for idempotent theories the hypothesis of \cref{prob:taylor} is equivalent to the existence of a Taylor term. Without idempotence, demanding theories need not force anything: Taylor's equation $F(F(x,y),F(y,x))\approx y$ is demanding but compatible with the square of the figure eight \cite[\S\S2.3 and~11.5]{Taylor2000}.
\end{remark}

\subsection{H-structures and deviations}\label{ssec:H}

An \emph{H-structure} on $Y$ is a map $\mu\colon Y\times Y\to Y$ whose restriction to $Y\vee Y$ is pointed homotopic to the fold map $\nabla$. No associativity or commutativity is assumed \cite{Stasheff1970,Zabrodsky1976,Arkowitz2011}. By the homotopy extension property for $(Y\times Y,Y\vee Y)$ we may replace $\mu$ by a homotopic map with $\mu|_{Y\vee Y}=\nabla$ exactly; we then say that $\mu$ has a \emph{strict unit}. If $e\colon Y\to Y'$ is a homotopy equivalence with homotopy inverse $h$, then $e\mu(h\times h)$ is an H-structure on $Y'$; H-structures, and normalized operations satisfying given identities, transfer along homotopy equivalences in this way.

\begin{lemma}\label{lem:rel-inject}
Let $Y$ be connected, $B=Y\times Y$, $A=Y\vee Y$, and let $M$ be an abelian group. For every $n\ge1$ the map $H^n(B,A;M)\to H^n(B;M)$ is injective, with image the kernel of restriction to $A$. Moreover $H^n(B,A;M)\cong\wt H^n(Y\sm Y;M)$.
\end{lemma}

\begin{proof}
For $k>0$, $H^k(A;M)=H^k(Y;M)\oplus H^k(Y;M)$, and a pair $(u,v)$ is the restriction of $\pr_1^*u+\pr_2^*v$; in degree zero restriction is an isomorphism because $A$ and $B$ are connected. So restriction $H^{k}(B;M)\to H^k(A;M)$ is onto in all degrees, the connecting maps vanish, and the long exact sequence of the pair gives the assertion. The last isomorphism holds because $(B,A)$ is a CW pair with quotient $Y\sm Y$.
\end{proof}

\begin{lemma}\label{lem:torsor}
Let $Y$, $B$, $A$ be as in \cref{lem:rel-inject}, fix $a\colon A\to K(M,n)$ and a map $f_0\colon B\to K(M,n)$ extending $a$. Homotopy classes relative to $A$ of extensions of $a$ form a torsor under $\wt H^n(Y\sm Y;M)$. Two extensions with the same cohomology class in $H^n(B;M)$ are homotopic relative to $A$. For a finite product of Eilenberg--Mac Lane targets the same holds coordinatewise.
\end{lemma}

\begin{proof}
In the strict model of \cref{con:EM} the pointwise difference $f-f_0$ of two extensions vanishes on $A$ and factors through $B/A=Y\sm Y$; conversely, adding to $f_0$ a pointed map $B/A\to K(M,n)$ gives an extension. These constructions are mutually inverse on maps and on homotopies relative to $A$, and \eqref{eq:representability} identifies pointed homotopy classes $Y\sm Y\to K(M,n)$ with $\wt H^n(Y\sm Y;M)$. If $f$ and $f_0$ have the same absolute class, then the relative class of $f-f_0$ maps to zero in $H^n(B;M)$, hence is zero by \cref{lem:rel-inject}. A nullhomotopy of $f-f_0$ on the quotient, added to $f_0$, is a homotopy relative to $A$.
\end{proof}

\begin{definition}\label{def:deviation}
Let $G=\prod_{i=1}^NK(V_i,i)$ with strict models, and let $\iota_i\in H^i(G;V_i)$ be the class of the $i$-th projection. For a multiplication $\nu$ on $G$ with strict unit, the \emph{$i$-th deviation} of $\nu$ is the unique class $\delta_i(\nu)\in D_i(G)=\wt H^i(G\sm G;V_i)$ whose image in $H^i(G\times G;V_i)$ is $\nu^*\iota_i-\pr_1^*\iota_i-\pr_2^*\iota_i$.
\end{definition}

By \cref{lem:torsor}, unital multiplications on $G$ up to homotopy relative to the wedge are in bijection with tuples $(\delta_1,\ldots,\delta_N)\in\bigoplus_iD_i(G)$, the coordinatewise sum corresponding to the zero tuple. Every tuple is realized: represent $\delta_i$ by a map $c_i\colon G\sm G\to K(V_i,i)$ and put $\nu_i(x,y)=x_i+y_i+c_i(x\sm y)$.

\subsection{Postnikov towers}\label{ssec:postnikov}

A simple space $W$ has a Postnikov tower of principal fibrations \cite[Theorem~3.2.1 and Lemma~3.4.2]{MayPonto2012}, \cite{Whitehead1978,Spanier1966}: spaces $P_nW$ with maps $q_n\colon W\to P_nW$ inducing isomorphisms on $\pi_i$ for $i\le n$, $\pi_i(P_nW)=0$ for $i>n$, and fibrations $p_n\colon P_nW\to P_{n-1}W$ with fibre $K(\pi_nW,n)$. Each $p_n$ is, up to equivalence over $P_{n-1}W$, the homotopy fibre of a map $\kappa_n\colon P_{n-1}W\to K(\pi_nW,n+1)$ whose class $k_n\in H^{n+1}(P_{n-1}W;\pi_nW)$ is the $n$-th Postnikov invariant. We use the path model
\begin{equation}\label{eq:path-model}
P_nW=\{(y,\gamma):y\in P_{n-1}W,\ \gamma\colon I\to K(\pi_nW,n+1),\ \gamma(0)=\kappa_n(y),\ \gamma(1)=*\}.
\end{equation}
A map $g\colon Z\to P_{n-1}W$ lifts to $P_nW$ if and only if $g^*k_n=0$, and a pointed nullhomotopy of $\kappa_ng$ is exactly a lift. If $k_n=0$, a chosen nullhomotopy $N$ of $\kappa_n$ gives inverse homotopy equivalences $(y,\gamma)\mapsto(y,N(y,-)^{-1}*\gamma)$ and $(y,\omega)\mapsto(y,N(y,-)*\omega)$ between $P_nW$ and $P_{n-1}W\times\Omega K(\pi_nW,n+1)\simeq P_{n-1}W\times K(\pi_nW,n)$. We say $W$ has \emph{finite height} if $\pi_iW=0$ for $i$ large; then $W\simeq P_NW$ for some $N$. The \emph{rational Postnikov invariants} of $W$ are the images of the $k_n$ in $H^{n+1}(P_{n-1}W;\pi_nW\otimes\Q)$.

\begin{lemma}\label{lem:smash-connectivity}
Let $Y$ be a connected CW complex, $M$ an abelian group and $n\ge1$. The Postnikov map induces an isomorphism $\wt H^n(P_{n-1}Y\sm P_{n-1}Y;M)\to\wt H^n(Y\sm Y;M)$ and an injection in degree $n+1$.
\end{lemma}

\begin{proof}
Build a model $Q$ of $P_{n-1}Y$ from a one-zero-cell model of $Y$ by attaching $(n+1)$-cells to kill $\pi_nY$, then $(n+2)$-cells to kill the next homotopy group, and so on \cite[Example~4.16]{Hatcher2002}. Every cell of $Q\sm Q$ not in $Y\sm Y$ is a product of a new cell, of dimension at least $n+1$, with a positive-dimensional cell, so it has dimension at least $n+2$. The relative cellular cochains of $(Q\sm Q,Y\sm Y)$ vanish through degree $n+1$, so the relative cohomology vanishes in degrees $\le n+1$, and the long exact sequence gives the claim.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $W$ be a connected CW complex, $n\ge1$, and $r\ge1$. Composition with $q_n^r\colon W^r\to(P_nW)^r$ induces bijections on free and on pointed homotopy classes
\[
[(P_nW)^r,P_nW]\lra[W^r,P_nW].
\]
Consequently every operation $t$ on $W$ determines a unique homotopy class of operations $t_n$ on $P_nW$ with $t_nq_n^r\simeq q_nt$; every identity between minors satisfied by $t$ up to homotopy is satisfied by $t_n$, and $t_n$ is normalized if $t$ is.
\end{lemma}

\begin{proof}
Build $P_nW$ from $W$ by attaching cells of dimensions at least $n+2$ \cite[Example~4.16]{Hatcher2002}. Then $(P_nW)^r$ is obtained from $W^r$ by attaching product cells containing at least one new factor, hence of dimension at least $n+2$. Obstructions to extending a map from $W^r$ over a $d$-cell lie in $\pi_{d-1}(P_nW)=0$, and obstructions to extending a homotopy lie in $\pi_d(P_nW)=0$, since $d\ge n+2$. This gives surjectivity and injectivity, for free and pointed maps alike. The operation $t_n$ is the class corresponding to $q_nt$. For a word $w$ we have $t_nd_wq_n^2=t_nq_n^rd_w\simeq q_ntd_w$. Hence $t^u\simeq t^v$ implies $t_n^uq_n^2\simeq t_n^vq_n^2$, and therefore $t_n^u\simeq t_n^v$ by the bijection for $r=2$. Similarly $t_n\Delta q_n\simeq q_nt\Delta\simeq q_n=\mathrm{id}\circ q_n$ gives $t_n\Delta\simeq\mathrm{id}$ by the bijection for $r=1$.
\end{proof}

\subsection{Localization}\label{ssec:localization}

For a nilpotent space $W$ and a set of primes $T$ there is a localization $\ell\colon W\to W_T$ \cite[Theorem~6.1.2]{MayPonto2012}, \cite{HMR1975,Sullivan2005,BousfieldKan1972}. We use the following facts, all without finiteness assumptions: a nilpotent space is $T$-local if and only if its homotopy groups are $T$-local (for abelian groups, equivalently $\Z_T$-modules) \cite[Theorem~6.1.1]{MayPonto2012}; a map from $W$ to a $T$-local nilpotent space is a localization if and only if it induces localization on all homotopy groups, and then it is initial among maps to $T$-local spaces \cite[Theorem~6.1.2]{MayPonto2012}; localization induces localization on homology; and it preserves finite products and homotopy fibre squares of connected nilpotent spaces \cite[Propositions~6.2.3 and~6.2.5]{MayPonto2012}. In particular localization carries H-structures and normalized operations satisfying identities to H-structures and normalized operations satisfying the same identities. We write $W_{(p)}$ for localization at $\{p\}$ and $W_\Q$ for rationalization.

\begin{lemma}\label{lem:base-change}
Let $R$ be a localization of $\Z$, let $X$ be a CW complex with finitely generated $R$-modules $H_i(X;R)$, and let $M$ be a finitely generated $R$-module. Then each $H^j(X;M)$ is a finitely generated $R$-module and $H^j(X;M)\otimes_RR'\to H^j(X;M\otimes_RR')$ is an isomorphism for every further localization $R'$ of $R$, in particular for $R'=\Q$. A class with zero image in rational cohomology is torsion; if $R=\Zp$ it has finite $p$-power order.
\end{lemma}

\begin{proof}
Let $C_*$ be the cellular chain complex with coefficients in $R$, a principal ideal domain. The boundaries $B_{i-1}\subset C_{i-1}$ are free, so $C_i\cong Z_i\oplus B_{i-1}$, and one obtains the natural exact sequence
\[
0\to\Ext^1_R(H_{j-1}(X;R),M)\to H^j(X;M)\to\Hom_R(H_j(X;R),M)\to0.
\]
For a finitely generated $R$-module $H$, decompose $H$ into copies of $R$ and of $R/(c)$. Then $\Hom_R(R,M)=M$, $\Ext_R^1(R,M)=0$, $\Hom_R(R/(c),M)=M[c]$ and $\Ext^1_R(R/(c),M)=M/cM$. These are finitely generated and commute with the exact functor $-\otimes_RR'$ summand by summand. Comparing the sequences for $M$ and $M\otimes_RR'$ via the five lemma gives the isomorphism. The kernel of $N\to N\otimes_R\Q$ is the torsion of $N$, and in a finitely generated $\Zp$-module torsion elements are killed by powers of $p$.
\end{proof}

By \cite[Theorems~4.5.2 and~6.1.4]{MayPonto2012}, a simple space whose homotopy groups are finitely generated over $R$ has finitely generated $R$-homology in every degree, so \cref{lem:base-change} applies to it and to its finite products.

\begin{lemma}\label{lem:local-simple}
A localization of a simple space is simple.
\end{lemma}

\begin{proof}
Let $R=\Z_T$ and $A_i=\pi_iW$. The localized space has homotopy groups $A_i\otimes R$, and its fundamental group $A_1\otimes R$ is abelian. Its action on $A_i\otimes R$ is nilpotent, since the localization is nilpotent. Automorphisms of $R$-local abelian groups are $R$-linear, and the image of $A_1$ acts trivially on the image of $A_i$, hence on all of $A_i\otimes R$. For $g\in A_1\otimes R$ choose $s$ invertible in $R$ with $sg$ in the image of $A_1$. If $T_g$ is the action of $g$, then $T_g^s=1$ and $U=T_g-1$ is nilpotent. Hence $0=T_g^s-1=U(s+\binom s2U+\cdots+U^{s-1})$. The second factor is $s$ times a unipotent operator and therefore invertible, so $U=0$.
\end{proof}

\subsection{Abelian groups}\label{ssec:abelian}

We collect the algebra of rational vector spaces and $\Ext$ used in \cref{sec:two-stage,sec:factorial}; references are \cite{Fuchs2015,MacLane1963,Weibel1994}.

\begin{lemma}\label{lem:D+R}
Every abelian group $B$ decomposes as $B=D\oplus R$ with $D$ divisible, hence injective, and $R$ without nonzero divisible subgroups. Consequently $\Hom(U,R)=0$ for every rational vector space $U$ and $\Ext^1(U,D)=0$ for every abelian group $U$.
\end{lemma}

\begin{proof}
The sum $D$ of all divisible subgroups is divisible. Divisible groups are injective by Baer's criterion, proved by Zorn's lemma \cite{Fuchs2015}; extending $\mathrm{id}_D$ to $B$ gives a retraction with kernel $R$. A divisible subgroup of $R$ lies in $D\cap R=0$. The image of a homomorphism from a rational vector space is divisible, which gives $\Hom(U,R)=0$, and injectivity of $D$ gives $\Ext^1(U,D)=0$.
\end{proof}

\begin{lemma}[Factorial resolution]\label{lem:factorial}
Let $F=\bigoplus_{j\ge1}\Z e_j$ and $\epsilon\colon F\to\Q$, $\epsilon(e_j)=1/j!$. Then $\epsilon$ is onto and its kernel is free on $u_j=e_j-(j+1)e_{j+1}$, $j\ge1$.
\end{lemma}

\begin{proof}
Every rational number is an integer multiple of some $1/j!$, so $\epsilon$ is onto, and $\epsilon(u_j)=0$. Modulo the subgroup generated by the $u_j$, an element supported on $e_1,\ldots,e_N$ is congruent to some $ce_N$; if it lies in the kernel then $c/N!=0$, so the $u_j$ generate the kernel. In a relation $\sum_{j\le N}c_ju_j=0$ with $c_N\ne0$, the coefficient of $e_{N+1}$ is $-(N+1)c_N\ne0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:Ext-rational}
For every rational vector space $U$ and abelian group $C$, the groups $\Ext^1(\Q,C)$ and $\Hom(\Q,C)$ are rational vector spaces via precomposition, and there are isomorphisms natural in $U$ and $C$,
\[
\Ext^1(U,C)\cong\Hom_\Q(U,\Ext^1(\Q,C)),\qquad\Hom(U,C)\cong\Hom_\Q(U,\Hom(\Q,C)).
\]
\end{lemma}

\begin{proof}
Precomposition with multiplication by $a\in\Q^\times$ on $\Q$ is invertible and functorial, which gives the vector space structures. For $u\in U$ let $\alpha_u\colon\Q\to U$ be $q\mapsto qu$; the assignment $\xi\mapsto(u\mapsto\alpha_u^*\xi)$ is $\Q$-linear in $u$ because $\alpha_{u+v}=\alpha_u+\alpha_v$ and $\alpha_{au}=\alpha_u\circ(a\cdot)$. Choose a basis of $U$. The direct sum of copies of the resolution of \cref{lem:factorial} is a free resolution of $U$, and $\Ext^1(U,C)$ is the cokernel of the restriction map $\Hom(F_U,C)\to\Hom(L_U,C)$. This map is a product over the basis of the corresponding maps for $\Q$, so its cokernel is the product of the cokernels, which is the claimed $\Hom_\Q(U,\Ext^1(\Q,C))$. Naturality follows from the basis-free description via the $\alpha_u$. The statement for $\Hom$ is similar and simpler: $h\mapsto(u\mapsto(q\mapsto h(qu)))$ is inverse to evaluation at $1$.
\end{proof}

The group $\Ext^1(\Q,\Z)$ is a rational vector space of dimension $2^{\aleph_0}$; Wiegold showed that it is isomorphic to the additive group of the real numbers \cite{Wiegold1969}. For a description through derived limits, see Jensen \cite{Jensen1972}. Its elements are invisible to rational and to prime-local information in the following sense: $\Ext^1(\Q,\Q)=0$, since $\Q$ is injective, and the image of any class in $\Ext^1(\Q,\Zp)$ may vanish for every $p$ while the class itself is nonzero (\cref{lem:xi}).

\section{First consequences of Taylor identities}\label{sec:basic}

\subsection{Induced maps of freely homotopic maps}

Let $f,g\colon X\to W$ be pointed maps from a connected CW complex, and let $H\colon X\times I\to W$ be a free homotopy from $f$ to $g$. The track $\gamma(s)=H(*,s)$ is a loop at the basepoint. For $\sigma\colon S^n\to X$ the map $H\circ(\sigma\times\mathrm{id})$ is a free homotopy from $f\sigma$ to $g\sigma$ with track $\gamma$, so by the definition of the action of the fundamental group on homotopy groups \cite[\S4.1]{Hatcher2002}, \cite{Whitehead1978},
\begin{equation}\label{eq:free-change}
g_*=c_\gamma\circ f_*\colon\pi_1X\to\pi_1W,\qquad g_*=\rho(\gamma)\circ f_*\colon\pi_nX\to\pi_nW\quad(n\ge2),
\end{equation}
where $c_\gamma$ is conjugation by $[\gamma]^{\pm1}$ and $\rho$ denotes the action of $\pi_1W$, with a convention fixed once and for all. In particular, if $W$ is simple then freely homotopic pointed maps induce the same homomorphisms on all homotopy groups.

Let $t\colon W^a\to W$ be a pointed operation; by \cref{rem:pointed} every operation is freely homotopic to a pointed one. Write $G=\pi_1W$, let $\phi_j\colon G\to G$ be induced by the axis map $\alpha_j=t\iota_j$, and for $n\ge2$ let $T_j=T_j^{(n)}\colon\pi_nW\to\pi_nW$ be induced by $\alpha_j$. Since $t_*\colon G^a\to G$ is a homomorphism and every tuple is the product of its coordinate tuples,
\begin{equation}\label{eq:linear-pi1}
t_*(g_1,\ldots,g_a)=\phi_1(g_1)\phi_2(g_2)\cdots\phi_a(g_a),
\end{equation}
and the images $\phi_i(G)$ and $\phi_j(G)$ commute elementwise for $i\neq j$, because the coordinate subgroups of $G^a$ commute. For $n\ge2$,
\begin{equation}\label{eq:linear-pin}
t_*(v_1,\ldots,v_a)=\sum_{j=1}^aT_jv_j.
\end{equation}
For a word $w\in\{x,y\}^a$ and $U_w=\{j:w_j=x\}$, the restriction of the minor $t^w$ to the first axis $W\times\{*\}$ induces $g\mapsto\prod_{j\in U_w}\phi_j(g)$ on $\pi_1$, with the factors in increasing order of $j$, and $\sum_{j\in U_w}T_j$ on $\pi_n$.

\subsection{Simplicity}

The following theorem is the homotopy version of Taylor's theorem that every group in an idempotent Taylor variety is abelian \cite[Theorem~5.1 and Corollary~5.3]{Taylor1977}. Our proof follows Taylor's argument, with additional care for free homotopies and for the action on higher homotopy groups.

\begin{theorem}\label{thm:simple}
Let $W$ be a connected CW complex admitting a normalized Taylor operation. Then $W$ is simple. If $t$ is a pointed normalized Taylor operation, then in the notation above $\pi_1W$ is abelian, $\sum_j\phi_j=\mathrm{id}$ in additive notation, and $\sum_jT_j=\mathrm{id}$ on each $\pi_nW$.
\end{theorem}

\begin{proof}
We may assume $t$ pointed. Put $H_i=\phi_i(G)$.

\emph{Step 1: the $H_i$ are normal and generate $G$.} The normalization $t\Delta\simeq\mathrm{id}$ is a free homotopy of pointed maps, so by \eqref{eq:free-change} and \eqref{eq:linear-pi1} the map $g\mapsto\phi_1(g)\cdots\phi_a(g)$ is an inner automorphism of $G$. In particular every element of $G$ is a product of elements of the $H_i$. Each $H_i$ is normalized by itself and centralized by every $H_j$ with $j\ne i$, hence normalized by the subgroup they generate, which is $G$.

\emph{Step 2: each $H_i$ is abelian.} Fix $i$ and a Taylor identity $t^u\simeq t^v$ with $u_i\ne v_i$; after renaming the variables, $u_i=x$ and $v_i=y$. Put $U=U_u\ni i$ and $V=U_v\not\ni i$. Restricting the free homotopy $t^u\simeq t^v$ to $W\times\{*\}$ and applying \eqref{eq:free-change} gives an element $c\in G$ with
\begin{equation}\label{eq:taylor-pi1}
\prod_{j\in U}\phi_j(g)=c^{-1}\Bigl(\prod_{j\in V}\phi_j(g)\Bigr)c\qquad(g\in G).
\end{equation}
Let $h\in H_i$. Since $H_i$ is normal, $chc^{-1}\in H_i$, and it commutes with $\prod_{j\in V}\phi_j(g)$ because $i\notin V$. Conjugating by $c$, $h$ commutes with the right-hand side of \eqref{eq:taylor-pi1}, hence with $P=\prod_{j\in U}\phi_j(g)$. Write $P=A\,\phi_i(g)\,B$, where $A$ and $B$ are products of factors $\phi_j(g)$ with $j\ne i$, which commute with $h$. Then $hP=Ph$ gives $Ah\phi_i(g)B=A\phi_i(g)hB$, so $h$ commutes with $\phi_i(g)$. As $g$ was arbitrary, $H_i$ is abelian.

\emph{Step 3: $G$ is abelian.} By Steps 1 and 2, $G$ is generated by pairwise commuting abelian subgroups, so it is abelian. In additive notation, Step 1 now reads $\sum_j\phi_j=\mathrm{id}_G$, since inner automorphisms of an abelian group are trivial.

\emph{Step 4: the action on $\pi_nW$ is trivial.} Fix $n\ge2$. The map $t_*$ on $\pi_n$ is equivariant along $t_*$ on $\pi_1$, and $\pi_1(W^a)=G^a$ acts on $\pi_n(W^a)=(\pi_nW)^a$ coordinatewise. If $g\in G$ is placed in coordinate $i$ and $w\in\pi_nW$ in coordinate $j\ne i$, the action is trivial, so
\[
T_jw=t_*(\iota_jw)=t_*(\iota_i(g)\cdot\iota_jw)=\phi_i(g)\cdot T_jw.
\]
Thus $\rho(\phi_i(g))T_j=T_j$ for $j\ne i$. The Taylor identity at $i$, restricted as in Step 2, gives $\sum_{j\in U}T_j=\rho(c)\sum_{j\in V}T_j$. Applying $\rho(\phi_i(g))$, which commutes with $\rho(c)$ because $G$ is abelian, and using the previous identity for all $j\ne i$, we obtain $\rho(\phi_i(g))T_i=T_i$. Hence every element of every $H_i$, and therefore every element of $G$, fixes the image of every $T_j$. Finally normalization gives $\sum_jT_j=\rho(c_0)$ for some $c_0\in G$, a bijection, so $\pi_nW=\sum_j\operatorname{im}T_j$ is fixed by $G$. Thus $G$ acts trivially and $\sum_jT_j=\rho(c_0)=\mathrm{id}$.
\end{proof}

\begin{corollary}\label{cor:linear-identities}
Let $t$ be a pointed normalized Taylor operation on $W$. For every pair of words $u,v$ with $t^u\simeq t^v$ (freely), the induced maps on every homotopy group coincide. In particular, writing $M=\bigoplus_{n\ge1}\pi_nW$ and $A_j=\bigoplus_nT_j^{(n)}$ (with $T_j^{(1)}=\phi_j$), the linear operation $f(x_1,\ldots,x_a)=\sum_jA_jx_j$ on $M$ satisfies all identities satisfied by $t$ up to homotopy exactly, and $\sum_jA_j=\mathrm{id}_M$.
\end{corollary}

\begin{proof}
By \cref{thm:simple}, $W$ is simple, so \eqref{eq:free-change} shows that freely homotopic pointed maps induce the same homomorphisms. A minor $t^w\colon W^m\to W$ induces on $\pi_n(W^m)=(\pi_nW)^m$ the map $(x_1,\ldots,x_m)\mapsto\sum_jA_jx_{w_j}$, which is the minor $f^w$.
\end{proof}

We call $(M,f)$ the \emph{linearization} of $t$. The construction is compatible with composition: if $s$ is obtained by composing $t$ with itself, with projections and with the constant map to the basepoint, then the linearization of $s$ is obtained by the same composition from $f$, with the constant map replaced by $0$. This follows from functoriality of $\pi_n$ and $\pi_n(W^m)=(\pi_nW)^m$.

\begin{remark}\label{rem:taylor-11.6}
\Cref{thm:simple} needs no finiteness hypothesis. Combined with \cref{prop:theory-to-operation} it shows that a connected CW complex compatible up to homotopy with an idempotent theory that is not undemanding is simple. This is the homotopy analogue of \cite[Theorem~5.1]{Taylor1977} and gives a positive answer to the question in \cite[\S11.6]{Taylor2000} for idempotent theories, in the homotopy setting. Merely requiring a demanding, possibly $q$-undemanding, theory does not suffice, as \cref{rem:strict} shows.
\end{remark}

\subsection{H-spaces, Mal'cev operations and Siggers operations}

\begin{proposition}\label{prop:H-to-malcev}
Every H-space $W$ \textup{(}a connected CW complex with an H-structure $\mu$\textup{)} admits a normalized Mal'cev operation, which can be chosen to satisfy the Mal'cev identities up to pointed homotopy.
\end{proposition}

\begin{proof}
The fundamental group of an H-space is abelian: if $g,h\in\pi_1W$, then
\[
\mu_*(g,h)=\mu_*(g,1)\,\mu_*(1,h)=gh\quad\text{and}\quad\mu_*(g,h)=\mu_*(1,h)\,\mu_*(g,1)=hg.
\] For every $n$, $\mu_*(a,b)=a+b$ on $\pi_n(W\times W)=\pi_nW\oplus\pi_nW$. Consider the shear map $\sigma\colon W\times W\to W\times W$, $\sigma(u,v)=(\mu(u,v),v)$. It induces $(a,b)\mapsto(a+b,b)$ on every homotopy group, an isomorphism, so by Whitehead's theorem it has a pointed homotopy inverse $\tau$. Since $\pr_2\sigma=\pr_2$ we have $\pr_2\tau\simeq\pr_2\sigma\tau\simeq\pr_2$, hence $\tau\simeq(d,\pr_2)$ with $d=\pr_1\tau$. The relations $\sigma\tau\simeq\mathrm{id}$ and $\tau\sigma\simeq\mathrm{id}$ give
\[
\mu(d(w,v),v)\simeq w,\qquad d(\mu(u,v),v)\simeq u.
\]
Substituting $u=*$ in the second relation and using $\mu(*,v)\simeq v$ gives $d(v,v)\simeq*$. Define $m(x,y,z)=\mu(d(x,y),z)$. Then $m(x,y,y)=\mu(d(x,y),y)\simeq x$ and $m(y,y,z)=\mu(d(y,y),z)\simeq\mu(*,z)\simeq z$. All homotopies are pointed.
\end{proof}

\begin{lemma}\label{lem:siggers-taylor}
If $m$ is a normalized Mal'cev operation, then $s(x_1,x_2,x_3,x_4)=m(x_3,x_1,x_4)$ is a normalized Siggers operation. Every normalized Siggers operation is a normalized Taylor operation.
\end{lemma}

\begin{proof}
We have $s(r,a,r,e)=m(r,r,e)\simeq e$ and $s(a,r,e,a)=m(e,a,a)\simeq e$, and $s(x,x,x,x)=m(x,x,x)\simeq x$. Conversely, let $s(r,a,r,e)\simeq s(a,r,e,a)$. Substituting $r=x$, $a=y$, $e=x$ gives $s(x,y,x,x)\simeq s(y,x,x,y)$, whose words differ in positions $1,2,4$. Substituting $r=x$, $a=x$, $e=y$ gives $s(x,x,x,y)\simeq s(x,x,y,x)$, whose words differ in positions $3,4$. These are Taylor identities for all four positions.
\end{proof}

\subsection{Operations on generalized Eilenberg--Mac Lane spaces}

\begin{lemma}\label{lem:GEM-operations}
Let $C$ be an abelian group and $j\ge1$. In the strict model of \cref{con:EM}, $K(C,j)$ carries the strict H-structure $x+y$, the strict normalized Mal'cev operation $x-y+z$ and the strict normalized Siggers operation $s(x_1,x_2,x_3,x_4)=x_3-x_1+x_4$. If multiplication by $k\ge2$ is an automorphism of $C$, then $[k]^{-1}(x_1+\cdots+x_k)$ is a strict normalized mean. Products of spaces with operations satisfying a common set of identities carry the product operations, which satisfy the same identities. Consequently every finite product of Eilenberg--Mac Lane spaces admits an H-structure, a normalized Mal'cev operation and a normalized Siggers operation.
\end{lemma}

\begin{proof}
All identities are identities of abelian group operations, valid in each simplicial degree before realization, and realization preserves finite products. For products of spaces, homotopies may be taken coordinatewise.
\end{proof}

\section{Equal-axis operations}\label{sec:equal-axes}

In this section $W$ is an arbitrary connected CW complex with zero-cell basepoint; no finiteness, height or simplicity hypothesis is made. The results generalize the theorem of Eckmann, Ganea and Hilton on means \cite{EGH1962}, which Taylor records as one of the known cases of \cref{prob:taylor} \cite[\S\S11.4--11.5]{Taylor2000}; see also the earlier work of Aumann and Eckmann \cite{Aumann1944,Eckmann1954} and the group-like structures of Eckmann and Hilton \cite{EckmannHilton1962}. No novelty is claimed for the mean case; the point is that only equality of the axis maps is needed.

\begin{theorem}\label{thm:equal-axes}
Let $k\ge2$ and let $t\colon W^k\to W$ be normalized with freely homotopic axis maps. Then $W$ is simple, every axis map is a homotopy equivalence, multiplication by $k$ is an automorphism of every homotopy group, and $W$ is an H-space.
\end{theorem}

\begin{proof}
Take a pointed representative. As in Step 1 of \cref{thm:simple}, the images $H_j\subseteq G=\pi_1W$ of its axes are normal, commute pairwise across distinct indices and generate $G$. The free axis homotopies make these subgroups conjugate by \eqref{eq:free-change}. Thus each equals $G$, and since $k\ge2$, $G$ is abelian. All axis homomorphisms on $G$ now agree.

For $m\ge2$ let $T_j$ be the homomorphism of the $j$-th axis on $\pi_mW$. Any element of $G$ comes from an axis $i\ne j$. Equivariance for the product action, as in Step 4 of \cref{thm:simple}, shows that $G$ fixes $\im T_j$ pointwise. Normalization makes $\sum_jT_j$ an automorphism, so the images generate $\pi_mW$ and the action is trivial. Therefore the induced axis maps in each degree $m\ge1$ have a common value $a_m$, and normalization gives $[k]a_m=a_m[k]=\id$. In particular, the axes are pointed equivalences by Whitehead's theorem. Choose pointed inverses $\beta_1,\beta_2$ separately for the first two. Then
\[
\mu(x,y)=t(\beta_1 x,\beta_2 y,*,\ldots,*)
\]
has both axes pointed homotopic to the identity, as required.
\end{proof}

\begin{remark}
Conversely, on an H-space where $[k]$ acts invertibly on all homotopy groups, a parenthesized $k$-fold multiplication has identity axes up to pointed homotopy. Its diagonal induces $[k]$ and hence has a pointed homotopy inverse. Postcomposing the multiplication with that inverse gives a normalized equal-axis operation. This argument gives no symmetry under permutations.
\end{remark}

\begin{corollary}\label{cor:equal-axes-special}
Each of the following implies the conclusions of \cref{thm:equal-axes} with the given arity $k\ge2$, with the identities understood up to free homotopy.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $t$ is a normalized cyclic operation;
\item $t$ is a normalized weak near-unanimity operation;
\item $t$ is a normalized mean.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The cyclic shift $\zeta$ of $W^k$ permutes the coordinate inclusions cyclically, $\zeta\iota_j=\iota_{j-1}$, indices mod $k$. Restricting the free homotopy $t\zeta\simeq t$ along $\iota_j$ gives $\alpha_{j-1}\simeq\alpha_j$, and going around the cycle shows that all axes are homotopic. (b) Precompose the homotopies between the WNU minors with $z\mapsto(*,z)$; the minor with $y$ in position $j$ becomes $\alpha_j$. (c) A mean is cyclic.
\end{proof}

\begin{corollary}\label{cor:NU}
If $k\ge3$ and $t\colon W^k\to W$ is a near-unanimity operation up to free homotopy, then $W$ is contractible.
\end{corollary}

\begin{proof}
Substituting $y=x$ in any near-unanimity identity gives $t\Delta\simeq\mathrm{id}$. Substituting $x=*$ and $y=z$ in the identity with exceptional position $j$ gives $\alpha_j\simeq*$. Take a pointed representative as in \cref{rem:pointed}. By \eqref{eq:free-change}, $t_*$ is trivial on every coordinate subgroup of $\pi_m(W^k)$, hence trivial. Its restriction to the diagonal is an automorphism. So all homotopy groups vanish, and $W$ is contractible by Whitehead's theorem.
\end{proof}

The contractibility in \cref{cor:NU} is the homotopy analogue of the classical fact that topological algebras with a near-unanimity term on connected spaces are severely restricted; compare Taylor's treatment of congruence-distributive varieties \cite[Corollary~5.11]{Taylor1977} and \cite{Taylor1981}.

\begin{example}[H-spaces without equal-axis operations]\label{ex:Z-summand}
If some $\pi_mW$ has a direct summand isomorphic to $\Z$, then multiplication by $k$ is not surjective on it, so $W$ admits no normalized equal-axis operation of any arity $k\ge2$. In particular $S^1$ and every $K(\Z,m)$ are H-spaces (even topological abelian groups) without normalized cyclic, weak near-unanimity or mean operations. Thus the H-space property does not imply the existence of a normalized cyclic operation.
\end{example}

\begin{example}[Cyclic operations beyond finite type]\label{ex:cyclic-EM}
If multiplication by $k$ is an automorphism of the abelian group $A$, then $t(x_1,\ldots,x_k)=[k]^{-1}(x_1+\cdots+x_k)$ is a strict normalized mean, hence cyclic, on the strict model $K(A,m)$ of \cref{con:EM}. Taking $A=\Q$ gives examples whose homotopy groups are not finitely generated; taking $A=\Z/q$ with $q$ prime to $k$ gives examples with finite homotopy groups.
\end{example}

\begin{example}[Taylor does not imply cyclic]\label{ex:circle}
The circle, as an abelian topological group, carries the strict normalized Mal'cev operation $m(x,y,z)=xy^{-1}z$, which is Taylor by the remarks after \cref{def:conditions}. By \cref{ex:Z-summand} it has no normalized equal-axis operation of any arity, in particular no normalized cyclic or WNU operation, whether or not built as a term in $m$. Hence the topological analogue of the Barto--Kozik theorem \cite{BartoKozik2012} fails for infinite spaces, and so does the analogue of the Mar\'oti--McKenzie theorem \cite{MarotiMcKenzie2008}: in finite algebras, Taylor terms imply cyclic and weak near-unanimity terms. This is consistent with the theory of infinite-domain constraint satisfaction, where cyclic terms and pseudo-Siggers identities behave differently \cite{BartoPinsker2016,BPP2021,Bodirsky2021}.
\end{example}

\Cref{ex:circle} explains why the local step in \cref{sec:local} works with finite reductions of homotopy groups rather than with the space itself: the cyclic term exists in the finite algebra $M/pM$, and its topological realization has invertible axes only modulo $p$, which suffices after localization at $p$.

\section{The local step: cyclic terms at a prime}\label{sec:local}

\subsection{Cyclic terms in finite Taylor algebras}

We use the following theorem of Barto and Kozik, which strengthens the Mar\'oti--McKenzie theorem on weak near-unanimity terms \cite{MarotiMcKenzie2008} and was proved with the theory of absorbing subalgebras \cite{BartoKozik2012,BartoKozik2017}. Earlier partial results on cyclic terms appear in \cite{BKN2009,BartoKozik2010}, and the role of cyclic terms in the CSP is surveyed in \cite{BKW2017}.

\begin{theorem}[Barto--Kozik {\cite[Theorems~4.1 and~4.2]{BartoKozik2012}}]\label{thm:BK}
Let $A$ be a finite algebra in a Taylor variety and let $q>|A|$ be a prime. Then $A$ has a $q$-ary cyclic term operation, that is, an idempotent term operation $c$ with $c(x_1,x_2,\ldots,x_q)=c(x_2,\ldots,x_q,x_1)$.
\end{theorem}

Here a variety is Taylor if it is idempotent and has a Taylor term \cite[Definition~1.1]{BartoKozik2012}. If $A$ is a finite algebra with a single basic operation $f$ that is idempotent and satisfies Taylor identities, then the variety generated by $A$ is idempotent and $f$ is a Taylor term in it, so \cref{thm:BK} applies.

\begin{lemma}\label{lem:linear-cyclic}
Let $N$ be a finite abelian group of exponent $p$, viewed as an $\F_p$-vector space, and let $f(x_1,\ldots,x_a)=\sum_iA_ix_i$ with $A_i\in\End(N)$ and $\sum_iA_i=\mathrm{id}$. Every term operation of $(N,f)$ has the form $\sum_jC_jx_j$, where the $C_j$ lie in the subring generated by the $A_i$ and $\sum_jC_j=\mathrm{id}$. If $c=\sum_{j=1}^qC_jx_j$ is a cyclic term operation and $q\ne p$, then $C_j=q^{-1}\,\mathrm{id}_N$ for all $j$.
\end{lemma}

\begin{proof}
The first assertion holds for projections and is preserved by substitution into $f$. Comparing coefficients in $c(x_1,\ldots,x_q)=c(x_2,\ldots,x_q,x_1)$ gives $C_1=C_2=\cdots=C_q$, and idempotence gives $qC_1=\mathrm{id}$; since $q$ is invertible modulo $p$, $C_1=q^{-1}\mathrm{id}$.
\end{proof}

\subsection{The local step}

\begin{theorem}\label{thm:local-step}
Let $p$ be a prime and let $U$ be a connected CW complex admitting a normalized Taylor operation. Suppose that $M=\bigoplus_{n\ge1}\pi_nU$ is a finitely generated $\Zp$-module. Then there is a binary operation $b$ on $U$ both of whose axis maps are homotopy equivalences; consequently $U$ is an H-space.
\end{theorem}

\begin{proof}
Let $t$ be a pointed normalized Taylor operation of arity $a$. By \cref{thm:simple} and \cref{cor:linear-identities}, $U$ is simple and the linearization $f=\sum_iA_ix_i$ on $M$ satisfies the Taylor identities exactly, with $\sum_iA_i=\mathrm{id}$. The $A_i$ preserve degrees, and they are $\Zp$-linear because homomorphisms between $\Zp$-modules are. If $M/pM=0$, then $M=0$ by Nakayama's lemma and $U$ is contractible, hence an H-space. Otherwise $N=M/pM$ is a nonzero finite $\F_p$-vector space, and the reductions $\bar A_i$ define a finite idempotent algebra $(N,\bar f)$ satisfying the Taylor identities. Choose a prime $q>\max(p,|N|)$. By \cref{thm:BK} there is a $q$-ary term $\tau$ in one $a$-ary symbol such that $\tau^{(N,\bar f)}$ is cyclic. Let $c=\tau^U\colon U^q\to U$ be the same term evaluated with $t$; it is a pointed map. By compatibility of linearization with composition, $c$ induces $\sum_jC_jx_j$ on $M$, where the $C_j$ are given by the same polynomial expressions in the $A_i$ as the coefficients of $\tau^{(N,\bar f)}$ are in the $\bar A_i$. By \cref{lem:linear-cyclic}, $C_j\equiv q^{-1}\mathrm{id}\pmod p$ for every $j$.

Put $b(x,y)=c(x,y,*,\ldots,*)$. Its axis maps are the first two axis maps of $c$, and they induce $C_1$ and $C_2$ on $M$. Each $C_j$ is surjective modulo $p$, so $C_j(M)+pM=M$ and Nakayama's lemma over the local ring $\Zp$ shows that $C_j$ is surjective. A surjective endomorphism $C$ of a finitely generated module over a Noetherian ring is injective: the chain $\ker C\subseteq\ker C^2\subseteq\cdots$ stabilizes, say $\ker C^r=\ker C^{r+1}$, and if $Cx=0$ with $x=C^ry$, then $C^{r+1}y=0$, so $x=C^ry=0$. Since $C_j$ preserves degrees, it restricts to an automorphism of every $\pi_nU$. By Whitehead's theorem the axes $\alpha_1$ and $\alpha_2$ of $b$ are pointed homotopy equivalences with pointed homotopy inverses $\beta_1,\beta_2$. Then $\mu(x,y)=b(\beta_1x,\beta_2y)$ has axes $\alpha_1\beta_1\simeq\mathrm{id}$ and $\alpha_2\beta_2\simeq\mathrm{id}$, and is an H-structure.
\end{proof}

\begin{corollary}\label{cor:local-H}
Let $W$ be a connected CW complex admitting a normalized Taylor operation, and let $p$ be a prime such that $\bigoplus_n\pi_nW\otimes\Zp$ is a finitely generated $\Zp$-module. Then $W_{(p)}$ is an H-space. In particular, if $W$ has finitely generated homotopy groups and finite height, then $W_{(p)}$ is an H-space for every prime $p$.
\end{corollary}

\begin{proof}
By \cref{thm:simple}, $W$ is simple, hence nilpotent, and $W_{(p)}$ exists. Localization preserves finite products and homotopies, so it carries the normalized Taylor operation of $W$ to one on $W_{(p)}$, whose homotopy groups are $\pi_nW\otimes\Zp$. Apply \cref{thm:local-step}.
\end{proof}

\begin{remark}\label{rem:why-binary}
The proof extracts a single binary term with invertible axes. \Cref{prop:E9} shows that this extraction cannot work uniformly when $M$ is replaced by an infinite graded module, even with every graded piece finitely generated. The finite generation of the total module $M$, which forces finite height, is used only to make $M/pM$ finite.
\end{remark}

\subsection{The rational case}

\begin{theorem}\label{thm:rational-local}
Let $V$ be a connected CW complex whose homotopy groups are finite-dimensional rational vector spaces, vanishing above some degree. If $V$ admits a normalized Taylor operation, then $V$ admits a binary operation with invertible axes, and hence is an H-space.
\end{theorem}

\begin{proof}
As before, $V$ is simple and the linearization $f=\sum_iA_ix_i$ acts on the finite-dimensional graded vector space $M=\bigoplus_n\pi_nV$. Choose a homogeneous basis and let $b\ge1$ be a common denominator of all matrix entries of the $A_i$. The $\Z[1/b]$-lattice $L$ spanned by the basis is invariant under the $A_i$. Choose a prime $p\nmid b$. Then $L_{(p)}=L\otimes\Zp$ is invariant, and $(L/pL,\bar f)$ is a finite idempotent algebra satisfying the Taylor identities. Choose a prime $q>\max(p,|L/pL|)$ and a cyclic term as in the proof of \cref{thm:local-step}. The coefficient matrices $C_1,C_2$ of the corresponding topological term have entries in $\Zp$ and are congruent to $q^{-1}$ times the identity modulo $p$, in each degree. Their determinants are therefore units of $\Zp$, in particular nonzero, so $C_1$ and $C_2$ are invertible on every $\pi_nV$. Whitehead's theorem finishes the proof as before.
\end{proof}

\Cref{thm:rational-local} needs no arithmetic gluing, in contrast with the integral case. The underlying principle is that a property of a matrix with entries in $\Z[1/b]$ which holds modulo one good prime and is defined by a nonvanishing determinant holds rationally.

\subsection{Rational Postnikov invariants}

\begin{proposition}\label{prop:rational-vanishing}
Let $V$ be a connected rational H-space with finite-dimensional homotopy groups and finite Postnikov height. Then every Postnikov invariant of $V$ vanishes and $V\simeq\prod_nK(\pi_nV,n)$.
\end{proposition}

This is a special case of the theorem of May and Ponto that a connected rational H-space of finite type is a product of rational Eilenberg--Mac Lane spaces \cite[Theorem~9.1.1]{MayPonto2012}, which rests on the structure theory of rational Hopf algebras \cite{Kane1988,FHT2001}. We give a direct proof using only the smash connectivity lemma.

\begin{proof}
By \cref{lem:descent}, applied to the H-structure and its unit homotopy on the wedge, every Postnikov section $P_nV$ is an H-space. We show by induction on $n$ that $P_nV$ is a product of rational Eilenberg--Mac Lane spaces. For $n=1$ this is clear. Let $Y=P_{n-1}V\simeq\prod_{i<n}K(\pi_iV,i)$, let $\mu'$ be the H-structure on $Y$ obtained by descent, $\pi=\pi_nV$, and $k\in H^{n+1}(Y;\pi)$ the Postnikov invariant. By descent there is an H-structure $\mu_n$ on $P_nV$ with $p_n\mu_n\simeq\mu'(p_n\times p_n)$, because both sides restrict along $q_n^2$ to $q_{n-1}\mu$, and \cref{lem:descent} applies with target the $(n-1)$-type $Y$.

\emph{Primitivity of $k$.} Put $\delta=\mu'^*k-\pr_1^*k-\pr_2^*k$. Its restriction to $Y\vee Y$ is zero because $\mu'|_{Y\vee Y}\simeq\nabla$, so $\delta$ comes from a unique relative class in $\wt H^{n+1}(Y\sm Y;\pi)$ by \cref{lem:rel-inject}. Since $p_n^*k=0$ and $\kappa\mu'(p_n\times p_n)\simeq\kappa p_n\mu_n\simeq*$, we get $(p_n\times p_n)^*\delta=0$. By \cref{lem:rel-inject} applied to $P_nV$, the relative class of $\delta$ maps to zero in $\wt H^{n+1}(P_nV\sm P_nV;\pi)$. By \cref{lem:smash-connectivity}, applied to the space $P_nV$, whose $(n-1)$-st section is $Y$, this map is injective in degree $n+1$. Hence $\delta=0$, that is, $\mu'^*k=\pr_1^*k+\pr_2^*k$.

\emph{Eigenvalues.} The rational cohomology of $Y$ is the free graded-commutative algebra on generators of degrees at most $n-1$, finite-dimensional in each degree \cite[Proposition~6.7.2]{MayPonto2012}, \cite[Theorem~3.15]{Hatcher2002}. Let $I$ be its ideal of positive-degree elements and $s=\mu'\Delta$. For a generator $x$, the unit property gives $\mu'^*x=x\otimes1+1\otimes x+\sum a_l\otimes b_l$ with $|a_l|,|b_l|>0$, so $s^*x\in2x+I^2$. As $s^*$ is a ring homomorphism, it acts by $2^r$ on $I^r/I^{r+1}$. On the other hand, primitivity gives $s^*k=2k$. Choose a basis of $\pi$ and consider a coordinate $\kappa\in H^{n+1}(Y;\Q)$ of $k$. Since all generators have degree at most $n-1$, the degree $n+1$ part of $I$ lies in $I^2$. If $\kappa\ne0$, let $r\ge2$ be maximal with $\kappa\in I^r$; it exists because $I^{n+2}$ vanishes in degree $n+1$. Then $2\kappa=s^*\kappa\equiv2^r\kappa$ modulo $I^{r+1}$, so $(2^r-2)\kappa\in I^{r+1}$ with $2^r-2\ne0$, contradicting maximality. Hence $k=0$ and $P_nV\simeq Y\times K(\pi,n)$ by \S\ref{ssec:postnikov}.
\end{proof}

\begin{corollary}\label{cor:rational-invariants-vanish}
Let $W$ be a connected CW complex with finitely generated homotopy groups and finite height. If $W$ admits a normalized Taylor operation, then $W_\Q$ is an H-space and all rational Postnikov invariants of $W$ vanish.
\end{corollary}

\begin{proof}
By \cref{cor:local-H}, $W_{(2)}$ is an H-space, so $W_\Q=(W_{(2)})_\Q$ is one. The Postnikov tower of $W_\Q$ is the rationalization of the tower of $W$ \cite[Proposition~6.2.5]{MayPonto2012}, and by \cref{lem:base-change} the Postnikov invariants of $W_\Q$ correspond to the rational images of those of $W$. Apply \cref{prop:rational-vanishing}. Alternatively apply \cref{thm:rational-local} to $W_\Q$ directly.
\end{proof}

\section{A local-to-global theorem for finite Postnikov pieces}\label{sec:LC}

In this section we prove \cref{thm:B}. Throughout, $W$ is a simple connected CW complex with finitely generated homotopy groups $A_i=\pi_iW$, $A_i=0$ for $i>N$, and vanishing rational Postnikov invariants, and each $W_{(p)}$ is an H-space. No Taylor operation is used in this section.

\subsection{Torsion invariants and the choice of primes}

\begin{lemma}\label{lem:finite-order}
Every Postnikov invariant $k_j\in H^{j+1}(P_{j-1}W;A_j)$ has finite order. If $e_0$ is the least common multiple of these orders, then $W[1/e_0]\simeq\prod_{i=1}^NK(A_i\otimes\Z[1/e_0],i)$.
\end{lemma}

\begin{proof}
The groups $H_i(P_{j-1}W;\Z)$ are finitely generated \cite[Theorem~4.5.2]{MayPonto2012}, so \cref{lem:base-change} applies with $R=\Z$. By hypothesis $k_j$ has zero image in $H^{j+1}(P_{j-1}W;A_j\otimes\Q)$; hence it is torsion, and of finite order since the group is finitely generated. Let $R'=\Z[1/e_0]$. The map $X\to X_{R'}$ of a nilpotent space induces isomorphisms on cohomology with coefficients in $R'$-modules, by \eqref{eq:UCT} applied to the mapping cone, which has vanishing $R'$-homology. Hence the localized classifying map $(P_{j-1}W)_{R'}\to K(A_j\otimes R',j+1)$ is null if and only if the coefficient image of $k_j$ in $H^{j+1}(P_{j-1}W;A_j\otimes R')$ vanishes, which it does after inverting $e_0$. Localization preserves the principal fibration squares \cite[Proposition~6.2.5]{MayPonto2012}, and a null classifying map splits its homotopy fibre as a product (\S\ref{ssec:postnikov}). Induction over the tower proves the claim.
\end{proof}

Let $e=\lcm(e_0,\exp\tors A_1,\ldots,\exp\tors A_N)$, with exponent $1$ for zero groups. Put
\[
S=\{p\text{ prime}:p\mid e\},\quad R=\Z[S^{-1}]=\Z[1/e],\quad R_p=\Zp,\quad F_i=A_i/\tors A_i,\quad V_i=A_i\otimes\Q,
\]
and fix bases of the free groups $F_i$, of ranks $r_i$, and the induced bases of the $V_i$. Fix splittings $A_i=F_i\oplus\tors A_i$. By \cref{lem:finite-order}, since $A_i\otimes R=F_i\otimes R$, the space
\begin{equation}\label{eq:GR}
G_R=\prod_{i=1}^NK(F_i\otimes R,i)\qquad\text{with rationalization}\qquad G=\prod_{i=1}^NK(V_i,i)
\end{equation}
is an $R$-localization of $W$, and we may choose the localization map $\ell_R\colon W\to G_R$ to induce the canonical maps $A_i\to F_i\otimes R$ on homotopy groups. We use strict models for the factors, and let $\rho_R\colon G_R\to G$ be the product of the coefficient maps. If $S=\emptyset$ then $W\simeq G_R$ is a product of Eilenberg--Mac Lane spaces and an H-space. Henceforth $S\ne\emptyset$.

\begin{convention}\label{conv:rationalizations}
Put $g=\rho_R\ell_R\colon W\to G$; it is a rationalization of $W$. For each $p\in S$ fix a $p$-localization $\ell_p\colon W\to W_{(p)}$. Since $G$ is rational, hence $p$-local, the universal property of localization \cite[Theorem~6.1.2]{MayPonto2012} provides a map $\rho_p\colon W_{(p)}\to G$, unique up to homotopy, and a pointed homotopy $\eta_p\colon g\simeq\rho_p\ell_p$. We fix $\rho_p$ and $\eta_p$ once and for all. On homotopy groups $\rho_p$ induces the canonical maps $A_i\otimes R_p\to V_i$, and $\rho_p$ is a rationalization of $W_{(p)}$. All rational deviations of multiplications on $W_{(p)}$, and all lattices $L_{p,n}$ below, are defined using this fixed $\rho_p$.
\end{convention}

The care in \cref{conv:rationalizations} is necessary: a product of rational Eilenberg--Mac Lane spaces with nonzero decomposable cohomology has many self-equivalences inducing the identity on homotopy groups, so ``the'' rationalization of a multiplication is only defined after the maps $\rho_p$ are fixed.

For a multiplication $f$ on $Y=W_{(p)}$ with strict unit, the universal property applied to the rationalization $\rho_p\times\rho_p$ of $Y\times Y$ gives a map $f_\Q\colon G\times G\to G$, unique up to homotopy, with $f_\Q(\rho_p\times\rho_p)\simeq\rho_pf$. Its axis maps satisfy $f_\Q\iota_1\rho_p\simeq\rho_pf\iota_1=\rho_p$, so $f_\Q\iota_1\simeq\mathrm{id}$ by the universal property, and similarly for $\iota_2$. Hence $f_\Q$ is a unital multiplication on $G$, and after a homotopy we may give it a strict unit. Its deviations $\delta_n(f_\Q)\in D_n=\wt H^n(G\sm G;V_n)$ (\cref{def:deviation}) are the \emph{rational deviations} of $f$. Similarly a multiplication $\mu_R$ on $G_R$ has a rationalization $\mu_{R,\Q}$ with $\mu_{R,\Q}(\rho_R\times\rho_R)\simeq\rho_R\mu_R$.

\subsection{Arithmetic approximation}

\begin{lemma}\label{lem:CRT}
For a finite set $S$ of primes, the map $\Z[S^{-1}]\to\bigoplus_{p\in S}\Q/\Zp$ sending a rational number to its class in every summand is surjective.
\end{lemma}

\begin{proof}
Let $q_p\in\Q$ be representatives. Choose $s_p\ge0$ with $p^{s_p}q_p\in\Zp$ and put $M=\prod_pp^{s_p}$, so $Mq_p\in\Zp$. By the Chinese remainder theorem choose $b\in\Z$ with $b\equiv Mq_p\pmod{p^{s_p}\Zp}$ for all $p$ (every element of $\Zp$ is congruent to an integer modulo $p^{s_p}$). Then $b-Mq_p\in p^{s_p}\Zp$, and $M/p^{s_p}$ is a unit in $\Zp$, so $b/M-q_p\in\Zp$ for all $p$, while $b/M\in\Z[S^{-1}]$.
\end{proof}

\begin{lemma}\label{lem:CRT-lattice}
Let $D$ be a finite-dimensional rational vector space, $L\subset D$ a finitely generated $\Z[S^{-1}]$-submodule spanning $D$, and $C_p\subset D$, $p\in S$, finitely generated $\Zp$-submodules spanning $D$. Then $L\to\bigoplus_{p\in S}D/C_p$ is surjective.
\end{lemma}

\begin{proof}
Let $M_0$ be the integral span of a basis of $D$. Clearing finitely many denominators gives $d\ge1$ with $d(M_0\otimes\Z[S^{-1}])\subseteq L$ and $d(M_0\otimes\Zp)\subseteq C_p$. Given $v_p\in D$, apply \cref{lem:CRT} coordinatewise to $v_p/d$ to find $u\in M_0\otimes\Z[S^{-1}]$ with $u-v_p/d\in M_0\otimes\Zp$. Then $du\in L$ and $du-v_p\in C_p$.
\end{proof}

\begin{lemma}\label{lem:arith-exact}
For every abelian group $A$ and finite nonempty $S$, the sequence
\[
0\lra A\lra (A\otimes R)\oplus\prod_{p\in S}(A\otimes\Zp)\xrightarrow{\ d\ }\prod_{p\in S}A\otimes\Q\lra0,\qquad d(a_0,(a_p))=(a_0-a_p)_p,
\]
is exact.
\end{lemma}

\begin{proof}
For $A=\Z$: a rational number lying in $R$ and in every $\Zp$, $p\in S$, has no prime in its denominator, so it is an integer; surjectivity of $d$ is \cref{lem:CRT}. The right-hand term is flat, so tensoring with $A$ preserves exactness, including injectivity on the left; finite products are direct sums.
\end{proof}

\subsection{The arithmetic square}

\begin{lemma}\label{lem:transfer}
Let $i\colon A\hookrightarrow X$ be a relative CW inclusion, $a\colon A\to W$ a map, and $\chi\colon W\to P$ a weak homotopy equivalence. If $F\colon X\to P$ satisfies $Fi=\chi a$, then there is $\mu\colon X\to W$ with $\mu i=a$ and $\chi\mu\simeq F$ relative to $A$.
\end{lemma}

\begin{proof}
Let $E_\chi=\{(w,\gamma)\in W\times P^I:\gamma(0)=\chi(w)\}$, with $r(w,\gamma)=w$, $j(w)=(w,c_{\chi(w)})$ and $q(w,\gamma)=\gamma(1)$. Then $rj=\mathrm{id}$, shrinking paths gives a homotopy $jr\simeq\mathrm{id}$, $q$ is a Hurewicz fibration (by path concatenation), and $qj=\chi$, so $q$ is an acyclic Serre fibration. By the lifting property of acyclic Serre fibrations against relative CW inclusions \cite[Theorem~17.2.2]{MayPonto2012}, \cite{Quillen1967,Hovey1999}, there is $L\colon X\to E_\chi$ with $Li=ja$ and $qL=F$. Put $\mu=rL$; then $\mu i=a$, and the path coordinate of $L$ is a homotopy from $\chi\mu$ to $F$ which is constant on $A$.
\end{proof}

\begin{proposition}\label{prop:fracture}
Let $Z$ be a simple space, $S$ a finite nonempty set of primes, and $R=\Z[S^{-1}]$. Choose localizations $\ell_R\colon Z\to Z_R$, $\ell_p\colon Z\to Z_{(p)}$, rationalizations $\rho_R\colon Z_R\to Z_\Q$ and $\rho_p\colon Z_{(p)}\to Z_\Q$ into a common rational model, and pointed homotopies $\eta_p\colon\rho_R\ell_R\simeq\rho_p\ell_p$. Let $P$ be the space of tuples $(y_0,(y_p)_{p\in S},(\gamma_p)_{p\in S})$ with $y_0\in Z_R$, $y_p\in Z_{(p)}$ and $\gamma_p$ a path in $Z_\Q$ from $\rho_R(y_0)$ to $\rho_p(y_p)$. Let $\widehat\eta_p$ be the homotopy that is constant on $[0,\frac12]$ and follows $\eta_p$ on $[\frac12,1]$. Then
\[
\chi\colon Z\to P,\qquad\chi(z)=\bigl(\ell_R(z),(\ell_p(z))_p,(\widehat\eta_p(z,-))_p\bigr)
\]
is a weak homotopy equivalence. No finiteness assumption on $Z$ is needed.
\end{proposition}

\begin{proof}
The projection of $P$ to $B=Z_R\times\prod_pZ_{(p)}$ is the pullback of the endpoint fibration $C^I\to C\times C$ with $C=\prod_{p\in S}Z_\Q$, so $P$ is the homotopy pullback of $Z_R\to C\leftarrow\prod_pZ_{(p)}$, the left map being the diagonal of $\rho_R$. Its homotopy exact sequence \cite[Corollary~2.2.3]{MayPonto2012} reads
\[
\cdots\to\pi_{i+1}C\to\pi_iP\to\pi_iB\xrightarrow{\ d\ }\pi_iC\to\cdots\to\pi_1B\xrightarrow{\ d\ }\pi_1C\to\pi_0P\to*,
\]
where on $\pi_i$ the map $d$ is the difference of the two endpoint maps. All groups are abelian since $Z$ is simple, and the last term is the orbit set of $\pi_1C$ under translation by the image of $d$. By \cref{lem:arith-exact} with $A=\pi_iZ$, every $d$ is onto. Hence $P$ is connected and $\pi_iP\cong\ker(d\colon\pi_iB\to\pi_iC)\cong\pi_iZ$, the last isomorphism being given by the tuple of localization maps. This is the map induced by $\chi$, because the projection of $\chi$ to $B$ is the tuple of localizations.
\end{proof}

The common target must be the product $\prod_{p\in S}Z_\Q$ with the diagonal map from $Z_R$; a single copy of $Z_\Q$ would give a different square when $|S|\ge2$. Classical versions of arithmetic squares are due to Sullivan \cite{Sullivan1974,Sullivan2005}, Bousfield and Kan \cite{BousfieldKan1972} and Hilton, Mislin and Roitberg \cite{HMR1975}; we follow the conventions of \cite{MayPonto2012}.

\subsection{Rational deviations and lower layers}

\begin{lemma}\label{lem:lower-layers}
The spaces $D_n=\wt H^n(G\sm G;V_n)$ are finite-dimensional, and
\[
D_n\cong\bigoplus_{\substack{a+b=n\\a,b>0}}H^a(G;\Q)\otimes H^b(G;\Q)\otimes V_n.
\]
Every class in $D_n$ is a sum of products $\pr_1^*x\cdot\pr_2^*y$ of positive-degree classes pulled back from $P_{n-1}G=\prod_{i<n}K(V_i,i)$. In particular $D_1=0$.
\end{lemma}

\begin{proof}
The rational cohomology of $G$ is finite-dimensional in each degree \cite[Theorem~6.1.4]{MayPonto2012}, so the field Künneth theorem \cite[Theorem~3.15]{Hatcher2002} applies to $G\times G$; by \cref{lem:rel-inject}, removing the summands with $a=0$ or $b=0$ gives $D_n$. A factor $K(V_i,i)$ has no positive cohomology below degree $i$, so classes of degree $<n$ are pulled back from $\prod_{i<n}K(V_i,i)$. For $n=1$ the index set is empty.
\end{proof}

\subsection{Power maps}

Fix $p$ and put $E=K(R_p^r,n)$ with $r<\infty$, $n\ge1$, and let $s\colon E\to E$ be the strict endomorphism induced by multiplication by $p$. Its iterate $s^b$ induces multiplication by $p^b$ on $\pi_nE$. Since $\pi_nE$ is a finitely generated $R_p$-module, $H_i(E;R_p)$ is finitely generated \cite[Theorem~6.1.4]{MayPonto2012}, and $H^j(E;\F_p)$ is finite-dimensional by \cref{lem:base-change}.

\begin{lemma}\label{lem:power-Fp}
If $2^b>d$, then $(s^b)^*=0$ on $H^j(E;\F_p)$ for $1\le j\le d$.
\end{lemma}

\begin{proof}
Let $I$ be the ideal of positive-degree classes in $H^*(E;\F_p)$ and $\nu$ the strict addition. For homogeneous $x\in I$, $\nu^*x=x\otimes1+1\otimes x+\sum a_l\otimes b_l$ with $|a_l|,|b_l|>0$, by the unit property and the field Künneth theorem. Writing $[k]$ for the $k$-fold sum and pulling back along $([k],\mathrm{id})\circ\Delta$ gives $[k+1]^*x=[k]^*x+x+\sum[k]^*a_l\cdot b_l$, so $[k]^*x\equiv kx\pmod{I^2}$ by induction. As $[p]=s$, we get $s^*(I)\subseteq I^2$, hence $s^*(I^a)\subseteq I^{2a}$ and $(s^b)^*(I)\subseteq I^{2^b}$, which vanishes in degrees $<2^b$.
\end{proof}

\begin{lemma}\label{lem:power-torsion}
Fix $b$ with $2^b>d$. For every $a\ge1$, $(s^{ba})^*=0$ on $H^j(E;\Z/p^a)$ for $1\le j\le d$, and on $H^j(E;T)$ for every finite abelian $p$-group $T$ of exponent dividing $p^a$.
\end{lemma}

\begin{proof}
Put $u=s^b$. The case $a=1$ is \cref{lem:power-Fp}. In the coefficient sequence $0\to\Z/p\to\Z/p^a\to\Z/p^{a-1}\to0$, if $z\in H^j(E;\Z/p^a)$, then $(u^{a-1})^*z$ maps to zero in $\Z/p^{a-1}$-cohomology by induction, so it comes from some $y\in H^j(E;\Z/p)$, and $(u^a)^*z$ is the image of $u^*y=0$. Finite abelian $p$-groups are finite sums of cyclic groups, and cohomology commutes with finite sums of coefficients.
\end{proof}

\begin{lemma}\label{lem:power-kill}
Let $M$ be a finitely generated $R_p$-module and $\alpha\in H^j(E;M)$, $j\ge1$, a torsion class. Then $(s^t)^*\alpha=0$ for some $t$, which can be chosen uniformly for finitely many classes.
\end{lemma}

\begin{proof}
Write $M=R_p^m\oplus T$ with $T$ a finite $p$-group; the $T$-component is handled by \cref{lem:power-torsion}. Let $\alpha_0\in H^j(E;R_p)$ be a torsion coordinate. For $j=1$, $H^1(E;R_p)=\Hom(H_1(E;R_p),R_p)$ is torsion-free, so $\alpha_0=0$. For $j\ge2$ choose $c$ with $p^c\alpha_0=0$; the Bockstein sequence of $0\to R_p\xrightarrow{p^c}R_p\to\Z/p^c\to0$ gives $z\in H^{j-1}(E;\Z/p^c)$ with $\beta z=\alpha_0$, and by \cref{lem:power-torsion} and naturality $(s^t)^*\alpha_0=\beta((s^t)^*z)=0$ for large $t$. Take maxima over the finitely many coordinates and classes.
\end{proof}

\subsection{Correction maps into the full local space}

\begin{lemma}\label{lem:correction-map}
Let $Y$ be a simple $p$-local space of height $N$ with homotopy groups finitely generated over $R_p$, all of whose rational Postnikov invariants vanish. Let $2\le n\le N$ and let $j_n\colon R_p^{r_n}\to\pi_nY$ be the inclusion of a free summand. There are an integer $K_{p,n}\ge0$ and a pointed map $h_{p,n}\colon K(R_p^{r_n},n)\to Y$ whose composite with $Y\to P_{n-1}Y$ is null and which induces $p^{K_{p,n}}j_n$ on $\pi_n$.
\end{lemma}

\begin{proof}
If $r_n=0$ use the constant map. Otherwise let $E=K(R_p^{r_n},n)$ and use the principal tower $Y_j=P_jY$ in the path model \eqref{eq:path-model}. Let $g_{n-1}\colon E\to Y_{n-1}$ be constant, and let $g_n\colon E\to Y_n$ be the composite of $K(j_n,n)$, an equivalence $K(\pi_nY,n)\simeq\Omega K(\pi_nY,n+1)$ inducing the identity on $\pi_n$, and the inclusion of the fibre over the basepoint. Suppose $g_{j-1}$ has been constructed for some $j>n$. The obstruction $\alpha_j=g_{j-1}^*k_j\in H^{j+1}(E;\pi_jY)$ has zero rational image, because $k_j$ does; by \cref{lem:base-change} it is torsion. By \cref{lem:power-kill} choose $t_j$ with $(s^{t_j})^*\alpha_j=0$, choose a pointed nullhomotopy $H_j$ of $\kappa_jg_{j-1}s^{t_j}$, and put $g_j(x)=(g_{j-1}(s^{t_j}x),H_j(x,-))$. Replace the lower maps by their composites with $s^{t_j}$; they remain compatible and the projection to $Y_{n-1}$ remains constant. After the finitely many stages $j=n+1,\ldots,N$, the map $g_N$ induces $p^{K_{p,n}}j_n$ on $\pi_n$ with $K_{p,n}=\sum_{j>n}t_j$, because each $Y_j\to Y_{j-1}$, $j>n$, is an isomorphism on $\pi_n$. Compose with $Y_N\simeq Y$.
\end{proof}

The localizations $Y=W_{(p)}$, $p\in S$, satisfy the hypotheses of \cref{lem:correction-map}: they are simple by \cref{lem:local-simple}, their homotopy groups are $A_j\otimes R_p$, and their Postnikov invariants are the localized ones, whose rational images vanish. We choose $j_n$ to send the standard basis to the images in $A_n\otimes R_p$ of the fixed basis of $F_n\subseteq A_n$. Then, by \cref{conv:rationalizations},
\begin{equation}\label{eq:h-rational}
h_{p,n}^*\rho_p^*\iota_n=p^{K_{p,n}}\,\epsilon_n,\qquad h_{p,n}^*\rho_p^*\iota_i=0\quad(i<n),
\end{equation}
where $\epsilon_n\in H^n(K(R_p^{r_n},n);V_n)$ corresponds to the coefficient inclusion $R_p^{r_n}\subset\Q^{r_n}=V_n$. Indeed, maps $K(R_p^{r_n},n)\to K(V_n,n)$ are classified by their effect on $\pi_n$, and for $i<n$ the class $\rho_p^*\iota_i$ is pulled back from $P_{n-1}Y$ (the map $Y\to P_{n-1}Y$ is an isomorphism on $H^i$ for $i\le n-1$, by cellular construction), while the composite of $h_{p,n}$ with $Y\to P_{n-1}Y$ is null.

\subsection{One-coordinate modification}

\begin{lemma}\label{lem:modification}
Let $Y=W_{(p)}$, $p\in S$, and fix a multiplication $\mu_p^0$ on $Y$ with strict unit. For a multiplication $f$ on $Y$ with strict unit and a pointed map $c\colon Y\sm Y\to K(R_p^{r_n},n)$, put
\[
f'=\mu_p^0(f,\ h_{p,n}\circ c\circ\lambda)\colon Y\times Y\to Y,
\]
where $\lambda\colon Y\times Y\to Y\sm Y$ is the quotient map. Then $f'$ has a strict unit, $\delta_i(f'_\Q)=\delta_i(f_\Q)$ for $i<n$, and $\delta_n(f'_\Q)=\delta_n(f_\Q)+p^{K_{p,n}}c_\Q$, where $c_\Q\in D_n$ is the image of the class of $c$ under coefficient change to $V_n$ and the inverse of the isomorphism $(\rho_p\sm\rho_p)^*\colon D_n\to\wt H^n(Y\sm Y;V_n)$.
\end{lemma}

\begin{proof}
Write $\theta=h_{p,n}c\lambda$. It is the basepoint on $Y\vee Y$, so $f'(x,*)=\mu_p^0(x,*)=x$ and $f'(*,y)=y$. Let $\mu^0_{p,\Q}$ be the rationalization of $\mu^0_p$. By \cref{lem:lower-layers}, for each $j$,
\[
\mu^{0*}_{p,\Q}\iota_j=\pr_1^*\iota_j+\pr_2^*\iota_j+\textstyle\sum_l\pr_1^*x_l\cdot\pr_2^*y_l
\]
with $x_l,y_l$ products of classes $\iota_i$, $i<j$, of positive degree. Since $\rho_pf'\simeq\mu^0_{p,\Q}(\rho_pf,\rho_p\theta)$,
\[
(\rho_pf')^*\iota_j=(\rho_pf)^*\iota_j+(\rho_p\theta)^*\iota_j+\textstyle\sum_l(\rho_pf)^*x_l\cdot(\rho_p\theta)^*y_l.
\]
For $j\le n$, \eqref{eq:h-rational} gives $(\rho_p\theta)^*y_l=0$, so the cross terms vanish; for $j<n$ also $(\rho_p\theta)^*\iota_j=0$; and $(\rho_p\theta)^*\iota_n=p^{K_{p,n}}\lambda^*c^*\epsilon_n$. Pulling back along $\rho_p\times\rho_p$, which induces isomorphisms on rational cohomology, translates these identities into the claimed identities for deviations.
\end{proof}

Note that \cref{lem:modification} concerns maps into the full space $Y$: higher rational coordinates may change, but no higher lifting problem arises, since $f'$ already exists.

\subsection{Lattices and degreewise matching}

\begin{lemma}\label{lem:lattices}
Let $L_{R,n}\subseteq D_n$ be the image of $\wt H^n(G_R\sm G_R;F_n\otimes R)$ under coefficient change and $(\rho_R\sm\rho_R)^{*-1}$, and $L_{p,n}\subseteq D_n$ the image of $\wt H^n(W_{(p)}\sm W_{(p)};R_p^{r_n})$ under coefficient change and $(\rho_p\sm\rho_p)^{*-1}$. Then $L_{R,n}$ is a finitely generated $R$-module and $L_{p,n}$ a finitely generated $R_p$-module, and both span $D_n$ over $\Q$.
\end{lemma}

\begin{proof}
For $Y=G_R$ or $W_{(p)}$ with ring $T=R$ or $R_p$, the homology of $Y$, $Y\times Y$ and $Y\vee Y$ is finitely generated over $T$ \cite[Theorem~6.1.4]{MayPonto2012}, hence so is that of $Y\sm Y$ by the long exact sequence and the Noetherian property. \Cref{lem:base-change} shows that the cohomology groups are finitely generated and that their rationalizations are the rational cohomology groups. The rationalization $Y\to G$ induces isomorphisms on rational homology of $Y$, $Y\times Y$ and $Y\vee Y$, hence of $Y\sm Y$, and so on rational cohomology. Thus the images span $D_n$. They are torsion-free and finitely generated over a principal ideal domain, hence free of finite rank.
\end{proof}

Put $C_{p,n}=p^{K_{p,n}}L_{p,n}$, again a full $R_p$-lattice in $D_n$. By \cref{lem:CRT-lattice},
\begin{equation}\label{eq:CRT-degree}
L_{R,n}\lra\bigoplus_{p\in S}D_n/C_{p,n}\quad\text{is surjective.}
\end{equation}

\begin{proposition}\label{prop:matching}
There are multiplications $\mu_R$ on $G_R$ and $\mu_p$ on $W_{(p)}$, $p\in S$, all with strict unit, such that $\mu_{R,\Q}$ and all $\mu_{p,\Q}$ have the same deviations in every degree; in particular they are homotopic relative to $G\vee G$.
\end{proposition}

\begin{proof}
For each $p\in S$ choose an H-structure on $W_{(p)}$ and rectify it to a strict unit; call it $\mu_p^0$ and put $\mu_p^{(1)}=\mu_p^0$. By \cref{lem:lower-layers} all degree-one deviations vanish; put $a_1=0$. Suppose $2\le n\le N$ and that $\mu_p^{(n-1)}$ have been chosen whose deviations in degrees $<n$ equal classes $a_i\in L_{R,i}$. Let $d_{p,n}=\delta_n(\mu^{(n-1)}_{p,\Q})$. By \eqref{eq:CRT-degree} choose $a_n\in L_{R,n}$ with $a_n-d_{p,n}\in C_{p,n}$ for all $p\in S$. Choose $\gamma_{p,n}\in\wt H^n(W_{(p)}\sm W_{(p)};R_p^{r_n})$ whose image in $D_n$, multiplied by $p^{K_{p,n}}$, is $a_n-d_{p,n}$, represent it by a map $c$, and let $\mu_p^{(n)}$ be the map $f'$ of \cref{lem:modification} with $f=\mu_p^{(n-1)}$. Its deviations in degrees $<n$ are unchanged and its $n$-th deviation is $a_n$. After the stage $n=N$, put $\mu_p=\mu_p^{(N)}$.

For each $n$ choose $\gamma_{R,n}\in\wt H^n(G_R\sm G_R;F_n\otimes R)$ with image $a_n$, represent it by $c_{R,n}$, and define the $n$-th coordinate of $\mu_R$ by $x_n+y_n+c_{R,n}(x\sm y)$ in the strict model. Then $\mu_R$ has strict unit and $\mu_{R,\Q}$ has deviations $a_n$, since $\rho_R$ is a product of coefficient maps. By \cref{lem:torsor}, multiplications on $G$ with equal deviations are homotopic relative to $G\vee G$.
\end{proof}

\subsection{Gluing}

\begin{theorem}\label{thm:LC}
Let $W$ be a simple connected CW complex with finitely generated homotopy groups and finite Postnikov height, all of whose rational Postnikov invariants vanish. If $W_{(p)}$ is an H-space for every prime $p\in S$, with $S$ as above, and in particular if $W_{(p)}$ is an H-space for every prime $p$, then $W$ is an H-space.
\end{theorem}

\begin{proof}
We may assume $S\ne\emptyset$. Let $X=W\times W$, $A=W\vee W$, $\nabla\colon A\to W$ the fold map, and take $\mu_R,\mu_p$ from \cref{prop:matching}. Put $f_R=\mu_R(\ell_R\times\ell_R)$ and $f_p=\mu_p(\ell_p\times\ell_p)$; then $f_R|_A=\ell_R\nabla$ and $f_p|_A=\ell_p\nabla$. Let $u=\rho_Rf_R$ and $v_p=\rho_pf_p$, maps $X\to G$. We have $u\simeq\mu_{R,\Q}(g\times g)$ and $v_p\simeq\mu_{p,\Q}((\rho_p\ell_p)\times(\rho_p\ell_p))$; since $\mu_{R,\Q}\simeq\mu_{p,\Q}$ and $g\simeq\rho_p\ell_p$, the maps $u$ and $v_p$ have the same cohomology classes in every coordinate of $G$. Their restrictions to $A$ are $g\nabla$ and $\rho_p\ell_p\nabla$.

Extend the reverse of $\eta_p\nabla$, a homotopy on $A$ from $v_p|_A$ to $g\nabla$, to a homotopy $B_p\colon X\times I\to G$ starting at $v_p$, and let $\bar v_p=B_p(-,1)$. Then $\bar v_p|_A=u|_A$ and $\bar v_p$ has the same absolute classes as $u$, so by \cref{lem:torsor} there is a homotopy $C_p\colon u\simeq\bar v_p$ relative to $A$. The concatenation $H_p$ of $C_p$ and the reverse of $B_p$ is a homotopy $u\simeq v_p$ whose restriction to $A$ is the constant homotopy at $g\nabla$ followed by $\eta_p\nabla$, that is, $\widehat\eta_p\circ(\nabla\times\mathrm{id})$. In the model $P$ of \cref{prop:fracture} for $Z=W$, define
\[
F\colon X\to P,\qquad F(x)=\bigl(f_R(x),(f_p(x))_p,(H_p(x,-))_p\bigr).
\]
Then $F|_A=\chi\nabla$ exactly. By \cref{prop:fracture} and \cref{lem:transfer} there is $\mu\colon X\to W$ with $\mu|_A=\nabla$. This is an H-structure with strict unit.
\end{proof}

\subsection{Comments on the hypotheses}

\begin{proposition}\label{prop:where-hypotheses}
In the proof of \cref{thm:LC}, finite height is used to make the set of Postnikov invariants finite (so that $e$ exists), to make the number of lifting steps in \cref{lem:correction-map} finite (so that $K_{p,n}<\infty$), and to make the matching procedure of \cref{prop:matching} terminate. Finite generation is used in \cref{lem:base-change}, to turn rational vanishing into finite order, to make the ranks $r_n$ and the spaces $D_n$ finite, and to make the lattices of \cref{lem:lattices} finitely generated. The arithmetic square (\cref{prop:fracture}) and the gluing of units use neither hypothesis. An infinite finitely generated fundamental group causes no difficulty: its localizations act trivially by \cref{lem:local-simple}, and $D_1=0$ by \cref{lem:lower-layers}.
\end{proposition}

\begin{corollary}\label{cor:LC-iff}
A simple space $W$ with finitely generated homotopy groups and finite height is an H-space if and only if $W_{(p)}$ is an H-space for every prime $p$.
\end{corollary}

\begin{proof}
Localization preserves H-structures. Conversely, if $W_{(2)}$ is an H-space then so is $W_\Q$, whose Postnikov invariants vanish by \cref{prop:rational-vanishing}; these are the rational images of those of $W$. Apply \cref{thm:LC}.
\end{proof}

The following examples illustrate the two finiteness hypotheses. The second relies on statements in a preprint. Without finite generation, \cref{thm:D} gives simply connected spaces of height two that are locally and rationally split but are not H-spaces. Without finite height, according to Pan's preprint, the example in \cite[Theorems~1.5 and~1.6]{Pan2001} is simply connected of finite type, has the Mislin genus of $K(\Z,2)\times\Omega^2S^6$, and has all finite Postnikov sections H-spaces, but is not an H-space. Pan's construction uses special phantom maps \cite{McGibbon1995,McGibbon1993,Roitberg1994,Roitberg2000} and addresses problems raised in McGibbon's survey of the Mislin genus \cite{McGibbon1994}.

\begin{example}[Rational H-structures are not unique]\label{ex:nonunique-rational}
Let $G=K(\Q,1)\times K(\Q,2)$ with fundamental classes $x,y$, so that $H^*(G;\Q)=\Lambda(x)\otimes\Q[y]$ \cite[Proposition~6.7.2]{MayPonto2012}. For $c\in\Q$ the multiplication $\nu_c$ with $\nu_c^*x=x_1+x_2$ and $\nu_c^*y=y_1+y_2+c\,x_1x_2$ exists and is unital, by \cref{lem:torsor}. If $\tau$ interchanges the factors of $G\times G$, then $\tau^*(x_1x_2)=-x_1x_2$, so the $y$-coordinates of $\nu_c\tau$ and $\nu_c$ differ by $2cx_1x_2\ne0$ for $c\ne0$. Hence $\nu_c$ is not homotopy commutative for $c\ne0$, while $\nu_0$ is. Since homotopy commutativity is invariant under conjugation by self-equivalences, no change of coordinates identifies $\nu_c$ with $\nu_0$. This is why the compatibility in \cref{prop:matching} has to be constructed rather than assumed; compare the compatibility hypotheses in Zabrodsky's mixing of homotopy types \cite{Zabrodsky1976}, \cite[Theorem~9.4.5]{MayPonto2012}.
\end{example}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}

\begin{theorem}\label{thm:A-proof}
Let $W$ be a connected CW complex whose homotopy groups are finitely generated and vanish above some degree. Then the conditions \textup{(i)--(iv)} of \cref{thm:A} are equivalent. The same holds if instead the homotopy groups of $W$ are finite-dimensional rational vector spaces vanishing above some degree.
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(ii). Let $t$ be a normalized Taylor operation. By \cref{thm:simple}, $W$ is simple. By \cref{cor:local-H}, $W_{(p)}$ is an H-space for every prime $p$, and by \cref{cor:rational-invariants-vanish} the rational Postnikov invariants of $W$ vanish. \Cref{thm:LC} shows that $W$ is an H-space. In the rational case, \cref{thm:rational-local} gives the conclusion directly.

(ii)$\Rightarrow$(iii) is \cref{prop:H-to-malcev}, (iii)$\Rightarrow$(iv) is the first part of \cref{lem:siggers-taylor}, and (iv)$\Rightarrow$(i) is its second part. None of these three implications uses any finiteness hypothesis.
\end{proof}

\begin{corollary}\label{cor:taylor-problem}
Let $W$ be as in \cref{thm:A-proof} and let $\Sigma$ be an idempotent set of equations that is not undemanding. If $W$ is compatible with $\Sigma$, strictly or up to homotopy, then $W$ is an H-space.
\end{corollary}

\begin{proof}
By \cref{prop:theory-to-operation}, $W$ admits a normalized Taylor operation. Apply \cref{thm:A-proof}.
\end{proof}

\begin{corollary}\label{cor:sections-H}
Let $W$ be a connected CW complex with finitely generated homotopy groups, of arbitrary height. If $W$ admits a normalized Taylor operation, then every Postnikov section $P_nW$ is an H-space, and $W_{(p)}$ is an H-space at every prime $p$ for which $\pi_iW\otimes\Zp=0$ for all large $i$.
\end{corollary}

\begin{proof}
By \cref{lem:descent} the operation descends to a normalized Taylor operation on $P_nW$, which has finitely generated homotopy groups and finite height. Apply \cref{thm:A-proof}. The second assertion is \cref{cor:local-H}.
\end{proof}

\begin{lemma}\label{lem:nilpotent-simple}
Let $Y$ be a nilpotent space with finitely generated homotopy groups such that $Y_{(p)}$ is simple for every prime $p$. Then $Y$ is simple.
\end{lemma}

\begin{proof}
For a nilpotent group $G$, the kernel of $G\to G_{(p)}$ consists of the torsion elements of order prime to $p$ \cite[Proposition~5.5.2]{MayPonto2012}, \cite{HMR1975}, so $G\to\prod_pG_{(p)}$ is injective. Applied to $G=\pi_1Y$, whose localizations are abelian, this shows that $\pi_1Y$ is abelian. For $n\ge2$, $\pi_nY$ is a finitely generated abelian group and $\pi_nY\to\prod_p\pi_nY\otimes\Zp$ is injective. For $g\in\pi_1Y$ and $x\in\pi_nY$, the element $g\cdot x-x$ maps to zero in every $\pi_nY\otimes\Zp$, because the action localizes and $Y_{(p)}$ is simple; hence $g\cdot x=x$.
\end{proof}

\begin{corollary}[Local-to-global principle for Taylor operations]\label{cor:taylor-local-global}
Let $W$ be a nilpotent CW complex with finitely generated homotopy groups and finite height. Then $W$ admits a normalized Taylor operation if and only if $W_{(p)}$ admits a normalized Taylor operation for every prime $p$.
\end{corollary}

\begin{proof}
If $W$ admits a normalized Taylor operation, it is an H-space by \cref{thm:A-proof}, and so is every $W_{(p)}$, since localization preserves finite products \cite[Proposition~6.2.3]{MayPonto2012}; H-spaces carry normalized Mal'cev operations. Conversely, if every $W_{(p)}$ admits a normalized Taylor operation, then every $W_{(p)}$ is simple by \cref{thm:simple}, so $W$ is simple by \cref{lem:nilpotent-simple}, and every $W_{(p)}$ is an H-space by \cref{thm:local-step}, since $\bigoplus_n\pi_nW\otimes\Zp$ is finitely generated over $\Zp$. By \cref{cor:LC-iff}, $W$ is an H-space.
\end{proof}

\begin{corollary}[Genus invariance]\label{cor:genus}
Let $X$ be an H-space with finitely generated homotopy groups and finite height, and let $Y$ be a space in the Mislin genus of $X$, that is, a nilpotent space of finite type with $Y_{(p)}\simeq X_{(p)}$ for every prime $p$ \cite{Mislin1971,McGibbon1994}. Then $Y$ is an H-space and admits normalized Mal'cev, Siggers and Taylor operations.
\end{corollary}

\begin{proof}
Each $Y_{(p)}\simeq X_{(p)}$ is an H-space, hence simple, so $Y$ is simple by \cref{lem:nilpotent-simple}; it has finitely generated homotopy groups and finite height. Apply \cref{cor:LC-iff} and \cref{prop:H-to-malcev,lem:siggers-taylor}.
\end{proof}

For finite H-complexes, genus invariance of the H-space property is classical and goes back to the work of Mislin, Zabrodsky and Wilkerson on the genus of H-spaces \cite{Mislin1971,Zabrodsky1974,Zabrodsky1976,Wilkerson1975}, see also \cite{McGibbon1994}. \Cref{cor:genus} is the corresponding statement for finite Postnikov pieces of finite type, which are usually infinite complexes. Without finite height it fails: assuming the results of \cite{Pan2001} quoted in \cref{sec:limits}, Pan's spaces lie in the genus of the H-space $K(\Z,2m)\times\Omega^2S^{4m+2}$ but are not H-spaces.

\begin{example}\label{ex:P3S2}
The Postnikov section $P_3S^2$ has $\pi_2=\pi_3=\Z$, and its Postnikov invariant in $H^4(K(\Z,2);\Z)\cong\Z$ is a generator, the square of the fundamental class, up to sign. Indeed $S^2\to P_3S^2$ is $4$-connected, so $H^4(P_3S^2;\Z)\to H^4(S^2;\Z)=0$ is injective. In the integral cohomology Serre spectral sequence of $K(\Z,3)\to P_3S^2\to K(\Z,2)$, the only differential into bidegree $(4,0)$ is the transgression from $(0,3)$. It must be onto and takes a generator to the invariant by naturality from the path fibration \cite{Serre1951,Whitehead1978}. Its rational invariant is nonzero, so by \cref{cor:rational-invariants-vanish} $P_3S^2$ admits no normalized Taylor operation, hence no normalized Mal'cev, Siggers or cyclic operation and no H-structure. The same applies to $P_nS^{2m}$ for $n\ge4m-1$, whose rational Postnikov invariant in degree $4m$ is the square of the fundamental class in suitable rational coordinates, by the minimal model with $dy=x^2$ \cite{Sullivan1977,FHT2001}. By \cref{lem:descent}, $S^{2m}$ itself admits no normalized Taylor operation; for even spheres this also follows from Taylor's theorem \cite[Theorem~1]{Taylor2000} together with Adams' theorem on the Hopf invariant \cite{Adams1960}.
\end{example}

\begin{example}\label{ex:lie}
Let $\Gamma$ be a compact connected Lie group, or more generally a finite H-space \cite{Browder1961,Kane1988,Zabrodsky1976,HiltonRoitberg1969,Stasheff1969,Zabrodsky1972}. Every Postnikov section $P_n\Gamma$ is an H-space, hence carries normalized Mal'cev and Siggers operations. By \cref{ex:Z-summand} it carries no normalized cyclic operation as soon as some homotopy group has a $\Z$ summand, for instance for $n\ge3$ when $\Gamma$ is simple and simply connected, since then $\pi_3\Gamma\cong\Z$.
\end{example}

\begin{remark}\label{rem:no-strict}
\Cref{thm:A-proof} is a statement about homotopy operations. For strict operations on spaces of finite type with finitely many nonzero homotopy groups, which are usually infinite CW complexes, \cref{cor:taylor-problem} gives the positive answer to \cref{prob:taylor} for idempotent theories. Whether the H-structure can be chosen to satisfy additional identities of $\Sigma$, for example homotopy associativity when $\Sigma$ is the theory of groups with extra operations, is a separate question; compare the $A_n$-structures of Stasheff \cite{Stasheff1963a,Stasheff1963b} and the work of Zabrodsky on homotopy associativity \cite{Zabrodsky1970}.
\end{remark}

\section{Classical Mal'cev conditions and contractibility}\label{sec:classical}

In this section we record what the linearization of \cref{sec:basic} gives for the classical Mal'cev conditions of universal algebra \cite{Malcev1954,Jonsson1967,Day1969,HagemannMitschke1973,Gumm1983,Pixley1963,BurrisSankappanavar1981,FreeseMcKenzie1987,HobbyMcKenzie1988}. None of the results needs a finiteness hypothesis.

\subsection{Linear models}

Let $\Sigma$ be a set of equations in a language without constants. A \emph{linear model} of $\Sigma$ is an abelian group $M$ with, for each $a$-ary symbol $F$, endomorphisms $A^F_1,\ldots,A^F_a$ of $M$ such that the operations $F^M(x_1,\ldots,x_a)=\sum_iA^F_ix_i$ satisfy $\Sigma$. Linear models are exactly the abelian groups in the variety of $\Sigma$ in the sense of Taylor \cite[\S5]{Taylor1977}: abelian groups on which the operations of $\Sigma$ are homomorphisms. If $\Sigma$ is idempotent, then $\sum_iA^F_i=\mathrm{id}$ for every $F$. The \emph{trivial} linear model is $M=0$.

\begin{lemma}\label{lem:linear-model}
Let $W$ be a simple connected CW complex compatible with $\Sigma$ up to homotopy. Then $M=\bigoplus_{n\ge1}\pi_nW$ carries the structure of a linear model of $\Sigma$, in which $A^F_i$ is induced by the $i$-th axis map of a pointed representative of $F^W$.
\end{lemma}

\begin{proof}
Replace each $F^W$ by a freely homotopic pointed map (\cref{rem:pointed}); compatibility up to free homotopy is preserved. Term maps of pointed maps are pointed. A pointed map $W^a\to W$ induces on $\pi_n(W^a)=(\pi_nW)^a$ the sum of its axis homomorphisms, because $\pi_1W$ is abelian. By functoriality, the map induced by a term map is the corresponding linear term. Freely homotopic pointed maps into the simple space $W$ induce the same homomorphisms by \eqref{eq:free-change}, so every equation of $\Sigma$ holds in $M$.
\end{proof}

\begin{theorem}\label{thm:contractible}
For an idempotent set of equations $\Sigma$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every connected CW complex compatible with $\Sigma$ up to homotopy is contractible.
\item Every Eilenberg--Mac Lane space $K(M,1)$ that is compatible with $\Sigma$ strictly, by continuous operations, is contractible.
\item $\Sigma$ has no nontrivial linear model.
\end{enumerate}
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(ii) is clear. (ii)$\Rightarrow$(iii): if $M\ne0$ is a linear model, then each $\sum_iA^F_ix_i$ is a homomorphism of abelian groups, realized in the strict model of \cref{con:EM} by a continuous homomorphism $K(M,1)^a\to K(M,1)$, and every equation of $\Sigma$ holds before realization, hence strictly after it. (iii)$\Rightarrow$(i): if $\Sigma$ were undemanding, it would be satisfied by projections on a set with at least two elements, hence by the same projections on $\Z/2$, which is a nontrivial linear model. So $\Sigma$ is not undemanding, and by \cref{prop:theory-to-operation} and \cref{thm:simple} every compatible $W$ is simple. By \cref{lem:linear-model}, $\bigoplus_n\pi_nW$ is a linear model, hence zero, and $W$ is contractible by Whitehead's theorem.
\end{proof}

\Cref{thm:contractible} is a homotopy version, for all homotopy groups at once, of Taylor's description of the group laws obeyed in homotopy by a variety through the groups in its idempotent reduct \cite[Theorem~3.2 and Corollaries~5.2 and~5.11]{Taylor1977}.

\begin{example}\label{ex:CD}
\textup{(a) Jónsson terms.} Suppose $\Sigma$ contains Jónsson's identities \cite{Jonsson1967} for ternary symbols $d_0,\ldots,d_m$:
\begin{gather*}
d_0(x,y,z)\approx x,\qquad d_m(x,y,z)\approx z,\qquad d_i(x,y,x)\approx x,\\
d_i(x,x,z)\approx d_{i+1}(x,x,z)\ (i\text{ even}),\qquad d_i(x,z,z)\approx d_{i+1}(x,z,z)\ (i\text{ odd}).
\end{gather*}
In a linear model write $d_i=A_ix+B_iy+C_iz$. The identity $d_i(x,y,x)\approx x$ gives $B_i=0$ and $C_i=\mathrm{id}-A_i$. Each of the remaining identities then says $A_i=A_{i+1}$. Hence $\mathrm{id}=A_0=A_m=0$ and $M=0$. By \cref{thm:contractible}, every connected CW complex compatible up to homotopy with a congruence distributive variety, that is, with Jónsson terms, is contractible. For homotopy groups this is Taylor's \cite[Corollary~5.11]{Taylor1977}, deduced there from Hales' observation that congruence distributive varieties have factorable congruences.

\textup{(b) Near-unanimity terms.} If $t$ is a $k$-ary near-unanimity term, $k\ge3$, then in a linear model $t=\sum_jA_jx_j$, and the identity with exceptional position $j$ gives $A_j=0$; so $\mathrm{id}=\sum_jA_j=0$. This recovers \cref{cor:NU}. Near-unanimity terms imply Jónsson terms, so (b) is also a special case of (a).

\textup{(c) Pixley terms.} Arithmetical varieties have a Pixley term $p$ with $p(x,y,y)\approx p(x,y,x)\approx p(y,y,x)\approx x$ \cite{Pixley1963}. They are congruence distributive, and the linear computation is immediate: $p=Ax+By+Cz$ with $B+C=0$, $B=0$ and $A+B=0$ forces $A=B=C=0$, contradicting $A+B+C=\mathrm{id}$ unless $M=0$.
\end{example}

\begin{example}\label{ex:not-trivial}
Congruence permutable and congruence modular varieties are not covered by \cref{thm:contractible}: modules satisfy the Mal'cev identities with $p=x-y+z$, and Day and Gumm terms \cite{Day1969,Gumm1983}. For these, Taylor proved that a compatible CW complex is an H-space \cite[Theorem~6.1]{Taylor1981}; for Mal'cev terms this is immediate, since $\mu(x,z)=p(x,*,z)$ has axes $p(x,*,*)\simeq x$ and $p(*,*,z)\simeq z$. The same applies to $k$-permutable varieties, defined by Hagemann--Mitschke terms \cite{HagemannMitschke1973}, by \cite[Theorem~6.1]{Taylor1981}. Conversely, every H-space carries a normalized Mal'cev operation (\cref{prop:H-to-malcev}). \Cref{thm:A} shows that for finite Postnikov pieces of finite type, compatibility with an arbitrary idempotent Taylor theory already implies compatibility with the theory of a Mal'cev operation.
\end{example}

\subsection{Symmetric terms}

\begin{corollary}\label{cor:symmetric}
Let $W$ be a connected CW complex compatible up to homotopy with an idempotent theory $\Sigma$ that has a $k$-ary cyclic or weak near-unanimity term, $k\ge2$. Examples include a commutative idempotent binary operation ($k=2$) and a minority operation ($k=3$), whose three exceptional-input minors all return the exceptional variable and hence give weak near-unanimity. Then $W$ is an H-space and multiplication by $k$ is invertible on every homotopy group of $W$.
\end{corollary}

\begin{proof}
In each case the term map is a normalized operation with equal axes: for a cyclic or weak near-unanimity term substitute the basepoint for all but one variable, as in \cref{cor:equal-axes-special}. For a minority term $m$, the minors $m(y,x,x)$, $m(x,y,x)$, $m(x,x,y)$ are all homotopic, so $m$ is a weak near-unanimity operation. Apply \cref{thm:equal-axes}.
\end{proof}

For example, idempotent quasigroups have the Mal'cev term $(x/y)\cdot(y\backslash z)$, so every space compatible with them up to homotopy is an H-space; if the quasigroups are moreover commutative, multiplication by $2$ is invertible on all homotopy groups. The Eilenberg--Mac Lane space $K(\Z[1/2],n)$ with the strict operation $x\cdot y=\frac12(x+y)$ shows that the second conclusion cannot be improved.

\section{Explicit two-stage examples over \texorpdfstring{$K(\Z,2)$}{K(Z,2)}}\label{sec:cp}

We illustrate \cref{thm:A} on a family of two-stage spaces of finite type for which all three conditions can be decided by hand. H-spaces with two nonzero homotopy groups were studied by Copeland \cite{Copeland1959}, and H-structures on Postnikov systems by Kahn, Arkowitz and Curjel \cite{Kahn1963,ArkowitzCurjel1967,Curjel1968,Arkowitz2011}; the criterion below is a version of their results, which we prove for completeness.

\begin{proposition}\label{prop:primitive}
Let $V$ be a simple connected CW complex, $n\ge2$, $Y=P_{n-1}V$, and $k\in H^{n+1}(Y;\pi_nV)$ the Postnikov invariant.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $P_nV$ is an H-space, then the H-structure $\mu'$ on $Y$ obtained by descent \textup{(\cref{lem:descent})} satisfies $\mu'^*k=\pr_1^*k+\pr_2^*k$.
\item If $Y$ has an H-structure $\mu'$ with $\mu'^*k=\pr_1^*k+\pr_2^*k$, then $P_nV$ is an H-space.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is the primitivity step in the proof of \cref{prop:rational-vanishing}, which used no rationality: the difference $\delta=\mu'^*k-\pr_1^*k-\pr_2^*k$ is a relative class, it pulls back to zero on $P_nV\times P_nV$, and $\wt H^{n+1}(Y\sm Y)\to\wt H^{n+1}(P_nV\sm P_nV)$ is injective by \cref{lem:smash-connectivity}.

(b) Give $\mu'$ a strict unit and write $P=P_nV$ in the path model \eqref{eq:path-model}, with projection $p$ and classifying map $\kappa$. Let $X=P\times P$, $A=P\vee P$, and $f=\kappa\mu'(p\times p)\colon X\to K(\pi_nV,n+1)$. On $A$ we have $f(x,*)=\kappa p(x)$, and the path coordinate of $x$ is a nullhomotopy of it; this gives a nullhomotopy $h$ of $f|_A$. By homotopy extension, $f$ is homotopic to a map $f'$ vanishing on $A$, through a homotopy extending $h$. The class of $f'$ in $H^{n+1}(X,A)$ maps to the class of $f$ in $H^{n+1}(X)$, which is $(p\times p)^*(\pr_1^*k+\pr_2^*k)=0$ since $p^*k=0$. By \cref{lem:rel-inject} the relative class vanishes, so $f'$ is null relative to $A$. Concatenation gives a nullhomotopy $H$ of $f$ restricting to $h$ followed by a constant path. Thus $(z_1,z_2)\mapsto(\mu'(pz_1,pz_2),H(z_1,z_2,-))$ defines a multiplication on $P$. Removing the constant tail by reparametrization on $A$ gives a pointed homotopy to the fold. This proves (b).
\end{proof}

For $r\ge2$ let $g_r=\gcd\{\binom ri:0<i<r\}$. The binomial theorem gives $g_r=\ell$ if $r$ is a power $\ell^s$, $s\ge1$, of a prime $\ell$, and $g_r=1$ otherwise. (Indeed $g_r$ divides $\binom r1=r$. If a prime $\ell$ divides $g_r$, write $r=\ell^sm$ with $\ell\nmid m$; then $(x+y)^r\equiv x^r+y^r$ in $\F_\ell[x,y]$, while $(x+y)^r\equiv(x^{\ell^s}+y^{\ell^s})^m$ contains the term $m\,x^{\ell^s(m-1)}y^{\ell^s}$, so $m=1$. Conversely, if $r=\ell^s$, then $\ell$ divides every $\binom ri$, $0<i<r$, and $\binom{\ell^s}{\ell^{s-1}}$ equals $\ell\binom{\ell^s-1}{\ell^{s-1}-1}$, where the second factor is prime to $\ell$ by comparing coefficients in $(1+x)^{\ell^s-1}\equiv(1+x^{\ell^s})/(1+x)\pmod\ell$.)

\begin{theorem}\label{thm:cp}
Let $r\ge2$, let $A$ be a finitely generated abelian group, $a\in A$, and let $W_{a,r}$ be the homotopy fibre of the map $K(\Z,2)\to K(A,2r)$ representing $a\,\iota^r\in H^{2r}(K(\Z,2);A)\cong A$. Then $\pi_2W_{a,r}=\Z$, $\pi_{2r-1}W_{a,r}=A$, all other homotopy groups vanish, and the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W_{a,r}$ admits a normalized Taylor operation;
\item $W_{a,r}$ is an H-space;
\item $g_r\,a=0$ in $A$.
\end{enumerate}
\end{theorem}

\begin{proof}
The homotopy groups follow from the fibration sequence. Since $H_*(K(\Z,2);\Z)$ is free, $H^{2r}(K(\Z,2);A)\cong A$, via $a\mapsto a\iota^r$, and $H^*(K(\Z,2)^2;A)$ is a direct sum of copies of $A$ indexed by the monomials $\iota_1^i\iota_2^j$. The space $Y=K(\Z,2)=P_{2r-2}W_{a,r}$ has a unique H-structure up to homotopy, because maps $Y\times Y\to Y$ are classified by their effect on $\pi_2$, and it satisfies $\mu'^*\iota=\iota_1+\iota_2$. Hence
\[
\mu'^*(a\iota^r)-a\iota_1^r-a\iota_2^r=\sum_{0<i<r}\binom ri\,a\,\iota_1^i\iota_2^{r-i},
\]
which vanishes if and only if $\binom ria=0$ for all $0<i<r$, that is, if and only if $g_ra=0$. By \cref{prop:primitive}, (ii)$\Leftrightarrow$(iii). (i)$\Leftrightarrow$(ii) is \cref{thm:A}.
\end{proof}

\begin{example}\label{ex:cp-cases}
\textup{(1)} $r=2$, $A=\Z$, $a=1$ gives $P_3S^2$ (\cref{ex:P3S2}); here $g_2a=2\ne0$, in accordance with the nonvanishing rational invariant.
\textup{(2)} $r=2$, $A=\Z/2$, $a=1$: $g_2a=0$, so $W_{1,2}$ is an H-space, although its Postnikov invariant is nonzero; it carries normalized Mal'cev and Siggers operations but is not a product of Eilenberg--Mac Lane spaces.
\textup{(3)} $r=3$, $A=\Z/2$, $a=1$: $g_3a=3a=a\ne0$, so $W_{1,3}$ admits no normalized Taylor operation. Its rationalization and its localizations at odd primes are products of Eilenberg--Mac Lane spaces, so the failure is concentrated at $p=2$. The same computation over $\Z_{(2)}$, using \cref{prop:primitive}, shows that $(W_{1,3})_{(2)}$ is not an H-space, so by \cref{thm:local-step} it admits no normalized Taylor operation either.
\textup{(4)} $r=6$: $g_6=1$, so $W_{a,6}$ admits a normalized Taylor operation only if $a=0$, for every coefficient group $A$.
\end{example}

\section{Reformulation in terms of homotopy clones}\label{sec:clones}

The results of the preceding sections have a natural formulation in the language of clones and minions, which is the language of the modern algebraic theory of (promise) constraint satisfaction \cite{BKW2017,BBKO2021,BOP2018,BartoPinsker2016,BPP2021}. Taylor introduced the clone of a topological space in \cite{Taylor1986}; we use its homotopy version.

\begin{definition}\label{def:hclone}
The \emph{homotopy clone} $\mathrm{hClo}(W)$ of a connected CW complex $W$ is the clone whose $n$-ary members are the free homotopy classes of maps $W^n\to W$, with the classes of the projections as projections and with composition $[f]\circ([g_1],\ldots,[g_n])=[f\circ(g_1,\ldots,g_n)]$. The \emph{pointed homotopy clone} $\mathrm{hClo}_*(W)$ is defined in the same way with pointed maps and pointed homotopies.
\end{definition}

Composition is well defined because composition of maps is compatible with homotopies, and the clone axioms hold because they hold for maps. By Birkhoff's completeness theorem, as in the proof of \cref{prop:theory-to-operation}, $W$ is compatible with $\Sigma$ up to homotopy if and only if there is a clone homomorphism from the clone of term operations of the free algebra of countable rank in the variety of $\Sigma$ to $\mathrm{hClo}(W)$. A height-one identity, or minor identity, is an identity of the form $f(x_{u_1},\ldots,x_{u_a})\approx g(x_{v_1},\ldots,x_{v_b})$ between two operation symbols applied to variables; such identities are preserved by minion homomorphisms \cite{BBKO2021}. The Taylor, Siggers, cyclic, weak near-unanimity and Mal'cev conditions are height-one conditions, once idempotence is expressed as $f(x,\ldots,x)\approx x$.

For an abelian group $M$, let $\mathrm{Lin}(M)$ be the clone whose $n$-ary members are the homomorphisms $M^n\to M$, that is, the maps $\sum_iA_ix_i$ with $A_i\in\End(M)$.

\begin{proposition}\label{prop:linearization-clone}
If $W$ is simple, then taking induced maps on homotopy groups of pointed representatives defines a clone homomorphism
\[
\lambda\colon\mathrm{hClo}(W)\lra\mathrm{Lin}\Bigl(\bigoplus_{n\ge1}\pi_nW\Bigr),
\]
which sends normalized operations to operations $\sum_iA_ix_i$ with $\sum_iA_i=\mathrm{id}$. If $W$ admits a normalized Taylor operation, then $W$ is simple, so $\lambda$ is defined.
\end{proposition}

\begin{proof}
Every free homotopy class contains pointed maps (\cref{rem:pointed}), and two pointed maps in the same free class induce the same homomorphisms by \eqref{eq:free-change}. A pointed map $W^n\to W$ induces $\sum_iA_ix_i$ on $\pi_k(W^n)=(\pi_kW)^n$, where $A_i$ is induced by the $i$-th axis, because $\pi_1W$ is abelian. Composition and projections are preserved by functoriality. The last assertion is \cref{thm:simple}.
\end{proof}

In this language, \cref{thm:contractible} says that an idempotent theory forces contractibility exactly when its term clone admits no clone homomorphism to $\mathrm{Lin}(M)$ with $M\ne0$, and \cref{thm:A} says the following.

\begin{theorem}\label{thm:clone-A}
Let $W$ be a connected CW complex with finitely generated homotopy groups and finite height. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathrm{hClo}(W)$ satisfies some nontrivial idempotent Mal'cev condition, that is, it receives a clone homomorphism from the term clone of an idempotent theory that is not undemanding.
\item $\mathrm{hClo}(W)$ satisfies the Taylor condition, the Siggers condition, or the Mal'cev condition; and then it satisfies all three.
\item $W$ is an H-space.
\end{enumerate}
\end{theorem}

\begin{proof}
A clone homomorphism from the term clone of an idempotent theory sends idempotent terms to normalized operations, so (i) and \cref{prop:theory-to-operation} give a normalized Taylor operation. The rest is \cref{thm:A}.
\end{proof}

For finite idempotent algebras the Taylor, Siggers and cyclic conditions are equivalent, and strictly weaker than the Mal'cev condition \cite{Taylor1977,Siggers2010,KMM2014,BartoKozik2012}. \Cref{thm:clone-A} shows that for homotopy clones of finite Postnikov pieces of finite type the Taylor and Siggers conditions are equivalent to the Mal'cev condition, while the cyclic and weak near-unanimity conditions are strictly stronger (\cref{ex:circle,ex:Z-summand}). Thus, as far as idempotent Mal'cev conditions are concerned, the homotopy clone of such a space either satisfies only the trivial ones or satisfies the Mal'cev condition; in the language of the lattice of interpretability types \cite{GarciaTaylor1984,Neumann1974}, no idempotent condition strictly between the trivial one and the Mal'cev condition separates these spaces from H-spaces. \Cref{prop:E9} shows that the corresponding statement for subclones generated by a single operation is false in infinite height: the subclone of $\mathrm{hClo}(W)$ generated by the Siggers operation $t$ of \cref{prop:E9} and the constant contains no binary member with invertible axes.

\begin{proposition}\label{prop:olsak}
Let $W$ be a connected CW complex admitting a normalized Taylor operation $t$, with no finiteness assumptions. Then $W$ admits a normalized \emph{Ol\v{s}\'ak operation}, that is, a $6$-ary operation $o$ with $o\Delta\simeq\mathrm{id}_W$ and
\[
o(x,y,y,y,x,x)\simeq o(y,x,y,x,y,x)\simeq o(y,y,x,x,x,y)
\]
as maps $W^2\to W$. The operation $o$ can be taken to be a term operation of $t$.
\end{proposition}

\begin{proof}
Let $\mathcal V$ be the variety, in the language of one $a$-ary symbol $F$, axiomatized by all identities $\sigma\approx\sigma'$ whose term maps $\sigma^W,\sigma'^W$, obtained by interpreting $F$ as $t$, are homotopic. Homotopy of maps is compatible with composition, so the set of such identities is closed under substitution and replacement and is an equational theory; the clone of term operations of the free algebra of countable rank in $\mathcal V$ is the subclone of $\mathrm{hClo}(W)$ generated by $[t]$. Since $t\Delta\simeq\mathrm{id}$, the variety $\mathcal V$ is idempotent, and the Taylor identities satisfied by $t$ up to homotopy hold for $F$ in $\mathcal V$. Together with idempotence they form a nontrivial idempotent equational condition: no projection satisfies them, since the identity for position $i$ would become $x\approx y$ if $F$ were the $i$-th projection. By Ol\v{s}\'ak's theorem \cite[Theorem~1.1]{Olsak2017}, $\mathcal V$ therefore has an idempotent $6$-ary term $\omega$ satisfying $\omega(x,y,y,y,x,x)\approx\omega(y,x,y,x,y,x)\approx\omega(y,y,x,x,x,y)$. Then $o=\omega^W$ satisfies these identities up to homotopy by definition of $\mathcal V$, and it is normalized because $\mathcal V$ is idempotent.
\end{proof}

In the two Ol\v{s}\'ak identities the six positions are separated: the first identity distinguishes positions $1,2,4,5$ and the second positions $2,3,5,6$. Hence a normalized Ol\v{s}\'ak operation is a normalized Taylor operation, and \cref{prop:olsak} shows that, for arbitrary connected CW complexes, admitting a normalized Taylor operation and admitting a normalized Ol\v{s}\'ak operation are equivalent. For the Siggers condition the analogous argument needs local finiteness of $\mathcal V$, which is not available in general; under the hypotheses of \cref{thm:A} or \cref{thm:H}, the Siggers condition is equivalent to the Taylor condition for other reasons. Whether every space with a normalized Taylor operation admits a normalized Siggers operation is open (\cref{prob:siggers}).

\subsection{Closure properties}

Height-one conditions behave well under the constructions of homotopy theory. We record the closure properties used later, together with their short proofs. Recall that $R$ is a \emph{homotopy retract} of $W$ if there are pointed maps $i\colon R\to W$ and $r\colon W\to R$ with $ri\simeq\mathrm{id}_R$.

\begin{lemma}\label{lem:height-one-retract}
Let $R$ be a homotopy retract of $W$, via $i$ and $r$. If $t\colon W^a\to W$ is a normalized operation and $t^u\simeq t^v$ for some words $u,v\in\{x_1,\ldots,x_m\}^a$, then $t_R=r\circ t\circ i^a$ is a normalized operation on $R$ with $t_R^u\simeq t_R^v$. In particular, if $W$ admits a normalized Taylor, Siggers, Mal'cev, cyclic, weak near-unanimity or near-unanimity operation, then so does $R$.
\end{lemma}

\begin{proof}
Minors commute with $i$: for every word $w$, $i^a\circ d_w=d_w\circ i^m$, so $t_R^w=r\circ t^w\circ i^m$, and homotopic minors of $t$ give homotopic minors of $t_R$. Normalization: $t_R\Delta=rt\Delta i\simeq ri\simeq\mathrm{id}_R$. Each condition in \cref{def:conditions} other than normalization consists of identities between minors, except that the Mal'cev and near-unanimity conditions compare minors with a projection; since $t\Delta\simeq\mathrm{id}$, the projection $x$ is homotopic to the minor $t(x,\ldots,x)$, so these conditions are also identities between minors of a normalized operation.
\end{proof}

\begin{proposition}\label{prop:closure}
The class of connected CW complexes admitting a normalized Taylor operation is closed under homotopy equivalence, homotopy retracts, finite products and Postnikov sections, and, for nilpotent spaces, under localization at any set of primes. The same holds for normalized Siggers operations and, for each fixed $k\ge2$, for normalized $k$-ary cyclic operations. In particular $W\times W'$ admits a normalized Taylor operation if and only if both $W$ and $W'$ do.
\end{proposition}

\begin{proof}
Homotopy equivalences were treated in \cref{ssec:H} and retracts in \cref{lem:height-one-retract}. Postnikov sections follow from \cref{lem:descent}, which shows that every operation on $W$, together with every homotopy between its minors, descends to $P_nW$, and localization from the fact that localization of nilpotent spaces preserves finite products and homotopies \cite[Proposition~6.2.3 and Theorem~6.1.2]{MayPonto2012}, as in the proof of \cref{cor:local-H}. For products of Siggers or of $k$-ary cyclic operations, take the product operation (\cref{lem:GEM-operations}). For Taylor operations $t$ on $W$ and $t'$ on $W'$ of arities $a$ and $a'$, which may differ, define an operation of arity $a+a'$ on $W\times W'$ by
\[
s\bigl((w_1,w_1'),\ldots,(w_{a+a'},w'_{a+a'})\bigr)=\bigl(t(w_1,\ldots,w_a),\,t'(w'_{a+1},\ldots,w'_{a+a'})\bigr).
\]
It is normalized because $t$ and $t'$ are. For a position $i\le a$, choose words $p,q\in\{x,y\}^a$ with $p_i\ne q_i$ and $t^p\simeq t^q$, and let $u=(p,x,\ldots,x)$ and $v=(q,x,\ldots,x)$; then $s^u\simeq s^v$ coordinatewise, and $u_i\ne v_i$. Positions $i>a$ are treated symmetrically. Finally $W$ and $W'$ are retracts of $W\times W'$ via $w\mapsto(w,*)$ and the projection, which gives the converse.
\end{proof}

\section{Two-stage spaces with rational bottom group}\label{sec:two-stage}

In this section we prove \cref{thm:C}. No finiteness assumption is made: $V$ may be a rational vector space of any dimension and $B$ any abelian group. The case $d=1$, $n=2$ is the case of a simple two-type with rational fundamental group. Throughout, $1\le d<n$, $W$ is a simple connected CW complex with $\pi_dW=V$, $\pi_nW=B$ and no other nonzero homotopy groups, $X=K(V,d)$, $q\colon W\to X$ is the map to the first Postnikov stage, and $k\in H^{n+1}(X;B)$ is the Postnikov invariant, so that $W$ is the homotopy fibre of a map $\kappa\colon X\to K(B,n+1)$ representing $k$ (\S\ref{ssec:postnikov}). The fundamental group acts trivially on $B$ because $W$ is simple, so the fibration is principal \cite[Lemma~3.4.2]{MayPonto2012}.

\subsection{Homology of rational Eilenberg--Mac Lane spaces}

For a rational vector space $V$ put $S_d^r(V)=\Sym^r_\Q(V)$ if $d$ is even and $S^r_d(V)=\Lambda^r_\Q(V)$ if $d$ is odd.

\begin{lemma}\label{lem:rational-EM-homology}
For every rational vector space $V$ and $d\ge1$ there is an isomorphism of graded algebras, natural in $V$,
\[
H_*(K(V,d);\Q)\cong\bigoplus_{r\ge0}S^r_d(V),\qquad S^r_d(V)\text{ in degree }rd,
\]
where the product on the left is the Pontryagin product induced by the addition of $K(V,d)$ and $V$ sits in degree $d$ via the Hurewicz map. The coefficient map $H_j(K(V,d);\Z)\to H_j(K(V,d);\Q)$ is an isomorphism for $j\ge1$. In particular $H_j(K(V,d);\Z)=0$ if $d\nmid j$, and $H_{rd}(K(V,d);\Z)\cong S^r_d(V)$ for $r\ge1$.
\end{lemma}

\begin{proof}
For $V=\Q$, $H^*(K(\Q,d);\Q)$ is polynomial on the fundamental class $u$ if $d$ is even and exterior on $u$ if $d$ is odd \cite[Proposition~6.7.2]{MayPonto2012}, \cite{Serre1953}; in particular it is at most one-dimensional in each degree, and rational homology is its dual. The strict addition $\nu$ satisfies $\nu^*u=u\otimes1+1\otimes u$, since both classes represent $(x,y)\mapsto x+y$ on $\pi_d$. For $d$ even let $z_r$ be dual to $u^r$; expanding $(u\otimes1+1\otimes u)^{r+s}$ gives $z_rz_s=\binom{r+s}{r}z_{r+s}$, so $z_1^r=r!\,z_r$ and the Pontryagin algebra is polynomial on $z_1$. For $d$ odd it is exterior on $z_1$. For $V=\Q^m$ the product $K(\Q,d)^m$ is a model, and the field Künneth theorem \cite[Theorem~3.15]{Hatcher2002} gives the graded tensor product, which is $\Sym$ or $\Lambda$ by the Koszul sign rule.

For arbitrary $V$ choose a basis $(e_i)_{i\in I}$ and form the weak product $Y$ of copies $Y_i$ of a one-zero-cell CW model of $K(\Q,d)$: the union of the finite products $Y_J$, $J\subseteq I$ finite, with the product cells and the weak topology. A compact subset of a CW complex lies in a finite subcomplex \cite[Proposition~A.1]{Hatcher2002}, hence in some $Y_J$. Therefore spheres, homotopies, singular chains and the chains bounding them all lie in finite products, and
\[
\pi_*(Y)=\colim_J\pi_*(Y_J),\qquad H_*(Y;\Q)=\colim_JH_*(Y_J;\Q).
\]
The first identity shows $Y\simeq K(V,d)$ and the second gives the claimed algebra, since every monomial and every relation involves only finitely many basis vectors. Naturality: a homomorphism $F\colon V\to V'$ is $\Q$-linear, and $K(F,d)$ is an H-map up to homotopy because maps $K(V,d)^2\to K(V',d)$ are classified by their effect on $\pi_d$; so $K(F,d)_*$ is multiplicative and equals $S^r_d(F)$ in degree $rd$.

Finally, $\wt H_*(K(V,d);\Z)$ is a rational vector space in each degree \cite[Theorem~5.2.8]{MayPonto2012}, and rationalization commutes with the homology of free chain complexes, so the coefficient map is $\wt H_j(-;\Z)\to\wt H_j(-;\Z)\otimes\Q$, an isomorphism.
\end{proof}

\subsection{Coefficient splitting and multilinear forms}

Write $B=D\oplus R$ as in \cref{lem:D+R}, with $D$ divisible and $\Hom(\Q,R)=0$, and correspondingly $k=(k_R,k_D)$. Put $E_R=\Ext^1(\Q,R)$ and $J_D=\Hom(\Q,D)$; both are rational vector spaces (\cref{lem:Ext-rational}). By the universal coefficient sequence \eqref{eq:UCT}, \cref{lem:rational-EM-homology,lem:D+R,lem:Ext-rational},
\begin{equation}\label{eq:kR-kD}
H^{n+1}(X;R)\cong\Hom_\Q(H_n(X;\Z),E_R),\quad H^{n+1}(X;D)\cong\Hom_\Q(H_{n+1}(X;\Z),J_D).
\end{equation}
For the first isomorphism, $\Hom(H_{n+1}(X;\Z),R)=0$ because $H_{n+1}(X;\Z)$ is rational; for the second, $\Ext^1(H_n(X;\Z),D)=0$ because $D$ is injective. Let $\kappa_R\colon H_n(X;\Z)\to E_R$ and $\kappa_D\colon H_{n+1}(X;\Z)\to J_D$ be the linear maps corresponding to $k_R$ and $k_D$.

\begin{corollary}\label{cor:forms}
If $d\nmid n$ then $k_R=0$. If $n=rd$, then necessarily $r\ge2$, and $k_R$ is determined by the multilinear form
\[
\omega_R(v_1,\ldots,v_r)=\kappa_R(v_1\cdots v_r)\in E_R,\qquad v_i\in V,
\]
which is symmetric for $d$ even and alternating for $d$ odd; $k_R=0$ if and only if $\omega_R=0$. Similarly, if $d\nmid n+1$ then $k_D=0$, and if $n+1=sd$, then $s\ge2$ and $k_D$ is determined by $\omega_D(v_1,\ldots,v_s)=\kappa_D(v_1\cdots v_s)\in J_D$.
\end{corollary}

\begin{proof}
By \cref{lem:rational-EM-homology}, $H_j(X;\Z)$ vanishes unless $d\mid j$, and in degree $rd$ it is spanned by Pontryagin products of elements of $V$. The symmetry follows from graded commutativity. Since $n>d$, the quotients $n/d$ and $(n+1)/d$ are at least $2$ when they are integers.
\end{proof}

\begin{corollary}\label{cor:auto-split}
If $d\ge2$ and neither $n$ nor $n+1$ is divisible by $d$, then $k=0$ and $W\simeq K(V,d)\times K(B,n)$, with no operation hypothesis.
\end{corollary}

\subsection{Rational homology sphere probes}

\begin{lemma}\label{lem:telescope}
For each $d\ge1$ there is a connected CW complex $T_d$ with $\wt H_j(T_d;\Z)=\Q$ for $j=d$ and $0$ otherwise; it is $(d-1)$-connected. For a finite set $J$, $H_{qd}(T_d^J;\Z)\cong\bigoplus_{I\subseteq J,|I|=q}\Q$ for $q\ge1$, and all other positive-degree homology of $T_d^J$ vanishes. For every family $\mathbf v=(v_j)_{j\in J}$ in $V$ there is a map $a_{\mathbf v}\colon T_d^J\to X$ whose effect on $H_d$ sends the generator $1$ of the $j$-th factor to $v_j$, and whose effect on the top class is
\[
(a_{\mathbf v})_*(z_1\times\cdots\times z_{|J|})=v_1\cdots v_{|J|}\in H_{|J|d}(X;\Z).
\]
\end{lemma}

\begin{proof}
Let $T_d$ be the mapping telescope of $S^d\xrightarrow{2}S^d\xrightarrow{3}S^d\xrightarrow{4}\cdots$, with cellular maps of the indicated degrees. Compact subsets lie in finite subtelescopes, each of which deformation retracts to its last sphere. Hence $H_d(T_d;\Z)=\colim(\Z\xrightarrow2\Z\xrightarrow3\cdots)\cong\Q$, the $j$-th generator corresponding to $1/j!$, and all other reduced homology and all homotopy below degree $d$ vanish \cite[Proposition~3.33 and Example~3F.3]{Hatcher2002}. Since $\Q$ is flat, the Künneth theorem \cite[Theorem~3B.6]{Hatcher2002} has no Tor terms and gives the homology of $T_d^J$, using $\Q\otimes\Q=\Q$. By \eqref{eq:UCT}, $H^d(T_d;V)\cong\Hom(\Q,V)$ (for $d=1$ the Ext term is $\Ext^1(\Z,V)=0$), so there is $a_v\colon T_d\to X$ inducing $q\mapsto qv$; let $a_{\mathbf v}$ be the sum, under the addition of $X$, of the $a_{v_j}$ composed with the projections. The formula for the top class is the definition of the Pontryagin product.
\end{proof}

Rational homology spheres of this kind are the Moore spaces $M(\Q,d)$; for $d=1$ the telescope is a model of $K(\Q,1)$. Their use here is essential when $d$ is even: $K(\Q,d)$ itself has rational homology in all multiples of $d$, so an arbitrary map from it need not lift through a nonzero Postnikov invariant.

\begin{lemma}\label{lem:probe-lift}
\textup{(a)} If $n=rd$, every probe $a_{\mathbf v}$ with $|J|<r$ lifts to $W$. \textup{(b)} If $k_R=0$ and $n+1=sd$, every probe $a_{\mathbf v}$ with $|J|<s$ lifts to $W$.
\end{lemma}

\begin{proof}
A map $T\to X$ lifts if and only if its pullback of $k$ vanishes \eqref{eq:path-model}. (a) Here $|J|d<n$, so $H_n(T_d^J)=H_{n+1}(T_d^J)=0$ and $H^{n+1}(T_d^J;B)=0$. (b) The $R$-component pulls back to zero because $k_R=0$. Since $|J|d<n+1$, $H_{n+1}(T_d^J)=0$, and since $D$ is injective, $H^{n+1}(T_d^J;D)\cong\Hom(H_{n+1}(T_d^J),D)=0$. Note that $H_n(T_d^J)$ may be nonzero in case (b), when $d=1$ and $|J|=n$; this is why $k_R$ must be treated first.
\end{proof}

\subsection{Mixed coefficients vanish}

Let $t\colon W^a\to W$ be a pointed operation and write its effect on $\pi_d$ as $t_*(v_1,\ldots,v_a)=\sum_iF_i(v_i)$, with $F_i\in\End_\Q(V)$.

\begin{lemma}\label{lem:qt}
As pointed maps into $X$, $qt\simeq\sum_iK(F_i,d)\circ q\circ\pr_i$.
\end{lemma}

\begin{proof}
$W^a$ is $(d-1)$-connected with $\pi_d=V^a$; by the Hurewicz theorem \cite[Theorem~4.32]{Hatcher2002} (for $d=1$, \cite[Theorem~2A.1]{Hatcher2002} and simplicity), \eqref{eq:UCT} and \eqref{eq:representability}, pointed maps $W^a\to X$ are classified by homomorphisms $V^a\to V$. Both sides induce $\sum_iF_i\pr_i$.
\end{proof}

\begin{lemma}\label{lem:mixed}
If $n=rd$, then $\omega_R(F_{\rho(1)}v_1,\ldots,F_{\rho(r)}v_r)=0$ for every nonconstant $\rho\colon\{1,\ldots,r\}\to\{1,\ldots,a\}$ and all $v_j\in V$. If $k_R=0$ and $n+1=sd$, the same holds for $\omega_D$ and every nonconstant $\rho\colon\{1,\ldots,s\}\to\{1,\ldots,a\}$.
\end{lemma}

\begin{proof}
Let $h=r$, respectively $h=s$, and $J_i=\rho^{-1}(i)$. As $\rho$ is nonconstant, $|J_i|<h$, so by \cref{lem:probe-lift} the probe $a_{\mathbf v|J_i}$ lifts to $b_i\colon T_d^{J_i}\to W$ (the constant map if $J_i=\emptyset$). Let $b\colon T_d^h\to W^a$ have components $b_i\circ\pr_{J_i}$. Then $tb$ is a lift of $qtb$, so $(qtb)^*k=0$. By \cref{lem:qt}, $qtb$ is homotopic to the probe with vectors $F_{\rho(j)}v_j$, which sends the top class to $F_{\rho(1)}v_1\cdots F_{\rho(h)}v_h$. By naturality of \eqref{eq:UCT} and \eqref{eq:kR-kD}, the $R$-component of $(qtb)^*k$ in $H^{n+1}(T_d^r;R)\cong\Ext^1(\Q,R)$ is $\omega_R(F_{\rho(1)}v_1,\ldots)$, and in the second case the $D$-component in $H^{n+1}(T_d^s;D)\cong\Hom(\Q,D)$ is the corresponding value of $\omega_D$. Both vanish.
\end{proof}

\subsection{The algebraic cancellation}

\begin{lemma}\label{lem:cancellation}
Let $V,E$ be rational vector spaces, $h\ge2$, $\omega\colon V^h\to E$ multilinear and $F_1,\ldots,F_a\in\End_\Q(V)$. Assume \textup{(i)} $\omega(F_{\rho(1)}v_1,\ldots,F_{\rho(h)}v_h)=0$ for every nonconstant $\rho$; \textup{(ii)} for each $i$ there are $\delta_j\in\{-1,0,1\}$ with $\delta_i\ne0$ and $\sum_j\delta_jF_j=0$; \textup{(iii)} $S=\sum_jF_j$ is surjective. Then $\omega=0$.
\end{lemma}

\begin{proof}
For fixed $i$, multilinearity and (ii) give
\[
0=\omega\Bigl(F_iv_1,\ldots,F_iv_{h-1},\sum_j\delta_jF_jv_h\Bigr)=\sum_j\delta_j\,\omega(F_iv_1,\ldots,F_iv_{h-1},F_jv_h).
\] The terms with $j\ne i$ vanish by (i), as $h\ge2$; hence $\omega(F_iv_1,\ldots,F_iv_h)=0$. So all allocations vanish. Given $w_1,\ldots,w_h$, choose $v_j$ with $Sv_j=w_j$ by (iii) and expand:
\[
\omega(w_1,\ldots,w_h)=\sum_\rho\omega(F_{\rho(1)}v_1,\ldots,F_{\rho(h)}v_h)=0.
\]
\end{proof}

\begin{lemma}\label{lem:taylor-relations}
A Taylor operation gives the relations \textup{(ii)} of \cref{lem:cancellation}, and if it is normalized then $S=\mathrm{id}_V$.
\end{lemma}

\begin{proof}
If $t^u\simeq t^v$ with $u_i\ne v_i$, restrict to the $x$-axis and apply $\pi_d$: $\sum_{j:u_j=x}F_j=\sum_{j:v_j=x}F_j$. Take $\delta_j=\mathbf 1_{u_j=x}-\mathbf 1_{v_j=x}$. Normalization gives $\sum_jF_j=\mathrm{id}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}}

\begin{theorem}\label{thm:diag-surjective}
If $W$ admits a Taylor operation whose diagonal is surjective on $\pi_dW$, then $k=0$.
\end{theorem}

\begin{proof}
If $d\nmid n$, $k_R=0$ by \cref{cor:forms}. If $n=rd$, \cref{lem:mixed,lem:taylor-relations,lem:cancellation} give $\omega_R=0$, hence $k_R=0$. Now that $k_R=0$ is known, the second half of \cref{lem:mixed} is available; if $d\nmid n+1$ then $k_D=0$ by \cref{cor:forms}, and if $n+1=sd$ the same three lemmas give $\omega_D=0$. Hence $k=0$.
\end{proof}

\begin{theorem}\label{thm:two-stage}
Under the standing hypotheses of this section the following are equivalent: \textup{(1)} $W$ admits a normalized Taylor operation; \textup{(2)} $W$ is an H-space; \textup{(3)} $k=0$; \textup{(4)} $W\simeq K(V,d)\times K(B,n)$.
\end{theorem}

\begin{proof}
(1)$\Rightarrow$(3) is \cref{thm:diag-surjective}, since a normalized operation has diagonal inducing the identity. (2)$\Rightarrow$(3): an H-structure $\mu$ has $F_1=F_2=\mathrm{id}$. Applying \cref{lem:mixed} with the nonconstant allocation $\rho(1)=1$, $\rho(j)=2$ for $j\ge2$ gives $\omega_R=0$ when $n=rd$, so $k_R=0$ in all cases, and then the same allocation gives $\omega_D=0$ when $n+1=sd$. (3)$\Rightarrow$(4) is \eqref{eq:path-model}. (4)$\Rightarrow$(2) and (4)$\Rightarrow$(1): a product of Eilenberg--Mac Lane spaces is a topological abelian group in the strict model, and $x-y+z$ is a normalized Mal'cev operation, hence Taylor (\S\ref{ssec:operations}); these structures transfer along homotopy equivalences.
\end{proof}

\begin{remark}\label{rem:two-stage-scope}
\Cref{thm:two-stage} does not cover bases with rational homotopy in several degrees: a self-map of $\prod_iK(V_i,d_i)$ can have decomposable components, and \cref{lem:qt} fails. It also does not need any compatibility of $t$ with the principal action of $K(B,n)$ on $W$; the operation is always applied to actual lifts. For $d=1$ the probe $T_1$ is a model of $K(\Q,1)$, and for $d=1$, $n=2$ the theorem characterizes simple two-types with rational fundamental group. The order of the argument matters: for $d=1$ a product of $n$ copies of $T_1$ has $H_n\ne0$, and an Ext obstruction with coefficients in $R$ would remain if $k_D$ were treated before $k_R$.
\end{remark}

\subsection{Several rational degrees below the last stage}

For several lower degrees the linear formula in \cref{lem:qt} can fail. We control the additional terms by counting the number of generators in each homology monomial.

\begin{theorem}\label{thm:rational-block}
Let $n\ge2$ and let $W$ be a simple $n$-type with $\pi_jW=V_j$ a rational vector space for $1\le j<n$ and $\pi_nW=B$ an arbitrary abelian group. The four conditions of \cref{thm:two-stage} remain equivalent, with (3) meaning that all Postnikov invariants vanish and (4) meaning that $W$ splits as the product of its Eilenberg--Mac Lane factors.
\end{theorem}

\begin{proof}
Assume $W$ has a normalized Taylor operation $t$ of arity $a$. By descent and induction on $n$ we may identify
\[
P_{n-1}W\simeq X=\prod_{j<n}K(V_j,j)
\]
with projections inducing the chosen identifications on homotopy groups. The initial case $n=2$ uses only the description of $P_1W$. Write $q\colon W\to X$ and let $f\colon X^a\to X$ be the descended operation, so that $qt\simeq f q^a$. Write $F_i$ for the graded endomorphism of $V=\bigoplus_{j<n}V_j$ induced by axis $i$. The Taylor relations and $\sum_iF_i=\id$ hold simultaneously in all degrees by \cref{cor:linear-identities}.

By \cref{lem:rational-EM-homology} and Künneth, the positive integral homology of $X$ equals its positive rational homology. The rational homology algebra is free graded commutative on $V$, each generator primitive under the diagonal. A monomial has \emph{length} $h$ if it contains $h$ generators. The rational homology of $X^a$ has the same description with $V^a$ in place of $V$.

We claim that for homogeneous generators $w_1,\ldots,w_h$ of $H_*(X^a;\Q)$,
\[
f_*(w_1\cdots w_h)\equiv f_*w_1\cdots f_*w_h
\pmod{\text{terms of length }<h}.
\]
Indeed the $s$-fold reduced diagonal kills monomials of length $<s$. On those of length $s$ it gives the sum of the $s!$ graded permutations in $V^{\otimes s}$. This is injective in length $s$, since multiplying the tensor factors gives $s!$ times the original monomial. Naturality first excludes any term of length $s>h$ in the image, by applying this test to its greatest length. Applying the $h$-fold reduced diagonal then proves the claim. On individual generators $f_*$ is the homotopy action by naturality of Hurewicz. None of this requires $f$ to preserve the multiplication on $X$.

Split the coefficients as $B=D\oplus R$ as before. Formula \eqref{eq:kR-kD} applies unchanged to $X$. We treat $\kappa_R$ in degree $N=n$ first, then $\kappa_D$ in degree $N=n+1$ once $k_R=0$. Denote the map under consideration by $\lambda$. In either degree there are no length-one monomials. Suppose inductively that $\lambda$ vanishes on lengths below $h$, with $h\ge2$. Choose homogeneous $v_j\in V_{d_j}$, $1\le j\le h$, with $\sum d_j=N$, and a nonconstant allocation $\rho\colon\{1,\ldots,h\}\to\{1,\ldots,a\}$.

Use the probes of \cref{lem:telescope} in their respective degrees. In input $i$ take the sum of the maps into the individual factors of $X$ from the probes assigned to $i$. This map on the corresponding subproduct lifts to $W$. Indeed its source has homology only up to the sum of those degrees, which is $<N$ by nonconstancy. For $N=n$ this kills both obstructions, and for $N=n+1$ it kills the divisible component while $k_R=0$. Combining the lifts gives $b\colon\prod_jT_{d_j}\to W^a$. The map $qtb\simeq f q^a b$ pulls the invariant back to zero. Under $q^a b$ the ordered top class maps to $w_1\cdots w_h$, with $w_j$ equal to $v_j$ in input $\rho(j)$. Naturality of \eqref{eq:kR-kD}, the length calculation and the inductive vanishing give
\[
0=\lambda(f_*(w_1\cdots w_h))
=\lambda\bigl((F_{\rho(1)}v_1)\cdots(F_{\rho(h)}v_h)\bigr).
\]
Thus the multilinear form on $V^h$ obtained by multiplying, projecting to degree $N$ and applying $\lambda$ vanishes on every mixed allocation. For degree sums different from $N$ this is automatic. By \cref{lem:cancellation} the form vanishes identically. This finishes the induction on length, which stops at $N$. Both components of the invariant therefore vanish. The resulting splitting gives an H-space, and every H-space has a normalized Taylor operation by \cref{prop:H-to-malcev,lem:siggers-taylor}.
\end{proof}

\begin{corollary}\label{cor:all-rational}
If every homotopy group of a connected CW complex $W$ is a rational vector space, then $W$ admits a normalized Taylor operation exactly when it is an H-space, equivalently when it has the homotopy type of a product of Eilenberg--Mac Lane spaces taken in the CW homotopy category.
\end{corollary}

\begin{proof}
A normalized Taylor operation forces simplicity. Every section splits by \cref{lem:descent,thm:rational-block}. For each $j$ take $W\to P_jW$ followed by a projection onto $K(\pi_jW,j)$ inducing the identity on $\pi_j$. Their product is a weak equivalence to the ordinary product, since homotopy groups commute with products. A CW model of that product is the realization of the degreewise direct sum of the simplicial groups in \cref{con:EM}. In each simplicial degree only finitely many summands occur, and the realization is exhausted by finite products. Compactness of spheres and homotopies gives the required weak equivalence to the ordinary product. Thus $W$ is homotopy equivalent to this topological abelian group by CW approximation and Whitehead's theorem. The converse is \cref{prop:H-to-malcev,lem:siggers-taylor}.
\end{proof}

\section{Factorial classes: local splitting without global splitting}\label{sec:factorial}

In this section we prove \cref{thm:D}. The obstruction is an explicit element of $\Ext^1(\Q,\Z)$, constructed from the factorial resolution of \cref{lem:factorial}. Classes of this kind are invisible both rationally and at every single prime; the phenomenon is closely related to the failure of local-to-global principles for groups and spaces that are not of finite type, studied through the Mislin genus and phantom maps \cite{Mislin1971,HMR1975,McGibbon1994,McGibbon1995,Wilkerson1975}.

\subsection{An explicit class in \texorpdfstring{$\Ext^1(\Q,\Z)$}{Ext(Q,Z)}}

For $j\ge1$ write $j!=q_jo_j$, where $q_j=2^{v_2(j!)}$ is the $2$-part and $o_j$ the odd part. Let $z_j$ be the unique integer in $[0,j!)$ with
\begin{equation}\label{eq:zj}
z_j\equiv-1\pmod{q_j},\qquad z_j\equiv0\pmod{o_j}.
\end{equation}
Explicitly, $z_1=0$ and $z_j=o_j\cdot\bigl((-o_j^{-1})\bmod q_j\bigr)$ for $j\ge2$; uniqueness follows from the Chinese remainder theorem. Since $q_j\mid q_{j+1}$ and $o_j\mid o_{j+1}$, the congruences for $z_{j+1}$ reduce to those for $z_j$, so
\begin{equation}\label{eq:aj}
a_j=\frac{z_j-z_{j+1}}{j!}\in\Z.
\end{equation}
The first values are listed in \cref{tab:zj} in \cref{app:arith}. With $F$, $\epsilon$ and $u_j=e_j-(j+1)e_{j+1}$ as in \cref{lem:factorial}, define $a\colon\ker\epsilon\to\Z$ by $a(u_j)=a_j$, and let
\begin{equation}\label{eq:xi}
\xi=[a]\in\coker\bigl(\Hom(F,\Z)\to\Hom(\ker\epsilon,\Z)\bigr)=\Ext^1(\Q,\Z).
\end{equation}

\begin{lemma}\label{lem:xi}
The class $\xi$ is nonzero, its image in $\Ext^1(\Q,\Zp)$ vanishes for every prime $p$, and its image in $\Ext^1(\Q,\Q)$ vanishes.
\end{lemma}

\begin{proof}
Suppose $a$ extends to $F$, and let $x_j\in\Z$ be the value on $e_j$. Then $x_j-(j+1)x_{j+1}=a_j$. Multiplying by $j!$ and using \eqref{eq:aj} shows that $C=z_j-j!\,x_j$ is independent of $j$. The odd part $o_j$ divides both $z_j$ and $j!x_j$, so $3^{v_3(j!)}\mid C$ for all $j$; as $v_3(j!)\to\infty$, $C=0$. But $C\equiv z_2=1\pmod2$, a contradiction. Hence $\xi\ne0$.

Put $x_{j,2}=(z_j+1)/j!\in\Z_{(2)}$ and, for odd $p$, $x_{j,p}=z_j/j!\in\Zp$; integrality follows from \eqref{eq:zj}, since $q_j\mid z_j+1$ and the $p$-part of $j!$ divides $o_j\mid z_j$. In both cases $x_{j,p}-(j+1)x_{j+1,p}=(z_j-z_{j+1})/j!=a_j$, so $e_j\mapsto x_{j,p}$ extends the image of $a$ in $\Hom(\ker\epsilon,\Zp)$ to $F$. The same formula $e_j\mapsto z_j/j!\in\Q$ gives the rational extension. (Of course $\Ext^1(\Q,\Q)=0$ anyway since $\Q$ is injective.)
\end{proof}

The extension of $\Q$ by $\Z$ classified by $\xi$ is
\[
0\lra\Z\xrightarrow{1\mapsto b}E=\bigl(\Z b\oplus F\bigr)\big/\langle u_j-a_jb:j\ge1\rangle\lra\Q\lra0,\qquad e_j\mapsto1/j!,
\]
and the formulas of the proof show directly that it does not split, while it splits after tensoring with each $\Zp$.

\begin{proposition}\label{prop:xi-adelic}
Let $\Pi=\prod_p\Zp$, the product over all primes, $\Delta\colon\Z\to\Pi$ the diagonal and $C=\Pi/\Delta\Z$. Then $C$ is torsion-free, and there is a unique homomorphism $\jmath\colon\Q\to C$ with $\jmath(1)=[\varepsilon_2]$, where $\varepsilon_2\in\Pi$ is the idempotent with component $1$ at $p=2$ and $0$ elsewhere. The connecting homomorphism $\partial\colon\Hom(\Q,C)\to\Ext^1(\Q,\Z)$ of $0\to\Z\to\Pi\to C\to0$ is injective and $\partial(\jmath)=\xi$. Equivalently, $E$ is the pullback of $\Pi\to C$ along $\jmath$.
\end{proposition}

\begin{proof}
If $m\in\Pi$ and $nm=\Delta(c)$ with $n\ne0$, then each component of $m$ equals $c/n$, which therefore lies in every $\Zp$ and hence in $\Z$; so $m\in\Delta\Z$ and $C$ is torsion-free. Define $\beta^{(j)}\in\Pi$ by $\beta^{(j)}_2=x_{j,2}$ and $\beta^{(j)}_p=x_{j,p}$ for odd $p$. By the computation in the proof of \cref{lem:xi},
\begin{equation}\label{eq:beta}
\beta^{(j)}-(j+1)\beta^{(j+1)}=\Delta(a_j).
\end{equation}
Hence $1/j!\mapsto[\beta^{(j)}]$ is compatible with the relations $1/j!=(j+1)\cdot1/(j+1)!$ and defines a homomorphism $\jmath\colon\Q\to C$, with $\jmath(1)=[\beta^{(1)}]=[\varepsilon_2]$ since $z_1=0$. Uniqueness holds because $C$ is torsion-free. The group $\Pi$ has no nonzero divisible subgroup, as no $\Zp$ does, so $\Hom(\Q,\Pi)=0$ and $\partial$ is injective by the long exact $\Ext$ sequence \cite[Chapter~III]{MacLane1963}, \cite[\S3.4]{Weibel1994}. To compute $\partial(\jmath)$, lift $\jmath\circ\epsilon\colon F\to C$ to $e_j\mapsto\beta^{(j)}\in\Pi$; by \eqref{eq:beta} this lift sends $u_j$ to $\Delta(a_j)$, so $\partial(\jmath)$ is represented by $u_j\mapsto a_j$, which is $\xi$.
\end{proof}

\Cref{prop:xi-adelic} gives a second proof that $\xi\ne0$: $\partial$ is injective and $\jmath\ne0$, since $\varepsilon_2\notin\Delta\Z$. It also explains why $\xi$ vanishes locally: after tensoring with $\Zp$, the sequence $0\to\Zp\to\Pi\otimes\Zp$ acquires a retraction given by the $p$-th coordinate. Classes of this kind are an integral shadow of the arithmetic square: the map $\Z\to\Pi$ is the diagonal into the product of all localizations of $\Z$, and $\partial$ embeds $\Hom(\Q,\Pi/\Delta\Z)$ into $\Ext^1(\Q,\Z)$; compare the descriptions of $\Ext(\Q,\Z)$ via derived limits \cite{Jensen1972} and its structure as a real vector space \cite{Wiegold1969,Fuchs2015}.

\subsection{The spaces \texorpdfstring{$W_d$}{Wd}}

Let $V_d=\Q$ if $d$ is even and $V_d=\Q^2$ if $d$ is odd, and $X_d=K(V_d,d)$. By \cref{lem:rational-EM-homology}, $H_{2d}(X_d;\Z)\cong S^2_d(V_d)\cong\Q$ and $H_{2d+1}(X_d;\Z)=0$ (for $d=1$ because $\Lambda^3\Q^2=0$, for $d\ge2$ because $d\nmid2d+1$). We normalize the first isomorphism so that it sends $v^2$ to $1$ when $d$ is even and $v=1$, and $e_1e_2$ to $1$ when $d$ is odd and $e_1,e_2$ is the standard basis. By \eqref{eq:UCT}, for every abelian group $M$,
\begin{equation}\label{eq:HXd}
H^{2d+1}(X_d;M)\cong\Ext^1(H_{2d}(X_d;\Z),M)\cong\Ext^1(\Q,M),
\end{equation}
naturally in $M$. Let $k_d\in H^{2d+1}(X_d;\Z)$ correspond to $\xi$, and let $W_d$ be the homotopy fibre of a representing map $X_d\to K(\Z,2d+1)$.

\begin{lemma}\label{lem:Wd}
$W_d$ is connected and simple, with $\pi_dW_d=V_d$, $\pi_{2d}W_d=\Z$, and no other nonzero homotopy groups. Its Postnikov invariant $k_d$ is nonzero. For $d\ge2$, $W_d$ is simply connected.
\end{lemma}

\begin{proof}
The homotopy groups follow from the exact sequence of the fibration \cite[Corollary~2.2.3]{MayPonto2012}. The fibration is principal, pulled back from the path fibration over $K(\Z,2d+1)$, so $\pi_1$ acts trivially on $\pi_{2d}$ \cite[Lemma~3.4.2]{MayPonto2012}; for $d=1$ the fundamental group $\Q^2$ is abelian, so $W_1$ is simple. Finally $k_d\ne0$ by \cref{lem:xi} and \eqref{eq:HXd}.
\end{proof}

\begin{theorem}\label{thm:Wd-local}
For every prime $p$, $(W_d)_{(p)}\simeq K(V_d,d)\times K(\Zp,2d)$, and $(W_d)_\Q\simeq K(V_d,d)\times K(\Q,2d)$.
\end{theorem}

\begin{proof}
Let $M=\Zp$ or $\Q$, and let $Z_M$ be the homotopy fibre of the composite of $k_d$ with the coefficient map $K(\Z,2d+1)\to K(M,2d+1)$. By naturality of \eqref{eq:HXd}, its class is the image of $\xi$ in $\Ext^1(\Q,M)$, which vanishes by \cref{lem:xi}. Hence $Z_M\simeq X_d\times K(M,2d)$ by \eqref{eq:path-model}. The induced map $W_d\to Z_M$ is the identity on $\pi_d$ and the coefficient map on $\pi_{2d}$, so it localizes homotopy groups. $Z_M$ is simple with local homotopy groups, hence local \cite[Theorem~6.1.1]{MayPonto2012}, and $W_d\to Z_M$ is a localization \cite[Theorem~6.1.2]{MayPonto2012}. These theorems require nilpotence but no finiteness.
\end{proof}

We emphasize that \cref{thm:Wd-local} uses only coefficient naturality of a universal coefficient isomorphism. It does not use any commutation of cohomology with localization for the non-finite-type space $X_d$; such a commutation fails here, since $k_d$ is nonzero but becomes zero in every $H^{2d+1}(X_d;\Zp)$.

\subsection{The induced coordinate projection on \texorpdfstring{$\pi_d W_d$}{the lower homotopy group}}

Let $t\colon W_d^m\to W_d$ be a pointed operation with $t_*=\sum_iF_i$ on $\pi_d$. In the notation of \cref{sec:two-stage}, $B=\Z=R$ has no divisible part and $n=2d$, so $r=2$ and $k_d=k_R$ is determined by the bilinear form $\omega(u,v)=\kappa(uv)\in\Ext^1(\Q,\Z)$, which with our normalization is
\begin{equation}\label{eq:omega-xi}
\omega(u,v)=uv\,\xi\ (d\text{ even}),\qquad\omega(u,v)=\det(u,v)\,\xi\ (d\text{ odd}).
\end{equation}
By \cref{lem:mixed}, $\omega(F_iu,F_jv)=0$ for $i\ne j$. Since $\Ext^1(\Q,\Z)$ is a rational vector space and $\xi\ne0$, $c\,\xi=0$ only for $c=0$.

\begin{theorem}\label{thm:projection}
If $t$ is normalized, then exactly one $F_i$ is the identity and all others are zero.
\end{theorem}

\begin{proof}
For $d$ even write $F_i=a_i\in\Q$. Then $a_ia_j=0$ for $i\ne j$ and $\sum a_i=1$, so exactly one $a_i$ is nonzero and equals $1$. For $d$ odd, $\omega(F_iu,F_jv)=0$ says that every vector in $\im F_i$ is linearly dependent on every vector in $\im F_j$ for $i\ne j$. If all $F_i$ had rank at most one, pick $F_i\ne0$ and $L=\im F_i$; then all $\im F_j\subseteq L$ and $\mathrm{id}=\sum F_j$ would have image in $L$, impossible. So some $F_i$ is surjective, and any nonzero vector in the image of $F_j$, $j\ne i$, would be dependent on all of $\Q^2$; hence $F_j=0$ for $j\ne i$ and $F_i=\mathrm{id}$.
\end{proof}

\begin{corollary}\label{cor:Wd-noTaylor}
$W_d$ admits no normalized Taylor operation and no H-structure.
\end{corollary}

\begin{proof}
If $t$ were normalized Taylor, let $i$ be the coordinate selected by \cref{thm:projection}. A Taylor identity $t^u\simeq t^v$ with $u_i\ne v_i$ would induce the two different projections $V_d^2\to V_d$ on $\pi_d$. An H-structure would yield a normalized Taylor operation by \cref{prop:H-to-malcev,lem:siggers-taylor}.
\end{proof}

\begin{theorem}\label{thm:factorial-examples}
For every $d\ge1$, the space $W_d$ satisfies the conclusions \textup{(a)--(c)} of \cref{thm:D}.
\end{theorem}

\begin{proof}
Combine \cref{lem:Wd}, \cref{thm:Wd-local}, \cref{thm:projection} and \cref{cor:Wd-noTaylor}; the description of $\xi$ is \cref{prop:xi-adelic}.
\end{proof}

\subsection{Which lifts are homotopic to projections?}

Write $q\colon W_d\to X_d$ for the fibration in \eqref{eq:path-model}. The distinction between an operation and its effect on $\pi_d$ matters already for $W_1$.

\begin{theorem}\label{thm:lifts-Wd}
Fix $m\ge1$ and $1\le i\le m$. Consider free homotopy classes of normalized operations $W_d^m\to W_d$ inducing $\pr_i$ on $\pi_d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $d\ge2$, the only class is $[\pr_i]$.
\item If $d=1$, these classes are in bijection with
\[
\prod_{j\ne i}\Ext^1_\Z(\Q^2,\Z).
\]
The zero tuple gives the projection. Every class induces $\pr_i$ on $\pi_2$ as well.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $W=W_d$, $X=X_d$ and $Y=W^m$. The low-degree exact sequence of the cohomology Serre spectral sequence \cite{Serre1951,Whitehead1978} for $Y\to X^m$ gives
\[
0\to H^{2d}(X^m;\Z)\xrightarrow{(q^m)^*}H^{2d}(Y;\Z)
\to\Z^m\xrightarrow{\ \tau\ }H^{2d+1}(X^m;\Z).
\]
The fibre $K(\Z^m,2d)$ has no cohomology in degrees $1,\dots,2d-1$, and the only possible differential from $(0,2d)$ is the transgression. By naturality from the path fibration, $\tau$ sends the $j$-th dual basis element to $\pr_j^*k_d$ up to sign. Restriction to the $j$-th axis and the infinite order of $k_d$ prove injectivity. Now $X^m\simeq K(V_d^m,d)$. By \cref{lem:rational-EM-homology} and \eqref{eq:UCT}, $\Hom(H_{2d}(X^m),\Z)=0$ and $H_{2d-1}(X^m)=0$ unless $d=1$. Consequently
\[
H^{2d}(Y;\Z)=
\begin{cases}
0 & d\ge2,\\
\bigoplus_{j=1}^m\pr_j^*H^2(W;\Z) & d=1,
\end{cases}
\qquad H^2(W_1;\Z)\cong\Ext^1_\Z(\Q^2,\Z).
\]

By \cref{lem:qt} a homotopy from $qt$ to $q\pr_i$ exists. Lift it starting at $t$. The resulting operation and $\pr_i$ are lifts of the same map. Subtracting their path coordinates in \eqref{eq:path-model} gives a map $Y\to\Omega K(\Z,2d+1)$, of class $c\in H^{2d}(Y;\Z)$. Conversely every such class acts by adding loops to the path coordinate, and equality of classes gives a vertical homotopy. This proves (a).

For (b) choose the base homotopy so that its restriction along $\Delta$ agrees up to homotopy relative to the ends with the projection of a chosen free normalization $t\Delta\simeq\id$. Indeed, if the initial restriction is $A$ and the desired one $B$, append the loop of maps $A^{-1}*B$ precomposed with $\pr_i$. Transport of lift classes depends only on the base homotopy relative to its ends. In the path model this follows by prepending the reverse of the path traced under the classifying map, with homotopies of paths giving vertical homotopies. Thus the endpoint over the diagonal is vertically homotopic to $\id$, and $\Delta^*c=0$. Writing $c=\sum_j\pr_j^*c_j$, this says $\sum_j c_j=0$. Conversely this equation ensures normalization. It leaves the $c_j$ for $j\ne i$ arbitrary and fixes $c_i$.

To see that the free class determines the tuple, restrict to an axis $j\ne i$. Here the base map is constant. Any free homotopy of two such lifts projects to a loop at the constant map in the space of maps $W\to X$. Up to homotopy relative to the ends every such loop is constant in the $W$ variable, since
\[
H^1(W\times I,W\times\partial I;\Q^2)\cong H^0(W;\Q^2)=\Q^2
\]
is pulled back from $(I,\partial I)$. Its image under the classifying map is therefore a single loop in the simply connected $K(\Z,3)$, up to relative homotopy. That loop is null, so transport changes no vertical class. This recovers $c_j$ from the free class of the axis. Finally all corrections come from $X^m$ and vanish on $\pi_2$ because $\pi_2(X^m)=0$.
\end{proof}

For example, take $m=2$, $i=1$ and $c_2=(\xi,0)$ under the two summands of $\Ext^1(\Q^2,\Z)$. Adding the loop class $\pr_2^*c_2-\pr_1^*c_2$ to $\pr_1$ gives a normalized operation with the same action on both homotopy groups as $\pr_1$, but its second axis is not nullhomotopic.

\begin{remark}\label{rem:Wd-scope}
The spaces $W_d$ show that \cref{thm:B} fails without finite generation, even for simply connected spaces of height two with all localizations and the rationalization split. They are not counterexamples to the implication from Taylor operations to H-structures, since they admit no normalized Taylor operation. The case $d=1$ is a two-type with fundamental group $\Q^2$; any nonzero class $k\in H^3(K(\Q^2,1);\Z)\cong\Ext^1(\Q,\Z)$ that vanishes locally gives a space of the same kind. Replacing $\xi$ by $c\,\xi$ with $c\in\Q^\times$ does not change the homotopy type of $W_1$, because the self-equivalence $K(A,1)$ of $K(\Q^2,1)$ with $\det A=c$ acts on $H_2(K(\Q^2,1);\Z)=\Lambda^2\Q^2$ by $c$.
\end{remark}

\section{Gluing at finitely many primes without finite type}\label{sec:finite-prime}

In this section we prove \cref{thm:E}. Let $S$ be a finite set of primes. An abelian group is \emph{$S$-primary torsion} if every element is annihilated by an integer whose prime divisors lie in $S$; no common bound on the orders is required.

\begin{lemma}\label{lem:S-torsion}
If $A$ is $S$-primary torsion and $S\ne\emptyset$, then $A\otimes\Z[S^{-1}]=0=A\otimes\Q$, and the localization maps give an isomorphism $A\cong\prod_{p\in S}A\otimes\Zp$.
\end{lemma}

\begin{proof}
Each $a\in A$ is killed by an integer invertible in $\Z[S^{-1}]$, so $a\otimes1=0$; similarly over $\Q$. Substitute into \cref{lem:arith-exact}.
\end{proof}

\begin{lemma}\label{lem:H1-rel}
Let $Y$ be a connected CW complex, $B=Y\times Y$, $A=Y\vee Y$, and $M$ an abelian group. Then $H^1(B,A;M)=0$, and any two maps $B\to K(M,1)$ that agree on $A$ are homotopic relative to $A$.
\end{lemma}

\begin{proof}
With a one-zero-cell model of $Y$, the smash $Y\sm Y$ has no cells in dimension one, so $H^1(B,A;M)\cong\wt H^1(Y\sm Y;M)=0$ by \cref{lem:rel-inject}. The second statement follows from \cref{lem:torsor}.
\end{proof}

\begin{theorem}\label{thm:finite-prime}
Let $W$ be a simple connected CW complex, and suppose there is a finite set $S$ of primes such that $\pi_nW$ is $S$-primary torsion for every $n\ge2$. The fundamental group $\pi_1W$ may be any abelian group. Then $W$ is an H-space if and only if $W_{(p)}$ is an H-space for every $p\in S$. No finite generation and no bound on the Postnikov height is required.
\end{theorem}

\begin{proof}
Localization of nilpotent spaces preserves finite products \cite[Proposition~6.2.3]{MayPonto2012}, so H-structures localize. Conversely assume each $W_{(p)}$, $p\in S$, is an H-space. If $S=\emptyset$, then $W\simeq K(\pi_1W,1)$ by Whitehead's theorem, which is a topological abelian group in the strict model. Let $S\ne\emptyset$, $R=\Z[S^{-1}]$, $A_1=\pi_1W$, and
\[
G_R=K(A_1\otimes R,1),\qquad G=K(A_1\otimes\Q,1)
\]
in strict models, with $\rho_R\colon G_R\to G$ the coefficient map. Maps from a connected CW complex $Y$ to $K(M,1)$ are classified by their effect on $\pi_1$, because $[Y,K(M,1)]_*\cong H^1(Y;M)\cong\Hom(\pi_1Y,M)$ by \eqref{eq:representability}, \eqref{eq:UCT} and \cite[Theorem~2A.1]{Hatcher2002}. Let $\ell_R\colon W\to G_R$ induce $A_1\to A_1\otimes R$. By \cref{lem:S-torsion} all higher homotopy groups of $W$ become zero after tensoring with $R$ or $\Q$, so $\ell_R$ is an $R$-localization and $g=\rho_R\ell_R$ is a rationalization \cite[Theorems~6.1.1 and~6.1.2]{MayPonto2012}. For $p\in S$ fix localizations $\ell_p\colon W\to W_{(p)}$, maps $\rho_p\colon W_{(p)}\to G$ inducing $A_1\otimes\Zp\to A_1\otimes\Q$, and homotopies $\eta_p\colon g\simeq\rho_p\ell_p$, all provided by the classification just quoted. By \cref{prop:fracture}, the map $\chi\colon W\to P$ into the associated arithmetic square is a weak equivalence.

Let $\mu_R$ be the strict addition of $G_R$ and $\mu_p$ an H-structure on $W_{(p)}$ with strict unit. With $X=W\times W$, $A=W\vee W$ and the fold $\nabla$, put $f_R=\mu_R(\ell_R\times\ell_R)$, $f_p=\mu_p(\ell_p\times\ell_p)$, $u=\rho_Rf_R$ and $v_p=\rho_pf_p$. Extend the reverse of $\eta_p\nabla$ to a homotopy $B_p$ starting at $v_p$, with end $\bar v_p$ agreeing with $u$ on $A$. By \cref{lem:H1-rel} there is a homotopy $C_p\colon u\simeq\bar v_p$ relative to $A$; here no comparison of absolute cohomology classes is needed. The concatenation $H_p$ of $C_p$ and the reverse of $B_p$ restricts on $A$ to $\widehat\eta_p\circ(\nabla\times\mathrm{id})$. Then $F=(f_R,(f_p)_p,(H_p)_p)\colon X\to P$ satisfies $F|_A=\chi\nabla$, and \cref{lem:transfer} gives $\mu\colon X\to W$ with $\mu|_A=\nabla$.
\end{proof}

The overlap in this proof is the aspherical space $K(A_1\otimes\Q,1)$, for which the relative group $H^1(X,A;-)$ vanishes. If the overlap had higher Eilenberg--Mac Lane factors, compatibility would require the matching argument of \cref{sec:LC}; this is why the support condition on the higher homotopy groups is imposed.

\begin{corollary}\label{cor:finite-prime-taylor}
Let $W$ be as in \cref{thm:finite-prime}, admitting a normalized Taylor operation, and suppose that $\bigoplus_{i\ge1}\pi_iW\otimes\Zp$ is a finitely generated $\Zp$-module for every $p\in S$. Then $W$ is an H-space.
\end{corollary}

\begin{proof}
By \cref{thm:simple}, $W$ is simple, so the hypotheses of \cref{thm:finite-prime} are meaningful. For $p\in S$, \cref{cor:local-H} shows that $W_{(p)}$ is an H-space. Apply \cref{thm:finite-prime}.
\end{proof}

\begin{example}\label{ex:finite-prime}
Let $S$ be finite and nonempty, $\Z_{(S)}=\Z[1/\ell:\ell\notin S]$ and $T=\bigoplus_{\ell\notin S}\Z/\ell$. Both groups are abelian and not finitely generated, $\Z_{(S)}\otimes\Zp=\Zp$ and $T\otimes\Zp=0$ for $p\in S$. Every simple space $W$ with $\pi_1W\in\{\Z_{(S)},T\}$, finitely many nonzero higher homotopy groups, all finite $S$-groups, falls under \cref{cor:finite-prime-taylor}. On the other hand, if $\pi_1W=\Q$, then $\pi_1W\otimes\Zp=\Q$ is not finitely generated over $\Zp$, and our local step does not apply: for an infinitely generated module, a surjective endomorphism modulo $p$ need not be surjective. For instance, on the $\Zp$-module $\bigoplus_{i\ge0}\Zp$ the endomorphism $1+p\sigma$, with $\sigma$ the shift $e_i\mapsto e_{i+1}$, is the identity modulo $p$, but the first basis vector $e_0$ is not in its image: if $x\ne0$ has top coefficient $x_N\ne0$, then $(1+p\sigma)x$ has coefficient $px_N\ne0$ at $e_{N+1}$.
\end{example}

\begin{remark}
In \cref{cor:finite-prime-taylor} the hypothesis on $\bigoplus_i\pi_iW\otimes\Zp$ forces each $\pi_nW$, $n\ge2$, to be a finite $S$-group, and only finitely many of them to be nonzero. The point of the corollary is that $\pi_1W$ is unrestricted away from $S$. The theorem itself, by contrast, is unconditional and applies to spaces of infinite height whenever prime-local H-structures are available by other means, for example from \cref{thm:compactness} applied to each $W_{(p)}$.
\end{remark}

\section{Unbounded Postnikov towers: a compactness theorem}\label{sec:compactness}

Let $W$ be a simple connected CW complex with $A_n=\pi_nW$, $X=W\times W$, $A=W\vee W$, and $\nabla\colon A\to W$ the fold. Choose a principal Postnikov tower $q_n\colon W\to P_n=P_nW$, $p_n\colon P_n\to P_{n-1}$, in the path model \eqref{eq:path-model} with classifying maps $\kappa_n\colon P_{n-1}\to K(A_n,n+1)$ \cite[Theorem~3.2.1]{MayPonto2012}. For $n\ge2$ put
\[
E_n(W)=H^n(X,A;A_n)\cong\wt H^n(W\sm W;A_n).
\]
By \cref{lem:smash-connectivity}, $E_n(W)\cong\wt H^n(P_{n-1}W\sm P_{n-1}W;A_n)$ depends only on $P_{n-1}W$ and $A_n$.

\subsection{Sets of relative multiplications}

Let $a_n=q_n\nabla\colon A\to P_n$ and
\[
T_n=\{f\colon X\to P_n\mid f|_A=a_n\}/\simeq_A,
\]
the set of homotopy classes relative to $A$. Composition with $p_n$ defines $\rho_n\colon T_n\to T_{n-1}$; no surjectivity is assumed.

\begin{lemma}\label{lem:Tn}
\textup{(a)} If $P_nW$ is an H-space, then $T_n\ne\emptyset$. \textup{(b)} $T_1$ has exactly one element. \textup{(c)} For $n\ge2$, every fibre of $\rho_n$ is a quotient of a torsor under $E_n(W)$, or empty; in particular it has at most $|E_n(W)|$ elements.
\end{lemma}

\begin{proof}
(a) If $\nu$ is an H-structure on $P_n$, then $\nu(q_n\times q_n)|_A\simeq a_n$, and the homotopy extension property of $(X,A)$ produces an element of $T_n$. (b) $P_1=K(A_1,1)$, $T_1\ne\emptyset$ by (a) since $K(A_1,1)$ is a topological abelian group, and $T_1$ has one element by \cref{lem:H1-rel}. (c) Fix $g$ representing a class in $T_{n-1}$. A lift of $g$ through $p_n$ restricting to $a_n$ on $A$ is a family of paths from $\kappa_ng(x)$ to the basepoint, prescribed on $A$. If $H^0$ is one such family and $H$ another, the pointwise difference $H-H^0$ in the strict model of $K(A_n,n+1)$ vanishes at both ends and on $A$, so it is a pointed map $X/A\to\Omega K(A_n,n+1)$; conversely such maps can be added to $H^0$. On homotopy classes this identifies vertical classes of lifts with $[X/A,\Omega K(A_n,n+1)]_*\cong\wt H^n(X/A;A_n)=E_n(W)$. Every class in $\rho_n^{-1}[g]$ is represented by a strict lift of $g$: lift a homotopy relative to $A$ from $p_nh$ to $g$ by the relative homotopy lifting property of the Serre fibration $p_n$ \cite[Theorem~17.2.2]{MayPonto2012}. Passing from vertical homotopy to homotopy relative to $A$ can only identify classes.
\end{proof}

\subsection{Kőnig's lemma and rectification}

\begin{lemma}[Kőnig]\label{lem:konig}
An inverse sequence $S_1\leftarrow S_2\leftarrow\cdots$ of finite nonempty sets has nonempty inverse limit. More generally, the limit is nonempty if all $S_n$ are nonempty and the images $\im(S_m\to S_n)$ stabilize as $m\to\infty$ for each $n$.
\end{lemma}

\begin{proof}
Let $S_n'$ be the stable image in $S_n$, nonempty as a decreasing intersection of nonempty finite sets, or by assumption. The bonding maps restrict to surjections $S'_{n+1}\to S'_n$: if $s\in S'_n$ and $m$ is large enough for both images to have stabilized, a preimage $u\in S_m$ of $s$ maps to an element of $S'_{n+1}$ over $s$. Choose $s_1\in S'_1$ and lift successively.
\end{proof}

This is the classical compactness principle for inverse limits of finite sets, going back to Kőnig's infinity lemma; its role in obstruction theory for towers is analysed through $\varprojlim^1$ in \cite{Milnor1962,BousfieldKan1972,Jensen1972}.

\begin{lemma}\label{lem:rectify}
Given $t_n\in T_n$ with $\rho_n(t_n)=t_{n-1}$ for all $n\ge2$, there are representatives $f_n$ of $t_n$ with $p_nf_n=f_{n-1}$ and $f_n|_A=a_n$ for all $n$.
\end{lemma}

\begin{proof}
Choose $f_1$; given $f_{n-1}$, choose any representative $g_n$ of $t_n$ and lift a homotopy relative to $A$ from $p_ng_n$ to $f_{n-1}$, starting at $g_n$ and constant equal to $a_n$ on $A$. The end of the lift is $f_n$.
\end{proof}

\subsection{Passage to the limit}

\begin{lemma}\label{lem:limit}
Let $L=\varprojlim_nP_n$ and $q=(q_n)\colon W\to L$. Then $q$ is a weak homotopy equivalence.
\end{lemma}

\begin{proof}
The inverse limit of a tower of fibrations is equivalent to its homotopy limit \cite[Proposition~2.2.11]{MayPonto2012}, which has Milnor exact sequences \cite[Proposition~2.2.9]{MayPonto2012}, \cite{Milnor1962}
\[
*\to\varprojlim\nolimits^1_n\pi_{i+1}(P_n)\to\pi_i(L)\to\varprojlim_n\pi_i(P_n)\to*,
\]
together with the analogous statement for $\pi_0$. For fixed $i$ the tower $\pi_i(P_n)$ is eventually constant with identity bonding maps, so its $\varprojlim^1$ is trivial (also in the nonabelian case $i=0$, $\pi_1$) and its limit is $A_i$, identified with $\pi_iW$ via $q$.
\end{proof}

An inverse limit of CW complexes need not have the homotopy type of a CW complex, so Whitehead's theorem cannot be applied to $q$ directly; \cref{lem:transfer} circumvents this.

\begin{theorem}\label{thm:compactness}
Let $W$ be a simple connected CW complex. Then $W$ is an H-space if and only if $\varprojlim_nT_n\ne\emptyset$. In particular, if every $P_nW$ is an H-space and every $E_n(W)$, $n\ge2$, is finite, then $W$ is an H-space. No finite generation and no bound on the height is needed.
\end{theorem}

\begin{proof}
An H-structure with strict unit gives the compatible classes $[q_n\mu]$. Conversely, from compatible classes \cref{lem:rectify} gives compatible maps $f_n$, hence $F=(f_n)\colon X\to L$ with $F|_A=q\nabla$. By \cref{lem:limit,lem:transfer} there is $\mu\colon X\to W$ with $\mu|_A=\nabla$. Under the finiteness hypotheses each $T_n$ is finite and nonempty by \cref{lem:Tn}, and \cref{lem:konig} gives compatible classes.
\end{proof}

\begin{remark}\label{rem:lim1}
Once compatible classes are chosen, there is no further $\varprojlim^1$ obstruction: the Milnor sequence for the tower of spaces of relative multiplications shows that $\varprojlim^1\pi_1$ only parametrizes the different realizations of a given compatible sequence \cite[Proposition~2.2.9]{MayPonto2012}. The genuine obstruction is the possible emptiness of $\varprojlim T_n$ when the $T_n$ are infinite. Stabilization of images is sufficient but not necessary for nonemptiness: the tower $\Z\xleftarrow{2}\Z\xleftarrow2\cdots$ has the coherent element $(0,0,\ldots)$, while the images $2^m\Z$ never stabilize. Assuming Pan's Theorem~1.6 \cite{Pan2001}, his examples (\cref{sec:limits}) show that the limit can be empty although every $T_n$ is nonempty.
\end{remark}

\subsection{Finiteness of the relative groups}

\begin{lemma}\label{lem:En-finite}
Suppose all $A_i$ are finitely generated. Then each $H_j(X,A;\Z)$ is finitely generated, $E_n(W)$ is finitely generated, and $E_n(W)\otimes\Q\cong\wt H^n(W_\Q\sm W_\Q;A_n\otimes\Q)$. In particular $E_n(W)$ is finite if and only if $D_n(W)=\wt H^n(W_\Q\sm W_\Q;A_n\otimes\Q)=0$.
\end{lemma}

\begin{proof}
Finite generation of $H_j(W)$ and $H_j(X)$ follows from \cite[Theorem~4.5.2]{MayPonto2012}, and of $H_j(A)$ and $H_j(X,A)$ from the long exact sequence. The universal coefficient theorem with finitely generated coefficients gives finite generation of $E_n(W)$; tensoring with $\Q$ kills the Ext term and turns the Hom term into $\Hom(H_n(X,A),A_n\otimes\Q)$. The rationalization $W\to W_\Q$ is a rational homology isomorphism \cite[Theorem~6.1.2]{MayPonto2012}, hence so are the induced maps of products, wedges and pairs, by Künneth over $\Q$ and the five lemma.
\end{proof}

\begin{corollary}[Klaus]\label{cor:klaus}
If $W$ is simple, $\pi_1W$ is finitely generated and $\pi_nW$ is finite for $n\ge2$, and every $P_nW$ is an H-space, then $W$ is an H-space.
\end{corollary}

\begin{proof}
By \cref{lem:En-finite}, $E_n(W)\otimes\Q\cong\wt H^n(W_\Q\sm W_\Q;0)=0$ for $n\ge2$, and $E_n(W)$ is finitely generated, hence finite. Apply \cref{thm:compactness}.
\end{proof}

For finite fundamental group this is Klaus's theorem \cite[Theorem~1]{Klaus2003}; our argument allows $\pi_1W$ infinite.

\begin{proposition}\label{prop:rational-criterion}
Assume all $A_i$ are finitely generated and every $P_nW$ is an H-space. Put $V_i=A_i\otimes\Q$ and $G_{<n}=\prod_{i<n}K(V_i,i)$. Then
\[
E_n(W)\otimes\Q\cong V_n\otimes\bigoplus_{\substack{a+b=n\\a,b>0}}H^a(G_{<n};\Q)\otimes H^b(G_{<n};\Q).
\]
Consequently $E_n(W)$ is finite for all $n\ge2$ if and only if $J\cap(C+C)=\emptyset$, where $J=\{n:V_n\ne0\}$ and $C=\{c>0:H^c(\prod_iK(V_i,i);\Q)\ne0\}$.
\end{proposition}

\begin{proof}
By \cref{lem:smash-connectivity} with rational coefficients and \cref{lem:En-finite}, $E_n(W)\otimes\Q\cong\wt H^n(Q\sm Q;V_n)$ with $Q=(P_{n-1}W)_\Q$. Since $P_{n-1}W$ is an H-space, so is $Q$, and $Q$ has finite height and finite-dimensional homotopy groups; by \cref{prop:rational-vanishing}, or \cite[Theorem~9.1.1]{MayPonto2012}, $Q\simeq G_{<n}$. The formula is \cref{lem:lower-layers}. The factors $K(V_i,i)$ with $i\ge n$ have no positive cohomology below degree $n$, so $C\cap[1,n-1]$ is computed by $G_{<n}$.
\end{proof}

\begin{corollary}\label{cor:compactness-taylor}
Let $W$ be a connected CW complex with finitely generated homotopy groups, of arbitrary height, admitting a normalized Taylor operation. If $J\cap(C+C)=\emptyset$ in the notation of \cref{prop:rational-criterion}, then $W$ is an H-space. This applies in particular when
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\pi_nW$ is finite for all $n\ge2$;
\item the rational homotopy of $W$ is concentrated in degrees in an interval $[m,M]$ with $M<2m$;
\item the rational homotopy is concentrated in odd degrees $d_0<d_1<\cdots$ of ranks $r_i$ with $d_k>2\sum_{i<k}r_id_i$ for all $k$, for instance in the degrees $3^k$ with rank one.
\end{enumerate}
\end{corollary}

\begin{proof}
$W$ is simple by \cref{thm:simple}, and every $P_nW$ is an H-space by \cref{cor:sections-H}. \Cref{prop:rational-criterion,thm:compactness} give the main statement. (i) Here $J\subseteq\{1\}$ and $1\notin C+C$. (ii) Every $c\in C$ is at least $m$, so $C+C\subseteq[2m,\infty)$, disjoint from $J\subseteq[m,M]$. (iii) The rational cohomology of $\prod_{i<k}K(V_{d_i},d_i)$ is exterior on $r_i$ generators of degree $d_i$ \cite[Proposition~6.7.2]{MayPonto2012}; a sum $a+b$ of degrees of two exterior monomials uses each generator at most twice, so $a+b\le2\sum_{i<k}r_id_i<d_k$. For $d_i=3^i$ and $r_i=1$, $2\sum_{i<k}3^i=3^k-1<3^k$.
\end{proof}

\begin{example}\label{ex:infinite-En}
Finiteness of the $E_n(W)$ is sufficient but not necessary. The space $W=K(\Z,2)\times K(\Z,4)$ is an H-space, but $E_4(W)\otimes\Q\cong H^2(K(\Q,2);\Q)^{\otimes2}\cong\Q$, so $E_4(W)$ is infinite. In this example $T_4$ is infinite and the images $\im(T_m\to T_4)$ need not stabilize a priori, yet $\varprojlim T_n\ne\emptyset$.
\end{example}

\subsection{Rational lower homotopy and finite higher groups}

\begin{theorem}\label{thm:rational-tail}
Let $b\ge1$ and suppose $\pi_j W$ is a rational vector space for $1\le j\le b$ and is finite for every $j>b$. Then a connected CW complex $W$ admits a normalized Taylor operation if and only if it is an H-space. No uniform bound on the orders or the primes of the finite groups is required.
\end{theorem}

\begin{proof}
Suppose a normalized Taylor operation exists. Then $W$ is simple, and $X=P_bW$ splits as a product of rational Eilenberg--Mac Lane spaces by \cref{lem:descent,thm:rational-block} (directly if $b=1$). Its reduced integral homology consists of rational vector spaces. Hence $X$ has zero reduced homology over each $\F_p$ by the universal coefficient theorem. For any connected CW complex $Y$ and finite abelian group $M$, projection induces an isomorphism
\[
H^*(Y;M)\longrightarrow H^*(X\times Y;M).
\]
For $M=\F_p$ use homological Künneth over the field and duality. The general case follows by induction along a composition series and the long exact sequences of coefficients.

Starting with $F_b=*$, construct a tower $F_j\to F_{j-1}$ for $j>b$ and equivalences $X\times F_j\simeq P_jW$ compatible with the projections. Given the preceding equivalence, the next invariant has finite coefficients, so its pullback comes from $F_{j-1}$ by the displayed isomorphism. Define $F_j$ to be the homotopy fibre of a representative there. The path model \eqref{eq:path-model}, using a homotopy of classifying maps, gives the desired equivalence over the preceding stages. These may be taken as actual maps $X\times F_j\to P_jW$ commuting with the projections by concatenating paths with the chosen homotopy. Each $F_j$ is $b$-connected with finite homotopy groups and finite height, by the fibration sequence.

Let $F$ be a CW approximation to $\varprojlim F_j$. The argument of \cref{lem:limit} shows that its $j$-th section is $F_j$ for $j\ge b$. The compatible maps give a weak equivalence $X\times F\to\varprojlim P_jW$, since in every degree the maps on homotopy groups stabilize to isomorphisms. Thus $W\simeq X\times F$ by \cref{lem:limit} and CW approximation. By \cref{lem:height-one-retract}, $F$ inherits a normalized Taylor operation. Every section of $F$ is an H-space by \cref{lem:descent,thm:A}, so \cref{cor:klaus} makes $F$ an H-space. The product with $X$ is an H-space too. The converse holds for all connected CW complexes.
\end{proof}

\section{Finite-dimensional complexes}\label{sec:spheres}

Every space studied so far has had finitely many nonzero homotopy groups, or at least a controlled Postnikov tower. Finite CW complexes are usually of the opposite kind: by a theorem of Serre \cite{Serre1951}, a simply connected finite complex that is not contractible has infinitely many nonzero homotopy groups. Nevertheless \cref{thm:A} decides them completely, because a finite-dimensional complex is determined, as far as maps out of complexes of bounded dimension are concerned, by a finite Postnikov section. This section proves \cref{thm:H} and applies it to spheres, projective spaces, lens spaces and wedges. For idempotent theories it recovers all seven parts of Taylor's incompatibility theorem \cite[Theorem~1]{Taylor2000} for finite complexes, and it decides infinitely many further spaces that are not covered by that theorem.

\subsection{Taylor operations on finite-dimensional complexes}

\begin{lemma}\label{lem:fg-homotopy}
Let $W$ be a connected CW complex admitting a normalized Taylor operation. If every integral homology group $H_i(W;\Z)$ is finitely generated, for instance if $W$ has finitely many cells in each dimension, then every homotopy group $\pi_iW$ is finitely generated.
\end{lemma}

\begin{proof}
By \cref{thm:simple}, $W$ is simple, and simple spaces are nilpotent. For a nilpotent space, finite generation of all integral homology groups implies finite generation of all homotopy groups \cite[Theorem~4.5.2]{MayPonto2012}; see also \cite[Chapter~II]{HMR1975}. If $W$ has finitely many cells in each dimension, its cellular chain groups, and hence its homology groups, are finitely generated.
\end{proof}

Without a normalized Taylor operation the conclusion of \cref{lem:fg-homotopy} can fail for finite complexes: $\pi_2(S^1\vee S^2)$ is a free $\Z[\pi_1]$-module of rank one, hence free abelian of infinite rank.

\begin{lemma}\label{lem:section-lift}
Let $W$ be a connected CW complex of dimension at most $d$, let $m\ge2d$, and let $j\colon W\to P_mW$ be the $m$-th Postnikov section.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every CW complex $X$ of dimension at most $m$, composition with $j$ induces bijections $[X,W]\to[X,P_mW]$ and $[X,W]_*\to[X,P_mW]_*$ on free and on pointed homotopy classes.
\item If $P_mW$ is an H-space, then so is $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By cellular approximation we may take $j$ cellular, so that its mapping cylinder $M$ is a CW complex containing $W$ as a subcomplex. The retraction $r\colon M\to P_mW$ is a homotopy equivalence with $r|_W=j$, and it is a pointed homotopy equivalence by Whitehead's theorem, so we may replace $P_mW$ by $M$ and $j$ by the inclusion $W\subset M$. The map $j$ induces isomorphisms on $\pi_i$ for $i\le m$, and $\pi_{m+1}M=0$. The exact homotopy sequence of the pair $(M,W)$ therefore gives $\pi_i(M,W)=0$ for $1\le i\le m+1$: for $i\le m$ because $\pi_iW\to\pi_iM$ is onto and $\pi_{i-1}W\to\pi_{i-1}M$ is injective, and for $i=m+1$ because $\pi_{m+1}M=0$ and $\pi_mW\to\pi_mM$ is injective. The pair is $0$-connected since $W$ is path-connected. By the compression lemma \cite[Lemma~4.6]{Hatcher2002}, every map of a CW pair $(Z,A)$ into $(M,W)$ such that $Z\smallsetminus A$ has cells of dimension at most $m+1$ only is homotopic relative to $A$ to a map into $W$.

For surjectivity, let $f\colon X\to M$ be given. Apply the compression lemma to $(X,\emptyset)$, or to $(X,*)$ in the pointed case, where we may assume $f(*)=*$; the cells of $X$ have dimension at most $m$. For injectivity, let $f_0,f_1\colon X\to W$ and let $F\colon X\times I\to M$ be a free homotopy from $f_0$ to $f_1$ in $M$, or a pointed one. Apply the compression lemma to $(X\times I,X\times\partial I)$, or to $(X\times I,X\times\partial I\cup *\times I)$ in the pointed case; the relative cells have dimension at most $m+1$. The result is a homotopy from $f_0$ to $f_1$ in $W$, free or pointed as required.

(b) Let $\mu_P$ be an H-structure on $P_mW$ with strict unit. The product $W\times W$ is a CW complex of dimension at most $2d\le m$ \cite[Theorem~A.6]{Hatcher2002}, so by (a) there is a pointed map $\mu\colon W\times W\to W$ with $j\mu\simeq\mu_P(j\times j)$, pointed. Let $i_1,i_2\colon W\to W\times W$ be the axis inclusions. Then $j\mu i_1\simeq\mu_P(j\times j)i_1=\mu_P(j,*)=j$ by pointed homotopies, and since $W$ has dimension at most $d\le m$, the injectivity in (a) gives $\mu i_1\simeq\mathrm{id}_W$, pointed. Likewise $\mu i_2\simeq\mathrm{id}_W$. Hence $\mu|_{W\vee W}$ is pointed homotopic to the fold map and $\mu$ is an H-structure.
\end{proof}

\begin{theorem}\label{thm:finite-dim}
Let $W$ be a connected CW complex of finite dimension whose integral homology groups are finitely generated; for instance, let $W$ be a finite connected CW complex. Then the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W$ admits a normalized Taylor operation.
\item $W$ is an H-space.
\item $W$ admits a normalized Mal'cev operation.
\item $W$ admits a normalized Siggers operation.
\end{enumerate}
The same holds if the hypothesis on homology is replaced by finite generation of all homotopy groups.
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(ii). Let $d=\dim W$ and $m=2d$. By \cref{lem:fg-homotopy}, or by hypothesis in the last sentence, all homotopy groups of $W$ are finitely generated. By \cref{cor:sections-H}, the Postnikov section $P_mW$ is an H-space, and by \cref{lem:section-lift}(b) so is $W$. The implications (ii)$\Rightarrow$(iii)$\Rightarrow$(iv)$\Rightarrow$(i) hold for all connected CW complexes (\cref{prop:H-to-malcev,lem:siggers-taylor}).
\end{proof}

The proof uses \cref{thm:A} only for the single space $P_{2d}W$, which has finitely many nonzero homotopy groups even though $W$ usually does not. The homotopy type of $W$ is far from being determined by $P_{2d}W$, but its H-structures are: by \cref{lem:section-lift}(a) and \cref{lem:descent}, composition with the Postnikov maps gives bijections
\[
[W\times W,W]_*\lra[W\times W,P_{2d}W]_*\longleftarrow[P_{2d}W\times P_{2d}W,P_{2d}W]_*,
\]
and the injectivity in \cref{lem:section-lift}(a) shows that a class on the left is an H-structure if and only if the corresponding class on the right is one. Thus pointed homotopy classes of H-structures on $W$ and on $P_{2d}W$ correspond bijectively.

\begin{corollary}\label{cor:taylor-problem-finite}
Let $\Sigma$ be an idempotent set of equations that is not undemanding, equivalently \textup{(\cref{prop:theory-to-operation})} not $q$-undemanding for any $q\ge1$. If a finite-dimensional connected CW complex $W$ with finitely generated homology is compatible with $\Sigma$, strictly or up to homotopy, then $W$ is an H-space. Thus Taylor's problem \cite[\S11.5]{Taylor2000} has a positive answer for idempotent theories and finite CW complexes.
\end{corollary}

\begin{proof}
By \cref{prop:theory-to-operation}, $W$ admits a normalized Taylor operation. Apply \cref{thm:finite-dim}.
\end{proof}

For idempotent $\Sigma$, the known special cases listed by Taylor \cite[\S11.5]{Taylor2000} concern suspensions \cite[Theorem~3.1]{Taylor1981} and congruence modular or $k$-permutable theories \cite[Theorem~6.1]{Taylor1981}, as well as means \cite{EGH1962}. \Cref{cor:taylor-problem-finite} covers all idempotent theories with a Taylor term, but only finite-dimensional spaces of finite type, and only up to homotopy. Taylor's problem for non-idempotent theories, and for idempotent theories on infinite complexes with infinitely many nonzero homotopy groups, remains open (\cref{prob:general,prob:nonidempotent}).

\subsection{Cohomological consequences}

The point of \cref{thm:finite-dim} is that every classical obstruction to an H-structure on a finite complex becomes an obstruction to normalized Taylor operations, and hence to compatibility with idempotent Taylor theories. We recall the relevant algebra. Following \cite[\S3.C]{Hatcher2002}, a \emph{Hopf algebra} over a commutative ring $R$ is a connected graded $R$-algebra $A$ with a homomorphism of graded algebras $\Delta\colon A\to A\otimes_RA$ such that $\Delta(\alpha)-\alpha\otimes1-1\otimes\alpha$ lies in $\bigoplus_{0<i<|\alpha|}A^i\otimes A^{|\alpha|-i}$ for $|\alpha|>0$; no coassociativity is required. If $Y$ is an H-space with multiplication $\mu$ and $H^k(Y;R)$ is a finitely generated free $R$-module for every $k$, then the Künneth isomorphism \cite[Theorem~3.15]{Hatcher2002} identifies $\mu^*$ with such a coproduct on $H^*(Y;R)$ \cite[\S3.C]{Hatcher2002}.

\begin{corollary}\label{cor:hopf-obstructions}
Let $W$ be a finite connected CW complex admitting a normalized Taylor operation. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every commutative ring $R$ such that each $H^k(W;R)$ is a finitely generated free $R$-module, in particular for every field, $H^*(W;R)$ is a Hopf algebra;
\item $H^*(W;\Q)$ is an exterior algebra on finitely many generators of odd degree;
\item $\pi_nW\otimes\Q=0$ for every even $n$, and the rationalization $W_\Q$ is equivalent to $\prod_nK(\pi_nW\otimes\Q,n)$, a finite product of rational Eilenberg--Mac Lane spaces of odd degrees.
\end{enumerate}
\end{corollary}

\begin{proof}
By \cref{thm:finite-dim}, $W$ is an H-space, which gives (a). The cohomology ring $H^*(W;\Q)$ is associative and graded commutative \cite[Theorem~3.11]{Hatcher2002} and finite-dimensional in each degree, so by Hopf's theorem \cite[Theorem~3C.4]{Hatcher2002}, \cite{Hopf1941} it is isomorphic as an algebra to the tensor product of an exterior algebra on odd-degree generators and a polynomial algebra on even-degree generators. Since $H^*(W;\Q)$ is finite-dimensional, there are no polynomial generators, which is (b). For (c), $W$ is simple with finitely generated homotopy groups (\cref{lem:fg-homotopy}), and localization preserves finite products \cite[Proposition~6.2.3]{MayPonto2012}, so $W_\Q$ is a connected rational H-space of finite type. By \cite[Theorem~9.1.1]{MayPonto2012}, $W_\Q\simeq\prod_nK(V_n,n)$ with $V_n=\pi_nW\otimes\Q$. Rationalization induces an isomorphism $H^*(W_\Q;\Q)\cong H^*(W;\Q)$ \cite[Theorem~6.1.2]{MayPonto2012}, and $H^*(K(V_n,n);\Q)$ contains the polynomial algebra on $V_n^\vee$ when $n$ is even \cite[Proposition~6.7.2]{MayPonto2012}; since $H^*(W;\Q)$ is finite-dimensional, $V_n=0$ for even $n$, and $V_n\neq0$ for only finitely many $n$ because each nonzero $V_n$ contributes an exterior generator in degree $n$.
\end{proof}

\begin{lemma}\label{lem:free-gc}
Let $A$ be a connected graded-commutative $\Q$-algebra, finite-dimensional in each degree, that is isomorphic to a free graded-commutative algebra $\Lambda V$. If homogeneous $x,y\in A^+$ are linearly independent modulo the decomposables $A^+\cdot A^+$, then $xy\ne0$.
\end{lemma}

\begin{proof}
The indecomposables $Q(A)=A^+/A^+\cdot A^+$ of $\Lambda V$ are $V$. Choose a graded subspace $V'\subset A^+$ that maps isomorphically onto $Q(A)$ and contains $x$ and $y$. The induced map $\varphi\colon\Lambda V'\to A$ is surjective, by induction on the degree, since $A^+=V'+A^+\cdot A^+$. As $V'\cong V$ as graded vector spaces, $\Lambda V'$ and $A\cong\Lambda V$ have the same finite dimension in each degree, so $\varphi$ is an isomorphism. In $\Lambda V'$ the product of two linearly independent elements of $V'$ is nonzero; hence $xy\ne0$.
\end{proof}

\subsection{Examples}

\begin{lemma}\label{lem:cover}
Let $W$ be a connected CW complex that is an H-space. Then its universal cover $\wt W$ is an H-space.
\end{lemma}

\begin{proof}
The universal cover is a CW complex whose cells are the lifts of the cells of $W$ \cite[Appendix, Exercise~1]{Hatcher2002}, and $\wt W\times\wt W$ is simply connected. Let $\mu$ be an H-structure on $W$ with strict unit and $p\colon\wt W\to W$ the covering map. By the lifting criterion \cite[Proposition~1.33]{Hatcher2002}, $\mu(p\times p)$ has a pointed lift $\tilde\mu\colon\wt W\times\wt W\to\wt W$. Its axis map $\tilde\alpha_1=\tilde\mu(-,\tilde *)$ satisfies $p\tilde\alpha_1=\mu(p,*)=p$. Since $p$ induces isomorphisms on $\pi_n$ for $n\ge2$ \cite[Proposition~4.1]{Hatcher2002} and $\pi_1\wt W=0$, the map $\tilde\alpha_1$ induces isomorphisms on all homotopy groups and is a pointed homotopy equivalence by Whitehead's theorem; the same holds for $\tilde\alpha_2$. If $\beta_1,\beta_2$ are pointed homotopy inverses, then $\tilde\mu(\beta_1x,\beta_2y)$ is an H-structure on $\wt W$.
\end{proof}

\begin{proposition}\label{prop:projective}
Let $n\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sphere $S^n$ admits a normalized Taylor operation if and only if $n\in\{1,3,7\}$.
\item The real projective space $\R P^n$ admits a normalized Taylor operation if and only if $n\in\{1,3,7\}$.
\item The complex and quaternionic projective spaces $\C P^n$ and $\HH P^n$ and the octonionic projective plane $\mathbb OP^2$ admit no normalized Taylor operation.
\end{enumerate}
In each negative case, every idempotent set of equations compatible with the space up to homotopy is undemanding.
\end{proposition}

\begin{proof}
All these spaces are finite CW complexes \cite[Examples~0.3, 0.4, 0.6 and~4.47 and \S3.2]{Hatcher2002}, so by \cref{thm:finite-dim} the question is whether they are H-spaces. (a) This is Adams' theorem \cite{Adams1960}, see also \cite{AdamsAtiyah1966}; for $n\in\{1,3,7\}$ the multiplications of unit complex numbers, quaternions and octonions are H-structures. (b) For $n\in\{1,3,7\}$ these multiplications satisfy $(-x)y=-(xy)=x(-y)$ and descend to $\R P^n=S^n/\pm1$. Conversely, if $\R P^n$ is an H-space, then so is its universal cover $S^n$ for $n\ge2$ by \cref{lem:cover}, and (a) applies; this argument is also indicated in \cite[\S3.C]{Hatcher2002}. (c) The rational cohomology rings are $\Q[\alpha]/(\alpha^{n+1})$ with $|\alpha|=2$ or $4$ \cite[Theorem~3.19 and Example~3.40]{Hatcher2002}, and $\Q[\alpha]/(\alpha^3)$ with $|\alpha|=8$ for $\mathbb OP^2$ \cite[\S4.B]{Hatcher2002}. A truncated polynomial algebra on a generator of even degree is not a Hopf algebra over a field of characteristic zero \cite[Example~3C.3]{Hatcher2002}: the generator is primitive for degree reasons, and $0=\Delta(\alpha^{n+1})=\sum_{0<i<n+1}\binom{n+1}i\alpha^i\otimes\alpha^{n+1-i}\ne0$. Alternatively, these rings are not exterior algebras on odd generators, contradicting \cref{cor:hopf-obstructions}(b). The final sentence follows from \cref{prop:theory-to-operation}.
\end{proof}

Part (b) also follows, for $n$ even, from \cref{thm:simple}, because the antipodal map of $S^n$ has degree $-1$ and $\pi_1\R P^n$ acts nontrivially on $\pi_n\R P^n$. For $n\ge2$ and for the octonionic plane, part (c) is not covered by Taylor's theorem \cite[Theorem~1]{Taylor2000}, whose Part~3 concerns spaces with the cohomology ring of an even-dimensional sphere; $\C P^1=S^2$ and $\HH P^1=S^4$ are the only overlaps.

For lens spaces the same method gives a complete answer. Let $m\ge2$, $k\ge0$ and let $L=L^{2k+1}_m(\ell_0,\ldots,\ell_k)$ be the lens space obtained as the quotient of $S^{2k+1}\subset\C^{k+1}$ by the free action of $\Z/m$ generated by $(z_j)\mapsto(e^{2\pi i\ell_j/m}z_j)$, with all $\ell_j$ prime to $m$ \cite[Example~2.43]{Hatcher2002}. It is a finite CW complex with one cell in each dimension $\le2k+1$.

\begin{proposition}\label{prop:lens}
The lens space $L^{2k+1}_m(\ell_0,\ldots,\ell_k)$, $m\ge2$, admits a normalized Taylor operation if and only if it is an H-space, if and only if either $k=0$, or $m=2$ and $2k+1\in\{3,7\}$. In particular no lens space of dimension at least three with fundamental group of order at least three admits a normalized Taylor operation.
\end{proposition}

\begin{proof}
The first equivalence is \cref{thm:finite-dim}. For $k=0$, $L$ is a circle; for $m=2$, $L=\R P^{2k+1}$ and \cref{prop:projective}(b) applies. Let $m\ge3$ and $k\ge1$, and suppose that $L$ is an H-space. With $R=\Z/m$, each $H^i(L;R)$, $0\le i\le2k+1$, is free of rank one over $R$, generated by $\beta^{i/2}$ for $i$ even and by $\alpha\beta^{(i-1)/2}$ for $i$ odd, where $\alpha\in H^1(L;R)$ and $\beta\in H^2(L;R)$ are generators; moreover $\alpha^2=0$ if $m$ is odd and $\alpha^2=\frac m2\beta$ if $m$ is even \cite[Example~3.41]{Hatcher2002}. By \cref{cor:hopf-obstructions}(a), $H^*(L;R)$ is a Hopf algebra. For degree reasons and by the unit condition, $\Delta\alpha=\alpha\otimes1+1\otimes\alpha$ and $\Delta\beta=\beta\otimes1+1\otimes\beta+u$ with $u=c\,\alpha\otimes\alpha$ for some $c\in R$. Using the sign rule $(a\otimes b)(a'\otimes b')=(-1)^{|b||a'|}aa'\otimes bb'$ we get $\Delta(\alpha)^2=\alpha^2\otimes1+1\otimes\alpha^2$. If $m$ is even, comparing with $\Delta(\alpha^2)=\frac m2\Delta\beta$ gives $\frac m2c\,\alpha\otimes\alpha=0$, so $c$ is even. In both cases
\[
u^2=c^2(\alpha\otimes\alpha)(\alpha\otimes\alpha)=-c^2\,\alpha^2\otimes\alpha^2=0,
\]
because $\alpha^2=0$ for odd $m$ and $c^2(\frac m2)^2=(\frac c2)^2m^2\equiv0$ for even $m$. The elements $P=\beta\otimes1+1\otimes\beta$ and $u$ have even degree and commute, so
\[
0=\Delta(\beta^{k+1})=(P+u)^{k+1}=P^{k+1}+(k+1)uP^k.
\]
The term $uP^k$ lies in $\bigoplus H^{\mathrm{odd}}\otimes H^{\mathrm{odd}}$, while $P^{k+1}=\sum_{0<i<k+1}\binom{k+1}i\beta^i\otimes\beta^{k+1-i}$ lies in $\bigoplus H^{\mathrm{even}}\otimes H^{\mathrm{even}}$, and the $\beta^i\otimes\beta^{k+1-i}$ are basis elements of the free $R$-module $H^*(L;R)\otimes_RH^*(L;R)$. Hence $m$ divides $\binom{k+1}i$ for $0<i<k+1$, that is, $m$ divides $g_{k+1}$ in the notation of \cref{sec:cp}. Since $g_{k+1}$ is $1$ or a prime $\ell$, and $m\ge3$, it follows that $m=\ell$ is an odd prime and $k+1$ is a power of $\ell$. Then $2k+1=2\ell^s-1\notin\{1,3,7\}$. By \cref{lem:cover}, the universal cover $S^{2k+1}$ of $L$ would be an H-space, contradicting Adams' theorem.
\end{proof}

Part~6 of Taylor's theorem \cite[Theorem~1]{Taylor2000} covers some of these lens spaces, for all theories. If $m=2r$ with $r\ge3$ odd, the quotient map $\R P^{2k+1}=S^{2k+1}/(\Z/2)\to L$ is an $r$-sheeted covering defined by an action of $(\Z/m)/(\Z/2)$, so it induces an injection on $\F_2$-cohomology \cite[Proposition~3G.1]{Hatcher2002}; as both rings have dimension one in each degree $\le2k+1$, $H^*(L;\F_2)\cong\F_2[\alpha]/(\alpha^{2k+2})$, and Part~6 applies when $2k+2$ is not a power of~$2$. On the other hand, for a field $F$ of characteristic prime to $m$ the ring $H^*(L;F)$ is that of $S^{2k+1}$, and for a field of characteristic dividing $m$ every $H^i(L;F)$ with $0\le i\le2k+1$ is one-dimensional, by the universal coefficient theorem. If $m$ is divisible by $4$, reducing the relation $\alpha^2=\frac m2\beta$ modulo $2$ shows that every class of degree one in $H^*(L;\F_2)$ has square zero, so $H^*(L;\F_2)$ is not a truncated polynomial ring on a class of degree one. Comparing dimensions and squares of classes of degree one, one checks that for $k\ge1$ and $m$ odd or divisible by $4$ none of the seven hypotheses of Taylor's theorem holds for $L$.

We do not know a reference that covers all lens spaces in this way, although special cases are certainly classical; for instance \cite[Example~3C.3]{Hatcher2002} contains the argument for $\R P^n$ with $\F_2$-coefficients.

\begin{proposition}\label{prop:wedge}
Let $X$ and $Y$ be finite connected CW complexes with $\wt H^*(X;\Q)\ne0$ and $\wt H^*(Y;\Q)\ne0$. Then $X\vee Y$ admits no normalized Taylor operation. In particular no wedge $S^{n_1}\vee\cdots\vee S^{n_r}$ with $r\ge2$ and all $n_i\ge1$ admits one.
\end{proposition}

\begin{proof}
Suppose it does. By \cref{cor:hopf-obstructions}(b), $A=H^*(X\vee Y;\Q)$ is a free graded-commutative algebra. Reduced cohomology of a wedge is the product ring, $\wt H^*(X\vee Y;\Q)\cong\wt H^*(X;\Q)\times\wt H^*(Y;\Q)$ \cite[Example~3.14]{Hatcher2002}. Let $x\in\wt H^a(X;\Q)$ and $y\in\wt H^b(Y;\Q)$ be nonzero of minimal degrees $a$ and $b$. The decomposables of $A$ are $\wt H^*(X)\cdot\wt H^*(X)\times\wt H^*(Y)\cdot\wt H^*(Y)$, which vanish in degrees below $2a$ on the first factor and below $2b$ on the second, so $x$ and $y$ are linearly independent modulo decomposables. By \cref{lem:free-gc}, $xy\ne0$; but $xy=0$ in the product ring.
\end{proof}

Products and retracts give further examples. By \cref{prop:closure}, a product of finite complexes admits a normalized Taylor operation if and only if each factor does; for instance $S^2\times S^3$ admits none, while $S^3\times S^7\times\R P^7$ and every connected compact Lie group, being H-spaces, admit normalized Mal'cev and Siggers operations. Retracts also give obstructions for spaces that are far from finite.

\begin{corollary}\label{cor:retract-obstruction}
Let $W$ be any connected CW complex that has, as a homotopy retract, a finite connected CW complex which is not an H-space; for instance $W=S^{2}\vee Y$ or $W=\C P^n\times Y$ for an arbitrary connected CW complex $Y$. Then $W$ admits no normalized Taylor operation, and every idempotent theory compatible with $W$ up to homotopy is undemanding.
\end{corollary}

\begin{proof}
By \cref{lem:height-one-retract}, a normalized Taylor operation on $W$ would give one on the retract, which is impossible by \cref{thm:finite-dim}. The last assertion follows from \cref{prop:theory-to-operation}.
\end{proof}

No finiteness assumption on $Y$ is needed in \cref{cor:retract-obstruction}; the spaces $W$ there may have homotopy groups that are not finitely generated, and \cref{thm:A,thm:F} do not apply to them directly.

\subsection{Comparison with Taylor's theorem}

Taylor's theorem \cite[Theorem~1]{Taylor2000} asserts that every theory, idempotent or not, compatible up to homotopy with a path-connected space $A$ of one of seven kinds is undemanding. For idempotent theories and finite CW complexes, \cref{thm:finite-dim} recovers the following parts.

\begin{corollary}\label{cor:taylor-recovered}
Let $A$ be a finite connected CW complex satisfying one of the following conditions. Then every idempotent theory compatible with $A$ up to homotopy is undemanding.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $A$ is a sphere $S^n$ with $n\notin\{1,3,7\}$ \textup{(Taylor's Part~1)}.
\item $\pi_1A$ is nonabelian, for instance free of finite rank at least two \textup{(this includes Part~2)}.
\item $H^*(A;F)$ is isomorphic to the cohomology ring of an even-dimensional sphere for some field $F$ \textup{(Part~3)}.
\item $H^*(A;F)$ is isomorphic to the cohomology ring of the closed orientable surface of genus two for some field $F$ \textup{(Part~4)}.
\item $H^*(A;\F_2)$ is isomorphic to the mod $2$ cohomology ring of the Klein bottle \textup{(Part~5)}.
\item $H^*(A;\F_2)\cong\F_2[\alpha]/(\alpha^{n+1})$ with $|\alpha|=1$ and $n+1$ not a power of $2$ \textup{(Part~6)}.
\item $H^*(A;F)$ is isomorphic to the cohomology ring of the figure-eight for some field $F$ \textup{(Part~7 assumes $\operatorname{char} F\ne2$)}.
\end{enumerate}
\end{corollary}

\begin{proof}
By \cref{prop:theory-to-operation} and \cref{thm:finite-dim}, it suffices to show that $A$ is not an H-space. Case (1) is Adams' theorem and case (2) holds because H-spaces have abelian fundamental groups. For cases (3), (4) and (7), the Euler characteristic of a finite complex is independent of the coefficient field \cite[Theorem~2.44]{Hatcher2002}. These three rings give Euler characteristics $2,-2,-1$, respectively. A finite connected H-space has rational exterior cohomology on odd generators by \cref{cor:hopf-obstructions} and \cref{prop:H-to-malcev}, so its Euler characteristic is either $0$ or $1$.

In case (5) take independent degree-one classes $x,y$ with $xy=0$ in the mod $2$ cohomology of the Klein bottle \cite[Example~3.8]{Hatcher2002}. Both would be primitive in the coproduct of \cref{cor:hopf-obstructions}(a). Thus $0=\Delta(xy)=x\otimes y+y\otimes x$, impossible by independence. In case (6) the primitive element $\alpha$ satisfies $\alpha^{n+1}=0$. The binomial expansion of its coproduct forces every intermediate binomial coefficient to be even. By the calculation in \cref{sec:cp}, $n+1$ is a power of $2$, a contradiction.
\end{proof}

Taylor's theorem also applies to non-idempotent theories and arbitrary path-connected spaces satisfying its hypotheses. In Part~7 Taylor assumes the field has characteristic different from $2$. For finite CW complexes and idempotent theories the Euler characteristic argument removes that restriction. \Cref{thm:finite-dim} applies to every finite complex that is not an H-space, for instance to $\C P^n$, $\HH P^n$, $\mathbb OP^2$, lens spaces with $m\ge3$ and $k\ge1$, and wedges of at least two positive-dimensional spheres, which answers, for idempotent theories, the request for generalizations to further surfaces and wedges made in \cite[\S11.1]{Taylor2000}. The two proofs are of a completely different nature: Taylor works with free algebras and cohomology rings, while \cref{thm:finite-dim} passes through Postnikov sections, cyclic terms and the arithmetic square.

\subsection{Equal-axis operations on finite complexes}

\begin{corollary}\label{cor:equal-axes-finite}
Let $W$ be a finite connected CW complex admitting a normalized operation of arity $k\ge2$ whose $k$ axis maps are homotopic, for instance a normalized cyclic, weak near-unanimity or mean operation; or let $W$ be compatible up to homotopy with an idempotent theory with a $k$-ary cyclic or weak near-unanimity term, such as the theory of idempotent commutative binary operations \textup{(}$k=2$\textup{)} or a theory with a minority term \textup{(}$k=3$\textup{)}. Then $W$ is contractible.
\end{corollary}

\begin{proof}
By \cref{thm:G}(a), proved in \cref{sec:equal-axes}, and by \cref{cor:symmetric} in the case of theories, $W$ is an H-space on which multiplication by $k$ is an automorphism of every homotopy group. By \cref{lem:fg-homotopy} the homotopy groups are finitely generated abelian groups, and a finitely generated abelian group on which multiplication by $k$ is bijective is finite of order prime to $k$. Hence $\pi_*(W_\Q)=\pi_*(W)\otimes\Q=0$, so $W_\Q$ is contractible, and $\wt H_*(W;\Q)\cong\wt H_*(W_\Q;\Z)=0$ \cite[Theorem~6.1.2]{MayPonto2012}. In particular the Euler characteristic of $W$, the alternating sum of the numbers of its cells, is $\chi(W)=\sum_i(-1)^i\dim_\Q H^i(W;\Q)=1$. The argument proving \cite[Theorem~2.44]{Hatcher2002}, applied to the cellular cochain complex with coefficients in a field $F$, which computes $H^*(W;F)$ \cite[Theorem~3.5]{Hatcher2002}, gives $\chi(W)=\sum_i(-1)^i\dim_FH^i(W;F)$ for every field $F$.

Now fix a prime $p$. By \cref{cor:hopf-obstructions}(a), $A=H^*(W;\F_p)$ is a finite-dimensional, commutative and associative Hopf algebra over $\F_p$. By Borel's structure theorem \cite[\S3.C]{Hatcher2002}, \cite{Kane1988}, $A$ is isomorphic as an algebra to a tensor product of algebras of the forms $\Lambda_{\F_p}[\alpha]$ with $|\alpha|$ odd and $\F_p[\alpha]/(\alpha^{p^i})$ with $i\ge1$ and $|\alpha|$ even if $p\ne2$; polynomial factors cannot occur since $A$ is finite-dimensional. The Euler characteristic $\sum_j(-1)^j\dim A^j$ is multiplicative for tensor products. It is $0$ for $\Lambda[\alpha]$ with $|\alpha|$ odd and for $\F_2[\alpha]/(\alpha^{2^i})$ with $|\alpha|$ odd, and it is $p^i\ge2$ for $\F_p[\alpha]/(\alpha^{p^i})$ with $|\alpha|$ even. Since $\chi(W)=1$, there are no factors at all, and $\wt H^*(W;\F_p)=0$. This argument is the one suggested in \cite[\S3.C, Exercise~9]{Hatcher2002}, which asks for a proof, by the theorems of Hopf and Borel, that a connected finite H-complex with nonzero reduced integral cohomology has Euler characteristic zero.

Thus $\wt H^*(W;F)=0$ for $F=\Q$ and for every $F=\F_p$. If some $\wt H_n(W;\Z)$ were nonzero, then for the least such $n$ the universal coefficient sequence \eqref{eq:UCT} would give $H^n(W;F)\cong\Hom(H_n(W;\Z),F)\ne0$ for $F=\Q$ or a suitable $\F_p$. Hence $\wt H_*(W;\Z)=0$. As $\pi_1W$ is abelian, $\pi_1W\cong H_1(W;\Z)=0$, and the Hurewicz and Whitehead theorems \cite[Theorems~4.32 and~4.5]{Hatcher2002} show that $W$ is contractible.
\end{proof}

For means on compact polyhedra, contractibility is classical; see Eckmann \cite{Eckmann1954}, Eckmann, Ganea and Hilton \cite{EGH1962} and Hilton's later account \cite{Hilton1997}. \Cref{cor:equal-axes-finite} extends it to operations, such as cyclic and weak near-unanimity operations, that need not be symmetric. The hypothesis that $W$ be finite cannot be dropped: $K(\Z[1/k],n)$ carries a strict normalized $k$-ary mean (\cref{ex:cyclic-EM}). Nor can the equal-axis hypothesis be weakened to a normalized Mal'cev operation, as the circle shows (\cref{ex:circle}).

\subsection{Infinite complexes with bounded rational homotopy}

For complexes of infinite dimension, \cref{thm:F} still gives a criterion in terms of rational homotopy.

\begin{theorem}\label{thm:rational-range}
Let $X$ be a connected CW complex with finitely generated homotopy groups, with $\pi_1X$ abelian, whose rational homotopy groups $\pi_nX\otimes\Q$, $n\ge1$, are concentrated in degrees in an interval $[m,M]$ with $M<2m$. Then $X$ admits a normalized Taylor operation if and only if $X$ is an H-space. Consequently, if $X$ is not an H-space, then every idempotent set of equations compatible with $X$ up to homotopy is undemanding.
\end{theorem}

\begin{proof}
This is \cref{cor:compactness-taylor}(ii) together with \cref{prop:H-to-malcev}; the last sentence follows from \cref{prop:theory-to-operation}.
\end{proof}

For finite complexes \cref{thm:finite-dim} supersedes \cref{thm:rational-range}, whose interest lies in complexes of infinite dimension, where \cref{lem:section-lift} is not available.

\begin{remark}\label{rem:sections-spheres}
For odd $n\notin\{1,3,7\}$ the proof of \cref{thm:finite-dim} shows that the Postnikov section $P_{2n}S^n$ is not an H-space, so by \cref{thm:A} it admits no normalized Taylor operation, although its rationalization $K(\Q,n)$ does. At an odd prime $p$, by contrast, $S^n_{(p)}$ is an H-space for every odd $n$ \cite{Adams1961}, so every finite Postnikov section of $S^n_{(p)}$ admits normalized Mal'cev, Siggers and Taylor operations; the obstruction to a Taylor operation on $S^n$ is concentrated at the prime $2$. By \cref{cor:taylor-local-global} applied to $P_{2n}S^n$, the space $(P_{2n}S^n)_{(2)}$ admits no normalized Taylor operation.
\end{remark}

\section{Limits of term extraction and Pan's spaces}\label{sec:limits}

\subsection{A Siggers operation without a good binary term}

The proof of \cref{thm:local-step} extracts from the Taylor operation a single binary term whose two axes are equivalences. The next example shows that such an extraction cannot work in infinite height, even when every homotopy group is $\Z$ and the space is a topological abelian group.

\begin{proposition}\label{prop:E9}
There is a connected CW complex $W$ which is a topological abelian group, with $\pi_nW\cong\Z$ for all $n\ge1$, and a continuous endomorphism $T$ of $W$ acting on $\pi_nW$ by multiplication by $n$, such that
\[
t(x_1,x_2,x_3,x_4)=(3T-I)x_1+Tx_2+(I-2T)x_3+(I-2T)x_4
\]
is a normalized operation satisfying the Siggers identity $t(r,a,r,e)=t(a,r,e,a)$ exactly, but no binary term $\tau(x,y)$ built from $t$, the variables and the constant $0$ has both $\tau(x,0)$ and $\tau(0,y)$ homotopy equivalences.
\end{proposition}

\begin{proof}
Let $\mathcal K_n$ be the strict simplicial model $\mathcal K(\Z,n)$ of \cref{con:EM}, $\mathcal G=\bigoplus_{n\ge1}\mathcal K_n$ (degreewise direct sum) and $W=|\mathcal G|$. In simplicial degree $q$ only the summands with $n\le q$ are nonzero, since there are no nonzero normalized $n$-cochains on $\Delta[q]$ for $n>q$. $W$ is a CW complex \cite[Theorem~14.1]{May1967} with one vertex, and, since realization preserves finite products in compactly generated spaces \cite[Theorem~14.3]{May1967}, the realized group operations make it a topological abelian group in which all group identities hold exactly. The subgroups $\mathcal G^{(r)}=\bigoplus_{n\le r}\mathcal K_n$ realize to subcomplexes exhausting $W$, and $|\mathcal G^{(r)}|\cong\prod_{n\le r}K(\Z,n)$ \cite[Theorems~16.1, 16.6 and~23.9]{May1967}. Since a compact subset of a CW complex lies in a finite subcomplex \cite[Proposition~A.1]{Hatcher2002}, $\pi_mW=\colim_r\pi_m|\mathcal G^{(r)}|=\Z$. Let $T$ be multiplication by $n$ on $\mathcal K_n$; it is a simplicial endomorphism and acts by $m$ on $\pi_mW$.

The coefficients of $t$ sum to $I$, so $t(x,x,x,x)=x$. In $t(r,a,r,e)$ the coefficients of $r,a,e$ are $(3T-I)+(I-2T)=T$, $T$ and $I-2T$; in $t(a,r,e,a)$ they are $T$, $(3T-I)+(I-2T)=T$ and $I-2T$. So the Siggers identity holds exactly, and $t$ is Taylor by \cref{lem:siggers-taylor}.

By induction on terms, every binary term has the form $\tau(x,y)=P(T)x+Q(T)y$ with $P,Q\in\Z[z]$: the base cases are $(1,0)$, $(0,1)$, $(0,0)$, and substitution gives $P=(3z-1)P_1+zP_2+(1-2z)P_3+(1-2z)P_4$, similarly for $Q$. The axis $\tau(x,0)$ acts on $\pi_nW$ by $P(n)$. If it is an equivalence, $P(n)=\pm1$ for all $n\ge1$, so $P^2-1$ has infinitely many roots and $P=\pm1$ is constant; likewise $Q=\pm1$. Now evaluate at $z=2/5$: the four coefficients become $\frac15,\frac25,\frac15,\frac15$, nonnegative with sum $1$. By induction, every term satisfies $P(2/5)\ge0$, $Q(2/5)\ge0$ and $P(2/5)+Q(2/5)\le1$, as each new pair is a convex combination of four old pairs. Constant values $\pm1$ with $P(2/5),Q(2/5)\ge0$ force $P=Q=1$, whence $P(2/5)+Q(2/5)=2>1$, a contradiction.
\end{proof}

\begin{remark}\label{rem:E9}
In \cref{prop:E9}, $W$ itself is an H-space, so there is no contradiction with the expectation that Taylor operations force H-structures. The obstruction is purely algebraic: on the graded $\Z[T]$-module $\bigoplus_n\Z$ with $T$ acting by $n$ in degree $n$, the linear Siggers operation $t$ has no binary term with invertible axes. In finite height with finitely generated homotopy groups, $M=\bigoplus_n\pi_n$ is finitely generated, and \cref{thm:local-step} shows that this pathology disappears locally. It would be interesting to know whether a single term with invertible axes always exists in finite height integrally, without localizing; we do not know this.
\end{remark}

\begin{remark}\label{rem:E9-truncated}
For the truncation $W^{(N)}=|\mathcal G^{(N)}|\simeq\prod_{n\le N}K(\Z,n)$ with the same formula for $t$, the question of \cref{prob:binary-integral} asks for a term $\tau=P(T)x+Q(T)y$ with $P(n),Q(n)\in\{\pm1\}$ for $1\le n\le N$. For $N=1$ the term $t(x,y,x,0)$ has $(P(1),Q(1))=(1,1)$, and for $N=2$ the term $t\bigl(x,\,t(y,y,x,0),\,0,\,t(y,0,0,0)\bigr)$ has $P(n)=Q(n)=-2n^2+4n-1$, which is $1$ at $n=1$ and $-1$ at $n=2$. For $N\ge3$ a computer search finds no such term of nesting depth at most two, and none of depth at most three with bounded subterms, although no single modulus $q\ge2$ obstructs the all-ones vector (\cref{app:E9}). We do not know whether such terms exist for $N\ge3$ (\cref{prob:E9}); by \cref{thm:local-step}, terms whose axes are invertible after localization at any given prime always exist.
\end{remark}

\subsection{Pan's spaces}

Let $m\ge1$, $d=2m$, $X=K(\Z,d)$ with its addition $\mu_X$, and $Y=\Omega S^{2d+2}$ with loop multiplication. A map $\psi\colon X\to Y$ is \emph{phantom} if its restriction to every finite skeleton is null, and a phantom map is \emph{special} if its composites with the localizations $Y\to Y_{(p)}$ are null for all $p$ \cite{Roitberg2000,McGibbon1995}. Pan \cite{Pan2001} considers an essential special phantom map $\psi$ and its homotopy fibre $Z$, with projection $q\colon Z\to X$, and shows that $Z$ has the Mislin genus of $X\times\Omega Y$ but is not an H-space \cite[Theorems~1.5 and~3.4]{Pan2001}; for $m=1$ he also shows, using a result of Harper and Roitberg \cite{HarperRoitberg1992}, that all Postnikov sections of $Z$ are H-spaces \cite[Theorem~1.6]{Pan2001}. The proof uses the following three results, stated in the unrefereed preprint \cite{Pan2001}; we have not verified their proofs independently, and the results of this subsection are conditional on them.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item\label{P1} \cite[Theorem~2.8 and the proof of Theorem~3.3]{Pan2001}, quoting McGibbon \cite{McGibbon1995}: precomposition with rationalization $r\colon K(\Z^2,d)\to K(\Q^2,d)$ induces a bijection $[K(\Q^2,d),Y]\to[K(\Z^2,d),Y]$.
\item\label{P2} \cite[Theorem~3.3]{Pan2001}: there is no essential H-map $X\to Y$.
\item\label{P3} \cite[Proposition~3.5]{Pan2001}: essential special phantom maps $\psi\colon X\to Y$ exist, and for each such $\psi$ the map $(q\sm q)^*\colon[X\sm X,Y]\to[Z\sm Z,Y]$ is injective.
\end{enumerate}

\begin{lemma}\label{lem:loop-inject}
Let $S,T$ be pointed CW complexes and $L=\Omega M$ a loop space. Then the quotient $\Lambda\colon S\times T\to S\sm T$ induces an injection $[S\sm T,L]\to[S\times T,L]$.
\end{lemma}

\begin{proof}
Let $i\colon S\vee T\to S\times T$ be the inclusion. The map $\Sigma(S\times T)\to\Sigma S\vee\Sigma T$ that follows $\Sigma\pr_S$ on the first half of the suspension coordinate and $\Sigma\pr_T$ on the second half is a left homotopy inverse of $\Sigma i$, so $\Sigma i$ has a retraction up to homotopy. In the Puppe sequence $S\vee T\to S\times T\to S\sm T\xrightarrow{\delta}\Sigma(S\vee T)\xrightarrow{\Sigma i}\Sigma(S\times T)$ \cite{Spanier1966,Arkowitz2011}, the composite $\Sigma i\circ\delta$ is null, hence $\delta\simeq*$. The kernel of the group homomorphism $\Lambda^*$ is the image of $\delta^*$, which is trivial.
\end{proof}

\begin{lemma}\label{lem:pan-scalar}
Assume \ref{P1}. For nonzero integers $a,b$, the map $([a]\sm[b])^*\colon[X\sm X,Y]\to[X\sm X,Y]$ is injective, where $[a]\colon X\to X$ induces multiplication by $a$ on $\pi_d$.
\end{lemma}

\begin{proof}
The rationalization of $[a]\times[b]$ is an equivalence of $K(\Q^2,d)$, so by \ref{P1} and naturality, $([a]\times[b])^*$ is bijective on $[K(\Z^2,d),Y]$. Since $([a]\sm[b])\Lambda=\Lambda([a]\times[b])$, injectivity follows from \cref{lem:loop-inject}.
\end{proof}

Let $\mathcal D=[\psi\mu_X]\cdot[(\psi\pr_1)\cdot(\psi\pr_2)]^{-1}\in[X\times X,Y]$, the H-deviation of $\psi$. It restricts to zero on $X\vee X$, so by \cref{lem:loop-inject} and homotopy extension it is $\Lambda^*D$ for a unique $D\in[X\sm X,Y]$. By \ref{P2}, $D\ne0$.

\begin{lemma}\label{lem:pan-two-input}
Assume \ref{P1}--\ref{P3}. If $f\colon Z^2\to Z$ induces $(u,v)\mapsto au+bv$ on $\pi_dZ^2=\Z^2$, then $ab=0$.
\end{lemma}

\begin{proof}
The fibre of $q$ is $\Omega Y=\Omega^2S^{2d+2}$, which is $(2d-1)$-connected, so $Z$ is $(d-1)$-connected with $q_*\colon\pi_dZ\cong\Z$, and maps $Z^r\to X$ are classified by homomorphisms $\Z^r\to\Z$ (Hurewicz, \eqref{eq:UCT}, \eqref{eq:representability}). Hence $qf(-,*)\simeq[a]q$, $qf(*,-)\simeq[b]q$ and $qf\simeq\mu_X([a]q\pr_1,[b]q\pr_2)$. As $\psi q\simeq*$, composing with $\psi$ shows that $\psi[a]q$, $\psi[b]q$ and $\psi\mu_X([a]q\times[b]q)$ are null. Pulling back $\mathcal D$ along $[a]q\times[b]q$ gives $\Lambda_Z^*(q\sm q)^*([a]\sm[b])^*D=0$. By \cref{lem:loop-inject} and \ref{P3}, $([a]\sm[b])^*D=0$, and if $ab\ne0$, \cref{lem:pan-scalar} gives $D=0$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:pan}
Assume \ref{P1}--\ref{P3}. For every $m\ge1$ and every essential special phantom map $\psi\colon K(\Z,2m)\to\Omega S^{4m+2}$, every normalized operation on $Z=\hofib(\psi)$ induces a coordinate projection on $\pi_{2m}Z\cong\Z$. In particular $Z$ admits no normalized Taylor operation.
\end{theorem}

\begin{proof}
Write $t_*=\sum_ia_ix_i$ on $\pi_{2m}$. Normalization gives $\sum a_i=1$, and \cref{lem:pan-two-input} applied to the restrictions with variables in positions $i\ne j$ and basepoints elsewhere gives $a_ia_j=0$. Hence exactly one $a_i$ equals $1$ and the others vanish. A Taylor identity at that position would identify the two coordinate projections $\Z^2\to\Z$.
\end{proof}

\begin{remark}\label{rem:pan}
Assume the results quoted from \cite{Pan2001}, including Theorem~1.6 there, and set $m=1$. Then $\varprojlim T_n=\emptyset$ although every $T_n$ is nonempty. In fact the only infinite $E_n(Z)$ is $E_4(Z)$. To see this, $Z$ has the rational type of $K(\Q,2)\times(\Omega^2 S^6)_\Q$ by the local splitting. Its rational homotopy has rank one in degrees $2,4,9$ and vanishes elsewhere, using the even sphere model with generators in degrees $6$ and $11$ \cite{FHT2001}. In \cref{prop:rational-criterion}, degree $2$ admits no sum of positive lower degrees, and degree $9$ admits none because the lower rational generators are even. Degree $4$ contributes precisely $2+2$, so $E_4(Z)$ has rank one. Thus a single infinite group of choices can obstruct compactness. Under the hypotheses of \cref{thm:pan} the spaces still admit no normalized Taylor operation.
\end{remark}

\section{Examples, related work and open problems}\label{sec:open}

\subsection{A table of examples}

\Cref{tab:examples} summarizes the examples in this paper. ``NT'' means ``admits a normalized Taylor operation''.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Space & NT & H-space & Remarks & Reference\\
\midrule
$S^1$ & yes & yes & no normalized cyclic or WNU operation & \cref{ex:circle}\\
$K(\Z[1/k],n)$ & yes & yes & normalized $k$-ary mean $\frac1k\sum x_i$ & \cref{ex:cyclic-EM}\\
$P_3S^2$, $S^{2m}$ & no & no & rational $k$-invariant nonzero & \cref{ex:P3S2}\\
$P_n\Gamma$, $\Gamma$ Lie & yes & yes & no normalized cyclic if $\pi_3\Gamma=\Z$, $n\ge3$ & \cref{ex:lie}\\
$W_d$ & no & no & split locally and rationally & \cref{thm:D}\\
Pan's $Z$ & no$^*$ & no$^*$ & Postnikov sections H ($m=1$)$^*$ & \cref{thm:pan}\\
$|\bigoplus_n\mathcal K(\Z,n)|$ & yes & yes & no such binary term for the given $t$ & \cref{prop:E9}\\
$K(\Z,2)\times K(\Z,4)$ & yes & yes & $E_4$ infinite & \cref{ex:infinite-En}\\
$S^n,\R P^n$, $n=1,3,7$ & yes & yes & finite complexes & \cref{prop:projective}\\
$S^n,\R P^n$, other $n$ & no & no & Adams' theorem & \cref{prop:projective}\\
$\C P^n$, $\HH P^n$, $\mathbb OP^2$ & no & no & rational Hopf algebra & \cref{prop:projective}\\
$L^{2k+1}_m$, $m\ge3$, $k\ge1$ & no & no & all $m,k$ decided & \cref{prop:lens}\\
$\bigvee_{i=1}^rS^{n_i}$, $r\ge2$ & no & no & Hopf's theorem & \cref{prop:wedge}\\
$S^2\vee Y$, any $Y$ & no & no & retract argument & \cref{cor:retract-obstruction}\\
$W_{a,r}$ & iff $g_ra=0$ & iff $g_ra=0$ & over $K(\Z,2)$ & \cref{thm:cp}\\
\bottomrule
\end{tabular}
\caption{Examples. Entries marked $^*$ are conditional on results of \cite{Pan2001}.}
\label{tab:examples}
\end{table}

\subsection{Relation to work on Mal'cev conditions and the CSP}

The algebraic input of this paper, the existence of cyclic terms in finite Taylor algebras \cite{BartoKozik2012}, was developed for the algebraic approach to the constraint satisfaction problem \cite{Jeavons1998,FederVardi1998,BJK2005,BKW2017}. In that setting, Taylor terms separate tractable from NP-complete templates: the Hell--Nešetřil theorem on graph homomorphisms \cite{HellNesetril1990} and its algebraic proof \cite{Bulatov2005,Siggers2010}, the reduction of general templates to digraphs \cite{FederVardi1998,BDJN2015}, and finally the dichotomy theorems of Bulatov and Zhuk \cite{Bulatov2017,Zhuk2020}. Deciding Mal'cev conditions for finite algebras is itself a computational problem \cite{FreeseValeriote2009,KKVW2015,KOVZ2020}, and Taylor's modularity conjecture concerns the lattice of interpretability types of varieties \cite{GarciaTaylor1984,Oprsal2018,Taylor1973,Taylor1975}. Topological methods entered the CSP through the work of Lovász \cite{Lovasz1978,Matousek2003} and, more recently, through promise constraint satisfaction, where polymorphism minions are analysed by homotopy-theoretic invariants \cite{BBKO2021,KrokhinOprsal2022,KOWZ2023,WrochnaZivny2020,MeyerOprsal2025}. Our results go in the opposite direction: they use finite universal algebra to construct homotopy-theoretic structure. The equivalences of \cref{thm:A} are analogues, for homotopy operations on finite Postnikov pieces, of the collapse of the Taylor, Siggers and cyclic conditions for finite idempotent algebras \cite{Taylor1977,Siggers2010,KMM2014,BartoKozik2012,Olsak2017}, with the difference that in our setting the Mal'cev condition is also equivalent, because Mal'cev operations come from H-structures. For abelian groups and modules the corresponding algebraic facts go back to the theory of Mal'cev and modular varieties \cite{Smith1976,FreeseMcKenzie1987,HobbyMcKenzie1988,KearnesKiss2013}.

On the topological side, H-spaces and their localizations have been studied from many angles: the structure of finite H-spaces \cite{Browder1961,Hubbuck1969,Lin1976,Kane1988}, mod $p$ H-structures on spheres \cite{Adams1961,Adams1960,AdamsAtiyah1966}, the dual theory of co-H-spaces \cite{Arkowitz1995,Arkowitz1962}, and homotopy localization in the sense of Bousfield and Dror Farjoun \cite{Bousfield1975,DrorFarjoun1996}. Textbook treatments of the unstable homotopy theory we use include \cite{Neisendorfer2010,Whitehead1978,Arkowitz2011}. The CW-theoretic foundations go back to Whitehead and Milnor \cite{Whitehead1949,Milnor1959}, and the homology of fibrations used implicitly in the Serre-class arguments to Serre \cite{Serre1951,Serre1953}. The study of spaces compatible with equations has classical roots: abstract topological groups go back to Schreier \cite{Schreier1925}, means on spaces to Aumann \cite{Aumann1944}, and multiplications on spheres to James and Adams \cite{James1957a,James1957b,Adams1960}. Taylor developed the general framework of compatibility of spaces with equations and of clones of topological spaces \cite{Taylor1986,Taylor2000}, and studied equations on real intervals in \cite{Taylor2006,Taylor2009}.

\subsection{Open problems}

\begin{problem}\label{prob:general}
Let $W$ be a connected CW complex admitting a normalized Taylor operation. Is $W$ an H-space? Equivalently, by \cref{prop:theory-to-operation}, does the CW homotopy version of Taylor's problem \cite[\S11.5]{Taylor2000} have a positive answer for idempotent theories?
\end{problem}

The answer is positive under each of the following hypotheses: finitely generated homotopy groups and finite height (\cref{thm:A}); finite dimension and finitely generated homology, in particular for finite complexes (\cref{thm:H}); rational lower groups and either a single arbitrary top group or a tail of finite groups (\cref{thm:rational-block,thm:rational-tail}), or exclusively rational homotopy groups (\cref{cor:all-rational}); finitely many primes in the higher homotopy groups with finitely generated local homotopy (\cref{thm:E}); finitely generated homotopy groups with the degree condition of \cref{thm:F}; existence of an equal-axis operation (\cref{thm:G}). Moreover, by \cref{prop:closure}, a counterexample cannot have a finite non-H complex as a homotopy retract. Every space we know to be locally H but not H (the spaces $W_d$ and, conditionally, Pan's spaces) admits no normalized Taylor operation. This suggests:

\begin{conjecture}\label{conj:finite-type}
A connected CW complex with finitely generated homotopy groups admits a normalized Taylor operation if and only if it is an H-space.
\end{conjecture}

\Cref{conj:finite-type} holds for finite-dimensional complexes by \cref{thm:H}, so it concerns complexes of infinite dimension with infinitely many nonzero homotopy groups. By \cref{thm:compactness} and \cref{cor:sections-H}, \cref{conj:finite-type} is equivalent to the statement that for such spaces with a normalized Taylor operation the inverse limit $\varprojlim T_n$ of \cref{sec:compactness} is nonempty. A natural approach would be to show that a normalized Taylor operation selects, at each stage, a nonempty subset of $T_n$ whose images stabilize, for instance the subset of multiplications compatible with the operation in a suitable sense.

\begin{problem}\label{prob:local-infinite}
Let $W$ be simple with a normalized Taylor operation, and let $p$ be a prime. Is $W_{(p)}$ an H-space if $\pi_iW\otimes\Zp$ is finitely generated for each $i$ but nonzero for infinitely many $i$?
\end{problem}

The finite algebra used in \cref{thm:local-step} need not be available. The integral example of \cref{prop:E9} addresses uniform term extraction over $\Z$ and does not settle this local question. If instead $\pi_1 W$ is a rational vector space and all higher groups are finite, \cref{thm:rational-tail} gives an integral H-structure, hence one at every prime.

\begin{problem}\label{prob:binary-integral}
Let $W$ have finitely generated homotopy groups, finite height and a normalized Taylor operation $t$. Is there a binary term in $t$ and the basepoint whose two axes are homotopy equivalences of $W$ itself, without localizing?
\end{problem}

\begin{problem}\label{prob:nonidempotent}
For a theory $\Sigma$ that is not idempotent and not $q$-undemanding for any $q$, and a space $W$ with finitely generated homotopy groups and finite height compatible with $\Sigma$ up to homotopy, is $W$ an H-space? Taylor's example \cite[\S2.3]{Taylor2000} shows that the weaker hypothesis ``demanding'' does not suffice.
\end{problem}

Taylor's proofs of incompatibility for spheres, surfaces, projective spaces and wedges use cohomology rings \cite{Taylor2000}. \Cref{thm:A} is of a different nature, since spaces with finitely many homotopy groups usually have infinitely generated cohomology rings; but through \cref{thm:H} it reduces the finite-complex case to the existence of H-structures, which \cref{sec:spheres} then decides by cohomological arguments of the same kind as Taylor's. Taylor's theorem for suspensions and idempotent theories \cite[Theorem~3.1]{Taylor1981} and for congruence modular or $k$-permutable theories \cite[Theorem~6.1]{Taylor1981} are earlier positive results; \cref{thm:A} covers all idempotent Taylor theories, but only for finite Postnikov pieces.

\begin{problem}\label{prob:cyclic}
Let $W$ be an H-space with finitely generated homotopy groups and finite height, and $k\ge2$. If multiplication by $k$ is an automorphism of every homotopy group, does $W$ admit a normalized $k$-ary cyclic operation, or a $k$-mean in the sense of \cite{Aumann1944,EGH1962}?
\end{problem}

By \cref{thm:G}(a) the arithmetic condition is necessary; we do not know whether it is sufficient.

The case of several rational groups below a single arbitrary top group is settled by \cref{thm:rational-block}. A further question is whether the H-space implication extends to two arbitrary successive top groups, where the first one can introduce integral torsion into the homology used for the second.

\begin{problem}\label{prob:compatibility}
If $W$ is compatible up to homotopy with an idempotent Taylor theory $\Sigma$, can the H-structure provided by \cref{thm:A} be chosen to satisfy, up to homotopy, those identities of $\Sigma$ that are consistent with a group structure, for instance homotopy commutativity when $\Sigma$ proves a commutative binary term?
\end{problem}

\begin{problem}\label{prob:siggers}
Does every connected CW complex that admits a normalized Taylor operation admit a normalized Siggers operation?
\end{problem}

By \cref{prop:olsak} a normalized Ol\v{s}\'ak operation always exists, and by \cref{thm:A,thm:H} a normalized Siggers operation exists in finite height and in finite dimension, for spaces of finite type. For finite idempotent algebras the Taylor, Siggers, cyclic and weak near-unanimity conditions coincide \cite{MarotiMcKenzie2008,Siggers2010,KMM2014,BartoKozik2012}, but for spaces \cref{ex:circle} shows that cyclic and weak near-unanimity operations are strictly stronger; the question is whether the Siggers condition behaves like the Taylor condition or like the cyclic one.

\begin{problem}\label{prob:finite-nonidempotent}
Let $W$ be a finite connected CW complex compatible up to homotopy with a theory $\Sigma$, not necessarily idempotent, that is not $q$-undemanding for any $q$. Is $W$ an H-space?
\end{problem}

This is the analogue of \cref{prob:nonidempotent} for finite complexes, and what remains of Taylor's problem \cite[\S11.5]{Taylor2000} for them after \cref{cor:taylor-problem-finite}. Taylor's Theorem~1 \cite{Taylor2000} gives a positive answer, in the strong form that every compatible theory is undemanding, for the specific spaces listed there, and \cref{thm:H} does so for idempotent theories and all finite complexes. The proof of \cref{cor:taylor-problem-finite} uses idempotence to obtain a normalized operation (\cref{prop:theory-to-operation}); for a non-idempotent theory the interpreted term operations need not be normalized, and \cref{thm:H} does not apply directly.

\section*{Acknowledgements}
AI tools were used in the preparation of this paper, including for drafting proofs and text, searching and checking the literature, and writing and running the computations of \cref{app:arith,app:E9}.

\appendix
\section{Exact arithmetic for the factorial class}\label{app:arith}

\Cref{tab:zj} lists the first values of $z_j$ and $a_j$ from \eqref{eq:zj} and \eqref{eq:aj}, together with the local primitives $\beta^{(j)}_2=(z_j+1)/j!\in\Z_{(2)}$ and $\beta^{(j)}_p=z_j/j!\in\Zp$ for odd $p$ used in \cref{lem:xi,prop:xi-adelic}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$j$ & $j!$ & $z_j$ & $a_j$ & $(z_j+1)/j!$ & $z_j/j!$\\
\midrule
1 & 1 & 0 & $-1$ & $1$ & $0$\\
2 & 2 & 1 & $-1$ & $1$ & $1/2$\\
3 & 6 & 3 & $-2$ & $2/3$ & $1/2$\\
4 & 24 & 15 & $0$ & $2/3$ & $5/8$\\
5 & 120 & 15 & $-4$ & $2/15$ & $1/8$\\
6 & 720 & 495 & $-5$ & $31/45$ & $11/16$\\
7 & 5040 & 4095 & $0$ & $256/315$ & $13/16$\\
8 & 40320 & 4095 & $-7$ & $32/315$ & $13/128$\\
9 & 362880 & 286335 & $-3$ & $2237/2835$ & $101/128$\\
10 & 3628800 & 1374975 & $-8$ & $5371/14175$ & $97/256$\\
11 & 39916800 & 30405375 & $-9$ & $118771/155925$ & $195/256$\\
12 & 479001600 & 389656575 & $-9$ & $380524/467775$ & $833/1024$\\
\bottomrule
\end{tabular}
\caption{The integers $z_j$, $a_j$ and the local primitives.}
\label{tab:zj}
\end{table}

For example, $z_3=3$ because $3!=2\cdot3$ and $3\equiv-1\pmod2$, $3\equiv0\pmod3$; $z_4=15$ because $4!=8\cdot3$ and $15\equiv-1\pmod8$, $15\equiv0\pmod3$; and $a_3=(3-15)/6=-2$. The relation $\beta^{(j)}-(j+1)\beta^{(j+1)}=\Delta(a_j)$ can be read off the table, for instance $\frac23-4\cdot\frac{2}{3}=-2$ at $p=2$ and $\frac12-4\cdot\frac58=-2$ at odd $p$ for $j=3$.

The following program, using only exact integer and rational arithmetic, verifies the defining congruences \eqref{eq:zj} for $j\le150$, the integrality of every $a_j$, the integrality $\beta^{(j)}_p\in\Zp$ for the $46$ primes $p<200$, the relation \eqref{eq:beta} at each of these primes, and the rational relation, and prints \cref{tab:zj}. All checks pass. These finite checks illustrate \cref{lem:xi,prop:xi-adelic}; they are not used in the proofs, which are complete as written.

{\small
\begin{verbatim}
# Exact checks for the factorial class xi of Section 12 (Python 3.8+).
from fractions import Fraction
from math import factorial

def primes_below(n):
    return [m for m in range(2, n) if all(m % d for d in range(2, int(m**0.5) + 1))]

def z(j):                       # z_j in [0, j!) with z_j = -1 mod q_j, 0 mod o_j
    f = factorial(j); q = f & -f; o = f // q
    return 0 if q == 1 else o * ((-pow(o, -1, q)) % q)

def a(j):                       # a_j = (z_j - z_{j+1}) / j!
    num = z(j) - z(j + 1); assert num % factorial(j) == 0
    return num // factorial(j)

def beta(j, p):                 # p-th coordinate of beta^(j), a local primitive
    return Fraction(z(j) + (1 if p == 2 else 0), factorial(j))

P, N = primes_below(200), 150
for j in range(1, N + 1):
    f = factorial(j); q = f & -f
    assert 0 <= z(j) < f and (z(j) + 1) % q == 0 and z(j) % (f // q) == 0
    for p in P:
        assert beta(j, p).denominator % p != 0            # beta_p^(j) in Z_(p)
        assert beta(j, p) - (j + 1) * beta(j + 1, p) == a(j)
    assert Fraction(z(j), f) - (j + 1) * Fraction(z(j + 1), factorial(j + 1)) == a(j)
print("all checks passed for j <=", N, "and", len(P), "primes")
for j in range(1, 13):
    print(j, factorial(j), z(j), a(j), beta(j, 2), beta(j, 3))
\end{verbatim}
}

\section{Binary terms in truncations of the Siggers example}\label{app:E9}

This appendix reports the computations behind \cref{rem:E9-truncated}, which bear on \cref{prob:binary-integral}. Fix $N\ge1$ and let $W^{(N)}=|\mathcal G^{(N)}|\simeq\prod_{n\le N}K(\Z,n)$ be the truncation of the space of \cref{prop:E9}, with the strict operation
\[
t(x_1,x_2,x_3,x_4)=(3T-I)x_1+Tx_2+(I-2T)x_3+(I-2T)x_4,
\]
where $T$ is multiplication by $n$ on the factor $K(\Z,n)$. Then $t$ is a strict normalized Siggers operation on $W^{(N)}$, a space with finitely generated homotopy groups and finite height. As in the proof of \cref{prop:E9}, every binary term $\tau$ in $t$, the variables $x,y$ and the constant $0$ has the form $\tau=P(T)x+Q(T)y$ with $P,Q\in\Z[z]$, and its axes are homotopy equivalences of $W^{(N)}$ if and only if
\begin{equation}\label{eq:good}
P(n),\,Q(n)\in\{1,-1\}\qquad\text{for }1\le n\le N.
\end{equation}
We call the vector $(P(1),\ldots,P(N),Q(1),\ldots,Q(N))\in\Z^{2N}$ the \emph{coefficient vector} of $\tau$, and $\tau$ \emph{good} if \eqref{eq:good} holds. If $\tau$ is good for $N$, it is good for every $N'\le N$; so nonexistence for $N=3$ implies nonexistence for all $N\ge3$, within any class of terms closed under this restriction.

The \emph{depth} of a term is its nesting depth: $x$, $y$ and $0$ have depth $0$, and $t(\tau_1,\ldots,\tau_4)$ has depth one more than the maximum depth of the $\tau_i$. The coefficient vectors of terms of depth at most $k$ form a finite set, computed recursively from the formula
\[
P=(3z-1)P_1+zP_2+(1-2z)P_3+(1-2z)P_4,\qquad Q=(3z-1)Q_1+zQ_2+(1-2z)Q_3+(1-2z)Q_4,
\]
evaluated at $z=1,\ldots,N$. Since only the sum of the third and fourth arguments matters, a term of depth $k+1$ is good if and only if there are coefficient vectors $a,b$ of depth at most $k$ and $s\in S_k+S_k$, where $S_k$ is the set of coefficient vectors of depth at most $k$, with $(3n-1)a_n+nb_n+(1-2n)s_n\in\{\pm1\}$ in every coordinate. This meet-in-the-middle reformulation makes depth three accessible.

\begin{proposition}\label{prop:E9-computation}
Parts (a)--(d) follow from the integer computation below. Part (e) follows from the algebraic argument after the statement.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $N=1$ there are good terms of depth one, for instance $t(x,y,x,0)$ with $(P(1),Q(1))=(1,1)$.
\item For $N=2$ there is exactly one good coefficient vector among the $29664$ coefficient vectors of terms of depth at most two, namely $(1,-1,1,-1)$, realized by $t\bigl(x,\,t(y,y,x,0),\,0,\,t(y,0,0,0)\bigr)$.
\item For $3\le N\le6$ no term of depth at most two is good.
\item For $N=3$ and $N=4$ no term of depth at most three, all of whose subterms have coefficient vectors with entries of absolute value at most $30$, is good. The number of coefficient vectors of terms of depth at most two satisfying this bound is $1745$ for $N=3$ and $496$ for $N=4$.
\item For every $N\ge1$ and every $q\ge2$ the all-ones vector is attained modulo $q$. For $N=2$ all vectors occur. For $N=3$ all vectors occur if $q$ is odd, while for even $q$ exactly $q^6/4$ vectors occur, including all sign patterns.
\end{enumerate}
\end{proposition}

We check (b) by hand. Write $\tau_1=t(y,y,x,0)$ and $\tau_2=t(y,0,0,0)$. In degree $n$, $\tau_1=(1-2n)x+4n\,y-y=(1-2n)x+(4n-1)y$ and $\tau_2=(3n-1)y$. Hence
\[
t(x,\tau_1,0,\tau_2)=(3n-1)x+n\bigl((1-2n)x+(4n-1)y\bigr)+(1-2n)(3n-1)y,
\]
whose coefficients are $P(n)=-2n^2+4n-1$ and $Q(n)=-2n^2+4n-1$. Thus $P(1)=Q(1)=1$ and $P(2)=Q(2)=-1$, while $P(3)=Q(3)=-7$. After composing with the inverses of its axes, the binary operation $\tau(x,y)$ is therefore an H-structure on $W^{(2)}\simeq K(\Z,1)\times K(\Z,2)$; on $W^{(3)}$ its axes are not homotopy equivalences.

\begin{proof}[Proof of (e)]
On $M=(\Z/q)^N$ the displayed operation $t$ is idempotent and Siggers. By \cref{thm:BK} take a cyclic term of prime arity $\ell>|M|$. Each coefficient endomorphism is the same by cyclicity, and their sum is the identity. Thus each is $\ell^{-1}\id$ since $\ell$ is prime to $q$. Setting all but one argument to zero gives multiplication by $\ell^{-1}$. Since this automorphism has finite order, its inverse is a term too. Applying that inverse to the cyclic term with inputs $x,y,0,\dots,0$ gives $x+y$. Hence the all-ones vector occurs, for every $N$ and $q$.

Repeated addition gives every scalar, and $t(0,x,0,0)=Tx$. Consequently every pair of polynomial evaluations $P(T)x+Q(T)y$ over $\Z/q$ occurs. The converse follows by induction on terms. At $1,2$ interpolation is unrestricted. At $1,2,3$ use
\[
P(z)=u+(v-u)(z-1)+c(z-1)(z-2).
\]
To prescribe values $u,v,w$ one needs $2c=w-2v+u$. This always has a solution for odd $q$. For even $q$ it has a solution exactly when $w\equiv u\pmod 2$, a condition necessary for every polynomial. Applying the same test to $Q$ proves the assertion.
\end{proof}

The term realizing a specified residue can depend on the modulus. On the other hand, evaluation at $z\in[\frac13,\frac12]$, where the four coefficients of $t$ are nonnegative with sum $1$, shows as in the proof of \cref{prop:E9} that every term satisfies
\[
P(z)\ge0,\qquad Q(z)\ge0,\qquad P(z)+Q(z)\le1\qquad\text{for all }z\in[\tfrac13,\tfrac12].
\]
We have not found further necessary conditions that rule out good terms for $N\ge3$, and we leave the question open.

\begin{problem}\label{prob:E9}
Is there, for $N=3$, a binary term in the Siggers operation $t$ of $W^{(3)}$, the variables and the constant $0$ both of whose axes are homotopy equivalences?
\end{problem}

A negative answer to \cref{prob:E9} would answer \cref{prob:binary-integral} negatively, already for $W=K(\Z,1)\times K(\Z,2)\times K(\Z,3)$ with a strict Siggers operation, and the localization in \cref{thm:local-step} cannot be avoided. Note that \cref{prob:E9} concerns terms in the given operation $t$ only; since $W^{(N)}$ is an H-space, other normalized Siggers operations on it do have binary terms with invertible axes.

The program for (a)--(d) uses Python integers and signed 64-bit arrays. For the depth-three search the base-$121$ encoding of vectors in $[-60,60]^{2N}$ is injective and bounded by $121^8-1<2^{63}$. The intermediate numerator has absolute value at most $1+(11+4)30=451$. No floating-point convolution is needed.

{\footnotesize
\begin{verbatim}
"""Binary terms in truncations of the Siggers example (Appendix B).

In degree n the operation t acts on pi_n = Z by
    t(a,b,c,d) = (3n-1)a + n b + (1-2n)(c+d).
A binary term in t, x, y and 0 is recorded by the vector
(P(1),...,P(N),Q(1),...,Q(N)) of its coefficients of x and y in degrees
1..N.  Its axes are homotopy equivalences of the truncation W^(N) iff all
entries are +1 or -1 ("good" vectors).  Run with: python3 -I e9_terms.py"""
import itertools
import numpy as np

def coeffs(N):
    return [(3*n - 1, n, 1 - 2*n) for n in range(1, N + 1)]

def apply_t(N, a, b, c, d):
    cf = coeffs(N)
    return tuple(cf[i % N][0]*a[i] + cf[i % N][1]*b[i] + cf[i % N][2]*(c[i] + d[i])
                 for i in range(2*N))

def levels(N, depth, B=None):
    """Terms of nesting depth <= depth, all of whose subterms (and the term
    itself) have coefficients of absolute value <= B (no bound if B is None)."""
    S = {tuple([1]*N + [0]*N): 'x', tuple([0]*N + [1]*N): 'y', tuple([0]*(2*N)): '0'}
    for _ in range(depth):
        new = {}
        for (a, ta), (b, tb), (c, tc), (d, td) in itertools.product(list(S.items()), repeat=4):
            v = apply_t(N, a, b, c, d)
            if B is not None and max(map(abs, v)) > B:
                continue
            if v not in S and v not in new:
                new[v] = 't(%s,%s,%s,%s)' % (ta, tb, tc, td)
        S.update(new)
    return S

def good(v):
    return all(abs(w) == 1 for w in v)

def depth3_search(N, B):
    """Is there t(a,b,c,d) with a,b,c,d of depth <= 2 and bound B and with a
    good coefficient vector?  Meet in the middle over the sums c+d."""
    S = levels(N, 2, B)
    A = np.array(list(S), dtype=np.int64)
    cf = coeffs(N)
    al = np.array([cf[i % N][0] for i in range(2*N)], dtype=np.int64)
    be = np.array([cf[i % N][1] for i in range(2*N)], dtype=np.int64)
    ga = np.array([cf[i % N][2] for i in range(2*N)], dtype=np.int64)
    R = 4*B + 1
    def enc(M):
        k = np.zeros(M.shape[0], dtype=np.int64)
        for j in range(M.shape[1]):
            k = k*R + (M[:, j] + 2*B)
        return k
    sums = np.unique(enc((A[:, None, :] + A[None, :, :]).reshape(-1, 2*N)))
    for v in itertools.product((1, -1), repeat=2*N):
        v = np.array(v, dtype=np.int64)
        for i in range(A.shape[0]):
            num = v[None, :] - al*A[i][None, :] - be*A
            s = num[np.all(num % ga == 0, axis=1)] // ga
            s = s[np.all(np.abs(s) <= 2*B, axis=1)]
            if len(s):
                k = enc(s)
                pos = np.minimum(np.searchsorted(sums, k), len(sums) - 1)
                if np.any(sums[pos] == k):
                    return True, len(S)
    return False, len(S)

if __name__ == '__main__':
    print('(1) exhaustive search, depth <= 2, no bound')
    for N in range(1, 7):
        S = levels(N, 2)
        hits = sorted((t for v, t in S.items() if good(v)), key=len)
        print('  N=%d: %d coefficient vectors, %d good%s'
              % (N, len(S), len(hits), (', e.g. ' + hits[0]) if hits else ''))
    print('(2) depth <= 3, subterms bounded by B = 30')
    for N in (1, 2, 3, 4):
        found, size = depth3_search(N, 30)
        print('  N=%d: %d depth-2 subterms, good depth-3 term: %s' % (N, size, found))
\end{verbatim}
}

\end{document}